\documentclass[11pt,a4paper,twoside]{article}
\usepackage[width=153mm,top=28mm,bottom=28mm,headheight=15pt,headsep=7.5mm,footskip=12mm,centering]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,needspace,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={A gap above one in the central charges of compact conformal field theories},pdfauthor={Bodi Shaibat},
 pdfsubject={Two-dimensional conformal field theory. Proposed proof. Version 1.0},
 pdfkeywords={conformal field theory, unitary Virasoro representations, modular invariance, central charge}}
\allowdisplaybreaks[1]
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pub}[2]{\href{https://doi.org/#1}{#2}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.7ex minus -.2ex}{1.35ex plus .25ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0pt}{1.75em}{#1}{#2}}
\renewcommand{\tableofcontents}{\par\medskip\centerline{\normalsize\bfseries Contents}\smallskip\begingroup\small\@starttoc{toc}\endgroup}
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep\bfseries #1\ #2.]\normalfont\ignorespaces}
\def\@opargbegintheorem#1#2#3{\trivlist\item[\hskip\labelsep\bfseries #1\ #2\ \normalfont(#3).]\normalfont\ignorespaces}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\head}[1]{\par\addvspace{.6\baselineskip}\Needspace{3\baselineskip}\noindent\textit{#1}\enspace\ignorespaces}
\newcommand{\qedsymbol}{\ensuremath{\square}}
\newcommand{\qed}{\unskip\nobreak\hfill\penalty50\hskip.4em\hbox{\qedsymbol}}
\newenvironment{proof}[1][Proof]{\par\addvspace{.48\baselineskip}\Needspace{2.9\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}{\ifhmode\qed\else\nobreak\noindent\hfill\qedsymbol\fi\par\addvspace{.55\baselineskip}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\rightmargin}{1.6em}\setlength{\parsep}{0pt}}\item\relax\small\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\mathrm d}

\newcommand{\cC}{\mathcal C}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\ind}{\mathbf 1}

\newcommand{\secref}[1]{Section~\ref{#1}}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\sS}{\mathcal S}
\newcommand{\sM}{\mathcal M}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cT}{\mathcal T}

\newcommand{\eps}{\varepsilon}
\newcommand{\vac}{\Omega}
\newcommand{\id}{\mathrm{id}}
\newcommand{\im}{\mathrm i}

\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cof}{\operatorname{cof}}
\newcommand{\LL}{\mathbb L}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\wt}[1]{\widetilde{#1}}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{A gap above one in the central charges of compact conformal field theories}{opening}
\begin{center}
{\LARGE\bfseries A gap above one in the central charges\\[3pt]of compact conformal field theories\par}
\vspace{12pt}
{\large Bodi Shaibat\par}
\vspace{5pt}
{\small\itshape Preprint, version 1.0\quad $\cdot$\quad 22 December 2026\par}
\end{center}

\begin{abstract}
We propose a proof that there is an $\eta>0$ for which no compact unitary
bosonic two-dimensional conformal field theory in the class considered
here has common left and right central charge $1<c<1+\eta$. We assume a
unique vacuum, finite multiplicity in bounded energy intervals, the sphere
hypotheses of Section 1 and a finite modular invariant torus partition
function. Let $g$ be the least positive scaling dimension. Along a
sequence with $c\to1$ from above, modular inversion and the sphere
products would force $g\to0$. The sphere argument alone would instead
bound $g$ away from zero. Its main difficulty is to control light fields
on sets of vanishing probability. In the regime where $(c-1)/g$ stays
bounded, we use these estimates to recover a limiting heat evolution on a
circle or an interval. Nearly null Virasoro descendants exclude both
possibilities. We allow chiral primaries, assume no parity symmetry and
obtain no numerical estimate for $\eta$.
\end{abstract}
\tableofcontents
\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize
\emph{2020 Mathematics Subject Classification.} Primary 81T40. Secondary 17B68.\par
\smallskip
\emph{Preparation and status.} Bodi Shaibat directed the research.
OpenAI Codex developed the proposed arguments, drafted the manuscript and
designed the finite checks. ChatGPT contributed mathematical suggestions,
critical review and editing. Independent specialist verification of the full
proof remains outstanding.
\end{minipage}
\clearpage

\section{Statements and proof strategy}\label{sec:intro}

Can compact unitary two-dimensional conformal field theories (CFTs) have central charges
decreasing strictly to one from above? A small upper bound on the
lowest dimension cannot answer this question. At charge one the
compact boson itself permits arbitrarily small positive dimensions.
The key issue is whether such small dimensions are compatible
with even an arbitrarily small \emph{positive} change in charge.

\subsection{The hypotheses}
We use $c$ for each Virasoro charge, so the combined charge is $2c$.
Let $\sS$ consist of simple unitary bosonic full sphere operator
data with the following properties.
\begin{enumerate}
\item The spectrum of $H=L_0+\bar L_0$ is discrete, with finite
total multiplicity on every bounded band, nonnegative chiral
weights and integral spin. There is a unique unit vacuum up to
phase. There are two commuting stress tensors. We use the
conjugation, adjoint, local Ward and state-field conventions
of \S\ref{sub:conventions}, including absolutely convergent
four-point crossing for all finite-energy labels in both products
and the iterate.
\item At every finite order the sphere functions are single
valued, permutation symmetric with their labels, real analytic
away from coincidences and Möbius covariant. On any round cut
strictly separating the labels, the two groups give Hilbert
vectors with the reflected pairing. Stress contours and changes
of local coordinates have the usual Ward actions on such cuts.
\item For each real scalar primary $a$ of dimension $\Delta<1/8$,
with $P_n=\ind_{H\le n}$, we require
\[
             \|P_nY(a,1)P_n\|\le C_a(1+n)^\Delta .
\]
The constant can be arbitrary for each label and theory.
\end{enumerate}
No bound on how the theory varies is part of these assumptions.
The word compact refers here to the discrete spectral condition
with finite total bands. Conformal field theory also includes
the sphere and, where specified, torus data. A spectrum together
with a single positive crossing solution is insufficient. To separate the analytic questions, the
proof below uses conditions 2 and 3 explicitly. Appendices
\ref{app:recovery}--\ref{app:walls} give a separate derivation
from the full four-point and stress data specified there. No
argument in the body requires that reduction.

Let $\sM$ be the subclass with $\Tr e^{-tH}<\infty$ for every
$t>0$ and with
\begin{equation}\label{eq:modass}
 \Tr \exp\big(2\pi\im\tau(L_0-c/24)
             -2\pi\im\bar\tau(\bar L_0-c/24)\big)
\end{equation}
invariant under the modular group for all $\Im\tau>0$.
This is only the unmarked torus partition function. The real
part of $\tau$ is essential here.

\begin{theorem}[Central-charge interval]\label{thm:main}
There exists $\eta>0$ such that no member of $\sM$ has
$1<c<1+\eta$.
\end{theorem}

For $c>0$ the stress state has positive norm, so the least
positive dimension $g=\min(\sigma(H)\setminus\{0\})$ exists.

\begin{theorem}[Sphere separation]\label{thm:small}
There are $\eta_s,d_s>0$ such that every member of $\sS$
with $1<c<1+\eta_s$ satisfies $g\ge d_s$.
\end{theorem}

\begin{proof}[Reduction of Theorem~\ref{thm:main}]
If it fails, take members with $1<c_i<1+1/i$.
Theorem~\ref{thm:small} gives a common positive lower bound
on their gaps after deleting a finite prefix. But
Theorem~\ref{thm:fixed} below forces $g_i\to0$.
\end{proof}

The quantifiers are qualitative. We give no lower bound for
$\eta$, in particular no exclusion up to $8/7$. We do not
cover noncompact models without the stated vacuum or spectral
properties, spin theories without these bosonic local products,
or a formal modular invariant without sphere data. The result
is one-sided. The discrete series below one can accumulate at
one \cite{FQS,Wass}.

\subsection{Three boundary checks}
The two parts really require different information.
\begin{itemize}
\item At any $c>1$ sufficiently close to one take just the unitary
Virasoro vacuum algebra on each ray, paired by tensor product.
Its gap is two. The sphere functions are stress correlations
and their descendants. The stress recursion gives rational
functions, the adjoint gives the reflected cuts by radial expansion,
and the low scalar test involves only the vacuum
\cite{HuangVOA,Wass}. Its unshifted trace is
$(1-e^{-t})^2P_{\rm osc}(e^{-t})^2$ in the notation of
\secref{sec:thermal}. Its hot exponential rate corresponds to
one, so it fails the modular requirement at $c>1$.
Thus sphere separation does not exclude such charges by itself.
\item Conversely take the oscillator expansion of the charge-one
compact boson, with one Fock pair per lattice point. Add
$(c-1)/24$ to each chiral top weight and interpret the unchanged
oscillator factors as full Verma characters at charge $c>1$.
The shifted torus function is unchanged, the spins are integral
and the multiplicities positive. Both weights of every top are
strictly positive. There is no vacuum. This is an example of the
vacuumless phenomenon of \cite[\S2.3]{FRR}.
\item At exactly one, increasing the boson radius gives arbitrarily
small dimensions in compact theories with a vacuum. The strict
inequality $c>1$ enters at the lift in \S\ref{sub:lift} and is
indispensable there.
\end{itemize}

\subsection{Relation to previous work}
Kontsevich and Soibelman \cite[pp.~4--7]{KS} anticipated both
a well-ordering of central charges and a geometric description of
collapsing spectra. Theorem~\ref{thm:main} would give one local
instance of the first expectation. It says nothing about
rationality or other accumulation points. Kousvos, Piazza and
Vichi \cite[\S5]{KPV} explicitly formulate the conjecture near
one and investigate a scalar absent from its own operator product.
Nakayama \cite{Nak} uses numerical scalar crossing, allowing
self-exchange, together with modular constraints. His upper gap
bounds at $c=1.0005,1.001$ leave the very light regime open.
We impose no exclusion on self-exchange.

Numerical candidate spectra in the modular bootstrap
\cite{BFLT} test a different question from the existence of full
sphere products. Benjamin, Langhoff, Li and Thaler \cite{BLLT}
use integrality to obtain, in particular, an upper bound $0.041$
at $c=1.003$ under parity and additional current restrictions. Ferragatta, Russo and
van Rees \cite{FRR} analyze the obstruction from vacuumless
solutions. A particularly close comparison is T.-C.~Huang's
preprint \cite[Theorem A, \S1.4 and Definition 2.1]{HuangT}. It states gap
collapse using torus data with positive integer multiplicities,
parity and no nonvacuum chiral primaries. The author says parity
is unused in the proof and the chiral restriction is essential
to that method. Our fixed-gap argument permits such primaries,
at the cost of using sphere products. It gives no stronger
torus-only assertion. We use the Fourier representation of
Eberhardt and Levine \cite{EL}, whose classification concerns
exact charge one. The limiting selected algebra in our argument
need not itself be modular invariant.

On the small-gap side, Roggenkamp and Wendland \cite[\S2]{RW}
study degenerating sequences, their convergence and a geometric
interpretation of the low-energy algebra. Ooguri and Wang
\cite[Theorem 3 and the end of \S4]{OW} obtain an emergent free sector, including
for discrete sequences under their assumptions on limiting light
correlators. A free sector of the limiting charge alone would not
give the contradiction sought here. We need norm control before
passing to the limit and an accounting of directions with
vanishing unnormalized norm. The proposed new conclusions are
the uniform sphere separation in Theorem~\ref{thm:small} and
its incompatibility with a fixed-gap modular limit even allowing
chiral primaries. None of the recent classification or gap
preprints is used as a black box.

\subsection{How the two parts fit together}
The input common to the two branches is a positivity test
in Sections~\ref{sec:cuts}--\ref{sec:edge}. If a physical
product becomes large, normalize the entire product before
extracting a limit. Near the lowest exchanged dimension one
gets a positive form on all exterior words, including words
that would be null in an ordinary limiting Hilbert space.

\head{Fixed gap.}
Sections~\ref{sec:thermal}--\ref{sec:seven} prove
Theorem~\ref{thm:fixed}. The modular limit forces two current
labels. The positivity test bounds products on a selected
collection of full Virasoro modules. The limiting currents
then act on a small list of representations. Their physical
opposite translations, divided by their norms, force a
restriction on energy shifts. A moving eigenbasis is needed
because one shift can be much larger than the others.

\head{Closing gap.}
The parameter that matters is $q_i=(c_i-1)/(3g_i)$. If it
is unbounded, pass to a divergent subsequence. Sections
\ref{sec:four}--\ref{sec:fast} give a contradiction using a
single light primary. The same two calculations are later used
on functions of many light fields. One computes the norm of an
outgoing coefficient, the other determines the whole vector.

For bounded $q_i$, pass to $q_i\to q$. Sections
\ref{sec:jets}--\ref{sec:scale} control observables on short arcs
using words at every fixed square level. In Sections
\ref{sec:heatspace}--\ref{sec:prob}, these estimates give a
diffusion calculus also at rescaled probabilities. They prevent
loss of the entire nonconstant part at ordinary probability.
Section~\ref{sec:drift} compares the vector and norm formulas
and eliminates drift, forcing $q=0$. Only then does the heat
estimate recover \emph{every} low scalar state
(\secref{sec:scalars}). The possible scalar algebras are the
circle and interval. Sections~\ref{sec:packets} and
\ref{sec:endpoint} show how nearly null states violate the
multiplicity bound in each case.

The principal order of limits is always the physical sequence
on fixed cuts and fixed rescaled bands first, followed by removal
of those cutoffs. Where a different order is needed we give
a uniform estimate. No small power of $g_i$ is taken as a
lower bound on $c_i-1$.

\begin{center}\small
\begin{minipage}{\linewidth}\small
\noindent\textbf{Notation for the limiting argument}\par\smallskip
\begin{tabular}{@{}p{25mm}p{119mm}@{}}
$h,k,H,S$ & left weight, right weight, their sum and their difference.\\[2pt]
$F_r,B_z,C$ & direct pair, crossed functional and three-point
functional in \eqref{eq:columns}. The parameter $z=(1-r)/(1+r)$
is specific to that comparison. In a field $Y(a,z)$ or a Laurent
series $z$ denotes the position.\\[2pt]
$g,\eps,q_i$ & physical total gap, half that gap, and the excess
of charge over one divided by three times the gap.\\[2pt]
$N$ & reciprocal size of a bounded observation in probability
$L^2$ in Sections~\ref{sec:arcs}--\ref{sec:scalars}. There is one
factor $N$ per pair, or $N^2$ on the four-point test.\\[2pt]
$L_g,L$ & nonnegative heat generators before and after passage to
the limit. The Virasoro modes always have integer subscripts.\\[2pt]
$I,T$ & scalar dimension divided by $g$, and output right weight
divided by $\eps$. On scalars the two conventions
agree. On a smoothed input $I$ acts by a kernel derivative.\\[2pt]
$\cH,\cA$ & completion of the bounded scalar bands and its part
realized by ordinary measurable functions in
\secref{sec:heatspace}. Equality of the two at $N=1$ is proved
only in \S\ref{sub:escape}.\\[2pt]
$\cH_j,\cP(j)$ & completion at fixed spin $j$ and its left
primary subspace in \secref{sec:packets}.
\end{tabular}
\end{minipage}
\end{center}

\section{Two ways to cut a four-point function}\label{sec:cuts}

We record the local assumptions in detail. They also fix the signs in a
calculation with a broken current. The following smaller class of assumptions
suffices when the gap is bounded below.

\subsection{Sphere conventions}\label{sub:conventions}
Work on the algebraic sum of joint energy spaces of a complex Hilbert space
with positive invariant form, antilinear in the first argument. The
commuting Virasoro algebras have the same charge $c$, adjoints
$L_n^*=L_{-n}$ and $\bar L_n^*=\bar L_{-n}$, and convention
\[
 [L_m,L_n]=(m-n)L_{m+n}+\frac c{12}(m^3-m)\delta_{m,-n}.
\]
Write $h=L_0$, $k=\bar L_0$, $H=h+k$, $S=h-k$, also using the letters
for eigenvalues. Both weights are nonnegative, $S$ is integral and the
subspace $H\le R$ is finite dimensional for each finite $R$. The zero
space of $H$ is spanned by the unit vacuum $\vac$. Put $\LL_n=L_n+\bar L_n$.
Conjugation $\Theta$ is an antiunitary involution fixing the vacuum and
stress states, preserving the two mode actions and the real-coordinate
products. Set $\cR=(-1)^S\Theta$. A real vector means a $\Theta$-fixed
one. A primary is killed by all strictly positive modes on both sides.

We use simple bosonic full local sphere data. Simplicity means
that the algebraic field modes have no proper nonzero invariant
graded ideal. We require that the state
field $Y(a,z)$ has the unit and creation identities, independent left
and right grading and translation covariance, skew symmetry and stress
Ward identities. We suppress the second coordinate $\bar z$.
The two radial products and the iterate, on any four finite-energy
labels, converge absolutely on their strict domains and are expansions
of one single-valued real analytic function off coincidences. The
invariant adjoint is radial reflection. In the local coordinate $1/t$ at
infinity a bra $a$ has label $\Theta a$. For a germ
$z+\lambda t/(1-bt)$ the jet acting on a state is
\[
 |\lambda|^H e^{\im\arg(\lambda) S}\exp(bL_1+\bar b\bar L_1).
\]
In particular $Y(a,1)^*=Y(e^{\LL_1}\cR a,1)$ as a form. We use
factorization with these charts on strict round cuts and the usual
local contour Ward operation. For clarity its left commutator is
\[
 [L_n,Y(a,z)]=\sum_{j\ge-1}\binom{n+1}{j+1}
                      z^{n-j}Y(L_j a,z).
\]
In skew symmetry the exchange is a half turn followed by the output
translation. These hypotheses concern all labels, including descendants.
For related full vertex algebra conventions see \cite{AMT}. We need no
assumption of world-sheet parity or of a fixed chiral algebra beyond the
stress tensors.

Throughout, the norm of $L_n$ from $H\le R$ to the full space is at
most $C(1+|n|)^2(1+R)$ for bounded $c$. Indeed for $n>0$ on a
weight space the squared raising norm differs from the squared lowering
norm by $2nh+c(n^3-n)/12$. The latter norm is bounded via the raising
norm one step below by adjunction. Iterate down to the bottom. In
particular any fixed power of the output energy or fixed list of modes
is paid for by a strict radial margin. The input for this observation
is the convergent reflected norm, obtained also by finite projection
and the absolute four-point expansion.

To spell out the normalization, $Y(\vac,z)=1$,
$Y(a,z)\vac=e^{zL_{-1}+\bar z\bar L_{-1}}a$,
$Y(L_{-1}a,z)=\partial_z Y(a,z)$ and similarly on the right.
The stress fields are $\sum L_n z^{-n-2}$ and its right analogue.
The coefficient on weight $(h',k')$ of $Y(a,z)b$, for homogeneous
labels, has powers $h'-h_a-h_b,k'-k_a-k_b$. Opposite
arguments mean a simultaneous shift of angle by $\pi$. In
particular
\[
 Y(a,z)b=e^{zL_{-1}+\bar z\bar L_{-1}}Y(b,-z)a
\]
in the grading expansion. For four labels the respective product
domains are $|z_1|>|z_2|>0$ and the reverse. The iterate
$Y(Y(a,z_1-z_2)b,z_2)$ uses $|z_2|>|z_1-z_2|>0$. In the body
we take geometric covariance and factorization on the cuts in
use as hypotheses. Appendices~\ref{app:recovery}--\ref{app:walls}
use initially only the finite-label identities, the three series
and their common continuation, including the state-field inversion
law. In our convention the latter is
\[
 Y(a,z)^*=Y\left(e^{\bar z\;L_1+z\bar L_1}
   |z|^{-2H}e^{2\im\arg(z) S}\cR a,1/\bar z\right).
\]

\subsection{The two columns}
We allow a multiplier $\lambda>0$ on a pair, always $\lambda^2$ on a
four-point test. Fix small $0<z<1$ and set
\[
 r=\frac{1-z}{1+z},\quad X=1-r^2,\qquad
 G=2^H e^{\LL_1},\quad D_r=X^H e^{-r\LL_1}.
\]
Define one vector and two linear functionals of a test $u$ by
\begin{align}
 F_r(a,b)&=\lambda Y(D_r a,r)b,\nonumber\\
 C(a,b)[u]&=\lambda\ip{a}{Y(u,1)b},&
 B_z(a,b)[u]&=C(a,b)[G z^{H/2}u].\label{eq:columns}
\end{align}
We take the Hilbert dual norm, initially on bands. Write $B_z(a)=B_z(a,a)$.
A mode such as $h$ on a column acts on the output, or on its test in
dual notation.

\begin{lemma}[Reflected comparison]\label{lem:pair}
For a $\Theta$-real orthonormal energy basis $(e_\nu)$ and
arbitrary finite inputs, with $z$ sufficiently small,
\begin{equation}\label{eq:mixed}
 \ip{F_r(a,b)}{F_r(d,l)}
 =\sum_\nu \ov{B_z(\cR a,\cR d)[e_\nu]}\, B_z(b,l)[e_\nu].
\end{equation}
In particular
\begin{equation}\label{eq:reflection}
 \|F_r(a,b)\|^2=\Re\ip{B_z(b)}{B_z(\cR a)},\qquad
 \|B_z(b)\|=\|F_r(\cR b,b)\|.
\end{equation}
If $\cR a=\pm a$ and $\cR b=\pm b$, then
\begin{equation}\label{eq:columnCS}
 \|F_r(a,b)\|\le\sqrt{\|B_z(a)\|\|B_z(b)\|},\qquad
 \|B_z(a,b)\|\le4\sqrt{\|B_z(a)\|\|B_z(b)\|}.
\end{equation}
For any $w$, $\Re\ip{B_z(w)}{B_z(a)}\ge0$ if $\cR a=\pm a$.
\end{lemma}
\begin{proof}
Write $J(t)=1/t$ and $\phi_r(t)=(r+t)/(1+rt)$. The direct
pairing uses germs $J,\id,\phi_r J,\phi_r$ with labels
$\Theta b,l,\Theta a,d$. Put $m(t)=(t-1)/(t+1)$, so $mJ=-m$
and $m\phi_r=z m$. In this chart the pairs sit at $\pm1$ and
$\pm z$. Split the dilation $z$ equally. Undoing $m$ on the outside
test gives $1+2t/(1-t)$, with jet $G$. On the inside the map
$-m^{-1}$ takes the two unit positions to $\infty,0$ and the
infinite test to the same germ at 1. On the original labels this
inserts the half turn. The new ket is $(-1)^S d$ and the new bra
is $(-1)^S a$. Reality of the test basis gives exactly the
conjugate in \eqref{eq:mixed}. The diagonal and $a=\cR b$
give \eqref{eq:reflection}.

For the estimates, normalize the two diagonal bounds
to one. Expand $F_r(\cR w,w)$ with $w=a+\im^j b$ for
$j=0,1,2,3$. Its norm is at most four by the first bound and
bilinearity. Polarize the sesquilinear functional $B_z$ and undo the
normalization. Zero bounds follow by taking arbitrarily small
positive upper bounds.
\end{proof}

\begin{lemma}[Separate energies]\label{lem:derivative}
For the same real inputs of definite spin parity, take
$(T,U)=(h,L_1)$ or $(k,\bar L_1)$. With $F=F_r$, $B=B_z$,
\begin{align}
 \Re\ip{B(b)}{T B(a)}+\frac Xr\|\sqrt T F(a,b)\|^2
 &=\Re\Big\langle F(a,b), F\big(((1+r^2)T/r+2U)a,b\big)
            \nonumber\\[-2pt]
 &\hspace{45mm}+\frac Xr F(a,Tb)\Big\rangle .\label{eq:twoT}
\end{align}
\end{lemma}
\begin{proof}
Vary $r$ in both middle germs on the left, and $\bar r$ in both
middle germs on the right. Off the real line this is a physical
four-point function, though the cut expression need no longer be
a norm. The Wirtinger derivative on one side at a real configuration
differentiates the two reflected copies. The separate Virasoro
adjoints there give twice the real part on the ket. Equivalently
the two local expansions are holomorphic in the two independent
parameters near the real configuration by strict margins and agree
on the physical totally real slice. Equality on just a real line
would be insufficient. Take the derivative in $\log z$ on that
ray. On the crossed cut the two half powers insert $T$. On the
direct cut write
\[
 F_r(a,b)=\lambda r^H Y((X/r)^H e^{-r\LL_1}a,1)r^{-H} b .
\]
Use $\dd r/\dd\log z=-X/2$, $\dd\log(X/r)/\dd\log z=(1+r^2)/(2r)$
and $e^{rU}Te^{-rU}=T+rU$. This gives \eqref{eq:twoT}.
The same computation by local contours at a real configuration
applies to finite lists in the two input discs, with mode actions on
the entire list.
\end{proof}

\section{What a diverging product would see}\label{sec:edge}

The point is to use positivity on a whole descendant space before
dividing out a singular vector. A column can have many small entries
and a large norm. All estimates in this section are for the norm on
the entire indicated band.

\subsection{A primary form at the bottom of an exchange}
For a Virasoro algebra of charge $c_*$, a highest exterior of weight
$u_*$ and a primary inserted at 1 of weight $l$, let $D_l$ be the
matrix of three-point entries on words on the exterior Verma space.
Normalize its top entry to one. It is a point form, distinct from
the usual Gram form unless $l=0$. The following recursions determine
it and fix our convention. For $p>0$,
\begin{align}
 C(L_{-p}a,b)[u]
  &= C(a,L_p b)[u]+ C(ha,b)[u]-C(a,hb)[u]\nonumber\\
  &\quad+p C(a,b)[hu]+\sum_{j=1}^p\binom{p+1}{j+1}C(a,b)[L_j u],
                 \label{eq:bra}\\
 C(a,L_{-p}b)[u]
  &=C(L_p a,b)[u]- C(ha,b)[u]+ C(a,hb)[u]\nonumber\\
  &\quad+p C(a,b)[hu]-\sum_{j\ge1}\binom{1-p}{j+1}C(a,b)[L_j u].
                 \label{eq:ket}
\end{align}
These follow from the Ward commutator, eliminating the derivative by
the grading identity. They hold also on the right or on the diagonal
with modes $\LL_n$ and weight $H$. For a highest test of weight $l$ the sums vanish, and $hu=l u$
on the left ray. Commute positives on the exterior by the
Virasoro relations. This gives real symmetric polynomial entries
$D_l(W,W')$ for negative words $W,W'$. No quotient is imposed.

\begin{lemma}[Bottom of the exchange]\label{lem:edge}
Consider a sequence of sphere data of bounded charges tending to
$(1,1)$ and real labels $v$ of definite spin parity. Allow the pair
multiplier to vary. Suppose the following hold at one fixed $z_0$.
\begin{enumerate}
\item The measures assigning mass $\|B_{z_0}(v)\Pi_{h,k}\|^2$ to
joint weights converge weakly to a nonzero finite measure $\nu$.
\item All columns $B_{z_0}(Av,Bv)$ for words in positive and zero
modes are bounded. They tend to zero in norm if a positive mode
occurs. In the other columns the zero modes can be replaced in norm
by fixed $h_*,k_*$, respectively, with vanishing error.
\end{enumerate}
Write $d=\min_{\supp\nu}(h+k)$. Then $D_d$ is positive semidefinite
on the diagonal Verma space of charge two and weight $h_*+k_*$.
If $h$ takes just one value $x$ on this bottom set, $D_x$ is
positive semidefinite for charge one and weight $h_*$. Likewise for
the right side. The same conclusions apply to disc insertions for
which the two cut identities and the indicated Ward operations hold
at the reference and each smaller fixed parameter, eventually along
the sequence.
\end{lemma}

\begin{proof}
On $H\le R$ both $G$ and $G^{-1}$ have norm at most $A^{1+R}$
for an absolute $A$ by the global mode bound. The identity with
$z_0^{-H/2}G^{-1}u$ gives
\begin{equation}\label{eq:Ccost}
 \|C(a,b)\Pi_{\le R}\|\le A^{1+R} z_0^{-R/2}\|B_{z_0}(a,b)\|.
\end{equation}
For any fixed exterior words reduce by \eqref{eq:bra}--\eqref{eq:ket}.
Only zero and positive modes act on the test. For a fixed word the
cost is polynomial in $1+R$ beyond \eqref{eq:Ccost}. Indeed the
negative binomial in \eqref{eq:ket} has polynomial growth, there are
at most $R$ contributing indices and each mode has polynomial
operator norm. The negative levels remaining on the two inputs
decrease at each step after commuting any positive exterior mode
through. Applying $G$ back costs a further $A^{1+R}$. Squaring and
summing on strips $n\le H<n+1$ with weight $z_1^n$ therefore gives
a uniform bound for each descendant column at some $0<z_1<z_0$.
The base of the exponential is independent of the words. The
constants and polynomial degrees need not be. This estimate alone
will also be used for bounded columns, without any vanishing hypothesis.

Choose $0<\delta<1$ with no limiting mass at $d+\delta$. The norm
of $B_{z_0}(v)$ below or at $d+\delta-1$ tends to zero. The same
is true for $C(v,v)$ there. On $H\le d+\delta$, every term with
a positive mode on the test therefore tends to zero in dual norm,
since the mode lowers by at least one. Terms with positive modes
on the base labels disappear by assumption. Thus on this band
\begin{equation}\label{eq:edgepoly}
 B_{z_0}(Wv,W'v)= B_{z_0}(v)D_l(W,W')+o(1)
\end{equation}
with $l=H$ or $h$ as a multiplier, and the stipulated limiting
exterior weights. Indeed this holds first for $C$. Every nondiagonal
term of $G$ also lowers by at least one.

Take a fixed real combination $w=\sum a_W Wv$, and write
$P(l)=\sum a_W a_{W'}D_l(W,W')$. For fixed $0<z<z_1$, apply
Lemma~\ref{lem:pair} to $B_z(w),B_z(v)$. Above $d+\delta$ the
pairing costs at most $C_w(z/z_1)^{d+\delta}$. Taking the sequence
limit first gives
\[
 \int_{H\le d+\delta}(z/z_0)^H P(l)\,\dd\nu
                   \ge -C_w(z/z_1)^{d+\delta}.
\]
Divide by the integral with $P=1$. It is at least
$(z/z_0)^{d+\delta/2}\nu(H<d+\delta/2)>0$. As $z\downarrow0$,
the tilted probability concentrates on the bottom set by the same
bound at each smaller increment. The variable $l$ is constant there
in the cases stated. This proves the assertion even at a continuous
edge. The only unit gap used here is the grade shift of a positive
mode.
\end{proof}

\subsection{A finite contradiction on a square exterior}

The Schur complement against the top on the words $L_{-n}$ is
\begin{equation}\label{eq:schur}
 \delta_{nm}\big(2nu_*+c_*(n^3-n)/12\big)-l\min(n,m)^2.
\end{equation}
For example for $n\ge m$ the point entry before subtraction is the
diagonal Gram term plus $(nl-m)ml$. This proves the formula by
symmetry. With $c_*\le2$ and $l\ge1$ the vector of ones on
$B\le n<2B$ gives at most $4B^2u_*-\tfrac38 B^4$, using
$\sum n^3\le15B^4/4$ on that range. A sufficiently large finite
$B$ contradicts positivity. A different test is needed as $l\downarrow0$.

We use the classical Benoit--Saint-Aubin singular vector and the
Feigin--Fuchs projection, cf.\ \cite{BSA,Kent,Wass}. We give the projection
calculation because evaluating the same polynomial twice at the same
weight would reverse the conclusion. At $c=1$, $u_*=m^2$, $m$ a
nonnegative integer, put $p=2m+1$. The first singular word $N_m$
with coefficient one on $L_{-1}^p$ is $f_p$ in the recursion
\begin{equation}\label{eq:bsa}
 f_0=1,\qquad f_r=\sum_{i<r}(-1)^{r-i-1}
           \left(\prod_{i<j<r}j(p-j)\right)L_{-(r-i)} f_i .
\end{equation}
It is used on a Verma highest vector. To check singularity directly,
write $\alpha=(p+1)/2$, $\beta=p/2+5/4$, and for $r<p$ divide
$f_r$ by $(-1)^r\prod_{j=1}^r j(p-j)$ to get $v_r$.
For $1\le r\le p$ put $R_r=\sum_{i<r}L_{-(r-i)}v_i$.
Then $R_r=r(r-p)v_r$ below $p$ and
$R_p=f_p/((-1)^{p-1}((p-1)!)^2)$. Induction gives
\begin{align*}
 L_1 R_r&=\big((r+2-\alpha)(r-1)(r-1-p)+2(m^2+r-1)\big)v_{r-1}\\
        &=r(r-p)(r-\alpha)v_{r-1},\\
 L_2 R_r&=\big((r+4-\beta)(r-2)(r-2-p)+4(m^2+r-2)\\
        &\hspace{37mm}+\tfrac12+3(r-1-\alpha)\big)v_{r-2}\\
        &=r(r-p)(r-\beta)v_{r-2}\qquad (r\ge2).
\end{align*}
Indeed commute the positive mode onto $v_i$ and use the preceding
steps with factors $i-\alpha$ or $i-\beta$. For the nonterminal
negative modes the resulting common coefficients are
$r+2-\alpha$ and $r+4-\beta$, respectively. The remaining terms
are precisely the displayed zero, central and $L_1$ terms.
Use $L_2R_1=0$ directly. At $p$ both lowerings are zero,
and they generate all positive modes.

The top of the bra may have
any weight $a$. Let $g_r$ be the corresponding point entry on
$f_r$ with inserted weight $x$, normalized by $g_0=1$. In
\eqref{eq:bsa} replace $L_{-(r-i)}$ by $m^2-a+i+(r-i)x$ by
\eqref{eq:ket}. Then
\begin{equation}\label{eq:g}
 g_p(a,x)=\prod_{j=-m}^m \big(x-(\sqrt a+j)^2\big).
\end{equation}
Indeed set $A_r=g_r/\big((-1)^r\prod_{j=1}^r j(p-j)\big)$ for
$r<p$. For $\delta=z\,\dd/\dd z$, $A(z)=\sum A_r z^r$, the recursion
through the resonant index has equation
\[
 \delta(\delta-p)A=\frac z{1-z}(m^2-a+\delta)A+
                         \frac{xz}{(1-z)^2}A .
\]
At $r=p$ the right coefficient is
$g_p/\big((-1)^{p-1}((p-1)!)^2\big)$. With $b^2=x$, substitute
$A=(1-z)^b U$ and divide by $z/(1-z)$ and the unit series $(1-z)^b$.
The resulting equation is
\[
 z(1-z)U''+(1-p-(2b+2-p)z)U'-((b-m)^2-a)U=0.
\]
All earlier residuals vanish, so the first obstruction is unchanged
after lowering the index by one. The new recursion is
$r(r-p)U_r=((b-m+r-1)^2-a)U_{r-1}$. Its obstructing numerator is
$\prod_{j=-m}^m((b+j)^2-a)$. Pair opposite $j$ to obtain
\eqref{eq:g}. This is a finite coefficient calculation.

Reflect once and apply \eqref{eq:g} again with the singular bra,
now highest of weight $(m+1)^2$. By linearity even if the first
factor vanishes,
\begin{equation}\label{eq:singpair}
 D_x(N_m,N_m)=g_p(m^2,x)g_p((m+1)^2,x)
   =x\big(x-(2m+1)^2\big)\prod_{j=1}^{2m}(x-j^2)^2 .
\end{equation}

\begin{corollary}\label{cor:edge}
If either exterior weight in Lemma~\ref{lem:edge} is the square of
a nonnegative integer, then $d=0$.
\end{corollary}
\begin{proof}
The diagonal test \eqref{eq:schur} gives $d<1$. Integral spin and
nonnegative weights then give the unique split $(d/2,d/2)$ on the
bottom set. For $0<d<1$ formula \eqref{eq:singpair} is strictly
negative on the square side. The singular word cannot be discarded
using its zero norm in a limiting ordinary Gram form.
\end{proof}

\section{A fixed gap would give two limiting currents}\label{sec:thermal}

We first treat sequences with $c_i>1$, $c_i\to1$ and $g_i\ge\gamma>0$.
The modular assumption is used only in this section. Write $Z(t)=\Tr e^{-tH}$.
A limiting current here means a vector at $(1,0)$ or $(0,1)$ in a
limiting weight list. Its products still have to be constructed.

\subsection{Tight spectra}
We use standard unitary Virasoro representation theory
\cite[\S\S1,9]{Wass}. With $P_{\rm osc}(x)=\prod_{n\ge1}(1-x^n)^{-1}$,
the unshifted irreducible character just above one is
$x^aP_{\rm osc}(x)$ for a positive highest weight $a$ and $(1-x)P_{\rm osc}(x)$
for $a=0$. At one the exceptional weights are $a=j^2$,
$2j\in\Z_{\ge0}$, with character
$(x^{j^2}-x^{(j+1)^2})P_{\rm osc}(x)$. The other characters are full.
Decomposition into joint irreducibles follows by orthogonal
complements to descendants, in increasing total energy. Finite bands
and adjunction suffice.

Put $P(t)=P_{\rm osc}(e^{-t})$, $T=2\pi$, and $u=4\pi^2/t$ for $0<t<T$.
The character bounds, followed separately by modular inversion and
the physical gap, give
\begin{align*}
 Z(t)&\ge (1-e^{-t})^2 P(t)^2 Z(T)/P(T)^2,\\
 Z(t)&=e^{(u-t)c/12} Z(u)
       \le e^{(u-t)c/12}\big(1+e^{-(u-T)\gamma} Z(T)\big).
\end{align*}
For the first inequality compare highest weights at $t$ and $T$,
allowing both vacuum subtractions. By the Dedekind eta transformation,
$P(t)=\sqrt{t/(2\pi)}e^{(u-t)/24}P(u)$. The lower coefficient of
$Z(T)$ has order $t^3 e^{u/12}$. With $(c-1)/12<\gamma/2$ the
upper coefficient is less than half this at a sufficiently small
fixed $t$, uniformly. Thus $Z(T)$ and then $Z(s)$ at every fixed
$s>0$ are uniformly bounded, by monotonicity and inversion.

Counts on every finite band are now uniformly bounded. A diagonal
subsequence gives limiting lists with multiplicity, including the
incoming highest labels, keeping a flag for an exactly zero weight
on each side. Order by energy, refine ties and allow labels to escape
to infinity. On strict heat tests the tail above $R$ costs at most
$e^{-sR/2}Z(s/2)$, even with an angle. Hence the limiting trace is
modular at one, with one vacuum. Denote its unshifted heat trace
again by $Z$.

\subsection{Recurrence after removing oscillators}
In two grading variables multiply the full limiting character by
$P_{\rm osc}(x)^{-1}P_{\rm osc}(y)^{-1}$, writing its locally finite coefficients as
$N_{h,k}$. Every incoming module contributes
\[
 x^a y^b(1-x)^{\delta_L}(1-y)^{\delta_R},
\]
where $a,b$ are the limiting top weights and $\delta_L,\delta_R$
the exact vacuum flags. Thus any negative coefficient has $h=1$ or
$k=1$. Taking a positive incoming weight to be an exact vacuum
before the limit would spoil the argument.

Use the separately even signed measure and Fourier transform in the
normalization of \cite[\S2]{EL},
\begin{align*}
 \rho &=\tfrac14\sum_{h,k}N_{h,k}
         \sum_{\sigma,\tau=\pm1}\delta_{(\sigma\sqrt h,\tau\sqrt k)},\\
 (\mathcal F f)(p,r)&=2\int_{\R^2} e^{4\pi\im(pp'-rr')}
                             f(p',r')\,\dd p'\,\dd r'.
\end{align*}
This measure has variation $O(R^6)$ on radius $R\ge1$. Indeed each
top contributes variation at most four. The number through energy
$R^2$ is at most
$e^{tR^2}(1-e^{-t})^{-2}Z(t)/P(t)^2$. At $t=R^{-2}$ the ratio is
$O(1/t)$ by inversion at one. The axis sign choices add with their
multiplicities.

For $G_\zeta(p,r)=e^{2\pi\im(\zeta p^2-\bar\zeta r^2)}$ in the upper
half-plane, $\mathcal F G_\zeta=|\zeta|^{-1} G_{-1/\zeta}$.
The partition function is $\rho(G_\zeta)/|\eta(\zeta)|^2$. Modular
inversion gives $\rho(\mathcal F G_\zeta)=\rho(G_\zeta)$. Derivatives
in both real parameters at $\zeta=\im/2$ give equality on
$p^{2a}r^{2b}e^{-\pi(p^2+r^2)}$ for all nonnegative integers $a,b$.
These span a dense subspace of separately even Schwartz functions
by the Hermite expansion. Indeed powers of the oscillator give rapidly
decreasing coefficients, while the ladder identities and Sobolev
inequality give polynomial bounds on every fixed Schwartz seminorm
of its normalized eigenfunctions. The other parities vanish on both
sides. Thus the equality holds on all Schwartz tests.

For $0\le f\in C_c^\infty(\R^2)$ and all sufficiently large integers $n$,
\[
 0\le\rho(f(\cdot-n(1,1)))=
    \sum_{p,r}\rho\{(p,r)\}(\mathcal F f)(p,r)e^{4\pi\im n(p-r)}.
\]
The support has left both exceptional strips. The sum converges
absolutely uniformly in $n$. For each finite list of frequencies
there are arbitrarily large simultaneous returns of the phases to
a prescribed neighborhood of one, by subtracting two far-apart
visits to a small ball on a finite torus. Approximate the sum by
finite lists, then take these returns. The limit $\rho(f)$ is
nonnegative. Thus all $N_{h,k}\ge0$. In particular the two current
counts are $1+N_{1,0}$ and $1+N_{0,1}$. This application of
almost periodicity uses the discrete transform after smoothing.
It requires neither exact periods nor uniform separation of high
momenta. The argument has used the full trace, including the angular
variable, throughout.

\section{Products on the square sector}\label{sec:selection}

From now until the end of the fixed-gap argument it suffices to
assume uniform counts on bounded bands, a common positive gap and
the two current labels. The selected space below need have no
modular partition function.

\begin{proposition}\label{prop:sector}
In the sequence of \secref{sec:thermal} there is a subsequence on
which the limiting joint Virasoro modules with highest weights
$(m^2,n^2)$, $m,n\in\Z_{\ge0}$, carry closed, unitary four-point
products. All their finite-grade matrix entries are limits of the
corresponding physical ones, including entries on unit vectors
arising from descendants with vanishing original Gram eigenvalues.
\end{proposition}

\begin{proof}
\head{Selection.}
Keep each incoming copy separate and use orthonormal real frames on
each of its grades. Each grade has fixed eventual dimension by the
flags. The mode bounds and diagonal extraction give convergence of
every fixed mode between finite grades. The relations and adjoints
pass to the limit. A positive ray tending to $m^2$, even when $m=0$,
splits there by
\begin{equation}\label{eq:telescope}
 x^{m^2}P_{\rm osc}(x)=\sum_{j\ge m}(x^{j^2}-x^{(j+1)^2})P_{\rm osc}(x).
\end{equation}
This follows by unitary decomposition and triangular character
subtraction. An exact vacuum ray stays irreducible. A nonsquare
integer top remains irreducible, and a noninteger top has no integer
weight. Thus the desired space $\cD$ consists of the limits of
\emph{whole} incoming modules whose limiting top weights are both
integer squares. This decision is made for each bounded list.
At the same weight there may be descendants from other modules.
They are excluded.

\head{Uniform bounds.}
We prove boundedness of $\|B_z(v)\|$, with multiplier one, on real
orthonormal bases of all selected grades up to any fixed limiting
total degree, for some common small $z>0$. Mixed estimates follow by
\eqref{eq:columnCS} and the finite counts. A reference $z$ can
always be decreased by test damping. Induct on the integer degree,
starting with the vacuum.

Within each incoming module grade, lift a basis of the limiting
descendant space by the same fixed negative words and linear
combinations on lower vectors. All terms have the same exact
weights within that grade. The chosen limiting Gram is invertible.
The lifts have bounded columns at a smaller fixed reference by
\eqref{eq:Ccost} and the descendant estimate in
Lemma~\ref{lem:edge}, since the positive and zero words on the
lower inputs stay in the preceding bands. Orthonormalization now
costs a bounded matrix. Complete this frame orthonormally within
the grade. The new vectors limit to primaries by adjunction.

For one such unit vector $v_i$ suppose $M_i=\|B_z(v_i)\|\to\infty$.
Divide pairs by $M_i$. Words with a positive mode acting on $v_i$
land with bounded norm in earlier grades. The mixed divided
columns involving them cost $O(M_i^{-1/2})$ or less. The zero
modes are exact scalars. The divided diagonal norm is one.
Add the two identities \eqref{eq:twoT} on identical inputs.
The right side is bounded by the energy bound on the inputs and
the mixed bounds just proved. Both output terms on the left are
nonnegative. Thus the divided crossed laws have bounded first
moment, giving a weak probability limit on a subsequence.
Its vacuum mass is zero since the physical vacuum amplitude before
division is one. The common gap places its support above zero,
contradicting Corollary~\ref{cor:edge} on the limiting square
exterior. This finishes the induction. In particular we never
invert a Gram matrix on a disappearing direction.

For all larger direct radii $r<1$ the bounds follow by crossed
damping and \eqref{eq:reflection}. Invert the finite input jets
there, and use output damping and bounded inverse input dilations
at smaller radii. We obtain, for each $0<t<1$ and fixed finite
selected bands,
\begin{equation}\label{eq:selected}
 \|t^H Y_i(a,1)b\|\le C_t\|a\|\|b\|.
\end{equation}
All physical outputs are included. Equation \eqref{eq:Ccost}
also bounds $\ip{a}{Y_i(u,1)b}$ uniformly on arbitrary unit tests
in each fixed band. Extract all these three-point coefficients.

\head{No leakage.}
Take limiting primaries $a,b$ in $\cD$ with left weights $n^2,m^2$
and an arbitrary limiting primary test of weight $x$ on the left.
The word $N_m b_i$ on convergent lifts has norm tending to zero
by the limiting Gram. It is still in the selected family. Its
entry therefore tends to zero by the unscaled estimates just proved.
Use \eqref{eq:ket} on this word in the limit. The positive modes
on the bra and test vanish in their own fixed bands. Thus a nonzero
top entry requires $g_p(n^2,x)=0$ in \eqref{eq:g}. This forces
$x$ to be an integer square. The right side gives the same
restriction. It is at this stage that the ordinary null relation
can be used.

For exterior descendants first use \eqref{eq:bra}--\eqref{eq:ket}.
With highest exteriors a test translation is fixed by the grading
identity. Move a test $L_{-j}$, $j\ge2$, off the insertion at 1
by the contour of $(z-1)^{1-j}$. At infinity the resulting vector
field acts by positive modes in the reciprocal chart. At zero it
leaves only a zero or translation, the latter removable by the
constant field and the grading identity on the lower test. The
right reduction is identical. Hence all entries to the complementary
irreducibles vanish. Permuting the test position uses a fixed
Möbius change of chart with finite jets, preserving these families.

\head{Full channel equality.}
Each strict two-pair cut uses columns as in \eqref{eq:selected}
after fixed jets. To see the norm bound with general positions
inside the cut, move one point to zero by a disc automorphism.
The output action is unitary by reflection and covariance, and
the input jets are finite on the chosen bands. Take this
norm bound also on a smaller concentric disc still containing
the pair, on each side of the cut separately. The two radial
margins, expressed now in the original cut chart, give
a tail $C e^{-\delta R}$ above energy $R$ with $\delta>0$, also
for any fixed derivatives after reducing the margin. Every
configuration of four distinct points locally admits such a cut,
for instance by ordering distances from a generic center in a
sphere chart. Take the finite-band limits first. The complementary
terms vanish and the resulting sums agree on overlaps by physical
crossing. This also gives the iterated channel by taking its pair
inside a disc first. The vacuum, adjoint, grading, skew and
stress identities pass by the same estimates. The limiting
products close on $\cD$, as asserted.
\end{proof}

\section{The current algebra and its nearly chiral ancestors}\label{sec:currents}

\subsection{Exact currents and limiting products}
A unit Hermitian left current $J$ is a primary of weight $(1,0)$
with $\Theta J=-J$. Its opposite translation is zero in norm.
A weight-one vector is primary by positivity and the vacuum
translation relation. The singular self-product has only the double
pole with coefficient one. Indeed the simple pole is zero by skew
symmetry, since the derivative of the vacuum vanishes. These
statements also follow by applying the grading and translation
identities coefficient by coefficient. In particular a chiral
field has integer powers by locality. Comparing two radial orders
by a small contour gives
\[
 [J_n,J_m]=n\delta_{n,-m},\qquad J_n^*=J_{-n},\qquad
 [L_n,J_m]=-mJ_{n+m}.
\]
Here $J(z)=\sum_n J_n z^{-n-1}$. A right current $B$ commutes with
it, as the mixed product is regular. The contour calculations can
be made with arbitrary finite bra and ket in four-point channels.
Holomorphicity, single-valuedness and strict cuts justify the
contour moves.

The state $T^J=\tfrac12 J_{-1}^2\vac$ has modes
$L_n^J=\frac12\sum_j :J_{n-j}J_j:$ by taking the regular term
of the self-product. Positive indices go to the right. The sums
are finite on finite bands. These modes give the same commutator
with $J_m$ as $L_n$. They have charge one. For example double
contraction of the two normal products gives $\frac12(z-w)^{-4}$,
and single contraction gives $2T^J(w)/(z-w)^2+\partial T^J(w)/(z-w)$.
Equivalently commute the two mode sums using the oscillator relations.
The difference $L_n-L_n^J$ commutes with the oscillator modes,
hence with $L_m^J$, and forms a Virasoro algebra of charge $d=c-1$
with vacuum and adjoints. On the vacuum the combination of its
negative words
\[
 -108(6)-264(4,2)+93(3,3)+64(2,2,2)
\]
has squared norm $12d(2d-1)(128d+6943)$, where a tuple denotes the
product of the corresponding negative modes, left to right.
One computes it by commuting the reflected word through, replacing
a matching pair at remaining level $b$ by its commutator
$2nb+d(n^3-n)/12$ in addition to the reversed pair.
This excludes every exact current for $1<c<3/2$. At $c=1$ the
residual stress state already has norm zero, so the stress is
$T^J$. The same applies on the right.

\subsection{A small lattice sufficient for the proof}
Take one Hermitian unit current on each ray of $\cD$, available by
\secref{sec:thermal}. Diagonalize $J_0,B_0$ on finite bands with
eigenvalues $\sqrt2(p,r)$. Joint oscillator tops and their Fock
spaces give an orthogonal decomposition by successively removing
descendants. Indeed oscillator commutation gives the positive
diagonal Fock Gram on each top and the remaining orthogonal
complement at the next energy is killed by positive modes.
The stress equalities give top weights $(p^2,r^2)$, and oscillator
tops are Virasoro primaries. Thus $p,r$ are integers by selection.
The neutral top is unique.

For tops of charges $(p,r),(p',r')$ the product is a top product
of summed charge acted upon by
\begin{equation}\label{eq:fock}
 z^{2pp'}\bar z^{2rr'}\exp\left(
  \sqrt2\sum_{n>0}(p J_{-n}z^n+r B_{-n}\bar z^n)/n\right).
\end{equation}
Indeed positive current modes act on the product by the corresponding
scalar eigenvalues $\sqrt2p z^n,\sqrt2r\bar z^n$ by the current
Ward identity. Strip the exponential to obtain a highest vector.
The zero modes add charges and grading fixes the powers. Commuting
the current contours off either input determines every descendant.
In the four-point comparison the contractions sum
$\sum_{n>0} t^n/n=-\log(1-t)$ in their strict regions. The factors
left after top projection are the same pairwise powers in both
channels, for example
$z^{2p_1p_3} w^{2p_2p_3}(z-w)^{2p_1p_2}$ on the left for the
points $z,w,0$. Thus the top product is associative and commutes,
the exponents being even.

For a unit top $u$, the inverse-charge partner $\cR u$ has top
product one with it by the invariant form. Multiplication by $u$
on tops is therefore invertible, with adjoint multiplication by
$\cR u$ by the same three-point identity. This proves both
multiplicity one, by comparison to the neutral space, and closure
of the charges as a subgroup $\Lambda\le\Z^2$. Choose unit lifts
of a free basis of $\Lambda$ and their inverse partners. Their
products fix phases with all top constants one. We may now compute
entries in the larger oscillator system on $\Z^2$ and restrict to
$\Lambda$. No modularity or completeness of $\Lambda$ in the full
theory is assumed.

We spell out this auxiliary calculation. On one ray the three
currents have charges $0,\pm1$. For the two charged tops $u^\pm$
the products from \eqref{eq:fock} give the double pole one
and simple pole $\pm\sqrt2 J$ against $u^\mp$. Together with
$J(z)u^\pm(w)\sim\pm\sqrt2\,u^\pm(w)/(z-w)$ these give, in oriented
Hermitian Cartesian axes, zero-mode matrices
\[
 Q_a=\im\sqrt2 F_a,\qquad F_a v=e_a\times v
\]
on the current triplet. The oscillator formulas define the auxiliary
action also on missing charges. Explicitly a charge $p$ field uses
the creation exponential in \eqref{eq:fock}, the annihilation
exponential $\exp(-\sqrt2 p\sum_{n>0}J_n z^{-n}/n)$, the input
power $z^{\sqrt2 p J_0}$ and a leftmost charge shift. Commutation
of these exponentials gives the stated poles, so the zero modes
act as derivations and commute with Virasoro by weight-one
primarity. This calculation uses only Laurent series with integral
exponents. At primary weight $j^2$ the labels are $-j,\ldots,j$
once each by \eqref{eq:telescope} applied to the full Fock characters.
They give a single spin-$j$ representation, since the highest label
accounts for all of them. In the weight basis with real positive
ladder entries the adjacent entry of $Q_x$ from $p$ to $p+1$ is
$\sqrt{(j-p)(j+p+1)/2}$. On two rays take tensor products and
keep labels in $\Lambda$.

\subsection{A derivative on a moving space}
All limiting currents come from physical primaries. Any nonzero
lowering near weight $(1,0)$ would have to approach the vacuum,
forbidden by the gap or the vacuum translation. Choose orthonormal
Hermitian primary eigenbases $J_{a,i},B_{b,i}$ converging to the
left and right currents, respectively, with weights
$(1+\eps_{a,i},\eps_{a,i})$, $(\eta_{b,i},1+\eta_{b,i})$.
The small weights are strictly positive by the residual stress
test. Put
\begin{align}
 D_{a,i}&=\bar L_{-1}J_{a,i}/\sqrt{2\eps_{a,i}},&
 E_{b,i}&=L_{-1} B_{b,i}/\sqrt{2\eta_{b,i}},\nonumber\\
 s_i&=\max_{a,b}\{\sqrt{2\eps_{a,i}},\sqrt{2\eta_{b,i}}\},&
 (\alpha_a,\beta_b)&=\lim_i
                  (\sqrt{2\eps_{a,i}},\sqrt{2\eta_{b,i}})/s_i .
                      \label{eq:break}
\end{align}
Pass to subsequences for all finite limits. The two lists together
are orthonormal by the global commutators, including cross
orthogonality by opposite primarity. Their limits $D_a,E_b$ are
primary at $(1,1)$ since all positive lowerings tend to zero.
In a Hermitian marginal basis $\im D_a,\im E_b$ are real, since
$\Theta$ negates the original currents and commutes with the modes.

On any packet of states tending to a single weight $(h_0,k_0)$,
integral spin gives the same shift $K_i=h-h_0=k-k_0$.
Write $A_i(u)$ for the compression of $Y_i(u,1)$ to this packet
or a subspace reducing $K_i$. The derivative identity is exact,
\begin{equation}\label{eq:shift}
 \sqrt{2\eps_{a,i}}\,A_i(D_{a,i})=
 [K_i,A_i(J_{a,i})]-\eps_{a,i} A_i(J_{a,i}),
\end{equation}
and similarly for $E,B$. Only the energy has to reduce the subspace.
For selected packets with converging frames the insertions tend to
the corresponding $A$ by Proposition~\ref{prop:sector}. If
$K_i/s_i\to V$, then $[V,A(J_a)]=\alpha_a A(D_a)$ and
$[V,A(B_b)]=\beta_b A(E_b)$. On the full marginal packet $M_i$
tending to $(1,1)$, such a $V$ kills both derivative lists since
their shifts are $O(s_i^2)$. If $\|K_i\|/s_i\to\infty$, division
by $\|K_i\|$ instead gives a norm-one limit commuting with both
current lists and still killing those derivatives. All of $M_i$
is selected since only 0 and 1 can be limiting ancestors on either ray.

\section{How many marginal shifts can survive?}\label{sec:marginal}

There is one current or there are three on each side, according
to absence or presence in $\Lambda$ of the corresponding unit axis
charge. A single axis in $\Lambda$ precludes any $(\pm1,\pm1)$
charge, since subtraction would give the other axis. The marginal
space $M$ would then have dimension three and contain four
orthogonal derivatives. We treat the two remaining cases.

\subsection{Both triples}
Here $\Lambda=\Z^2$ and $M=\C^3\otimes\C^3$. The insertion of a
marginal tensor $T$ on $M$ is
\[
 \mathcal H(T)=\sum_{a,b}T_{ab}\,Q_a\otimes Q_b .
\]
Indeed it is the product of the two zero modes. This map is
injective. In the unbounded alternative after \eqref{eq:shift},
the limit would be a scalar by the joint commutant on the two
triplets and have a kernel. Hence we can take $K_i/s_i\to V_M$.
The commutators with both triples are in the range of $\mathcal H$.
The range and its Hilbert--Schmidt orthogonal complement are
invariant under these commutators. Consequently the component
in the complement is scalar. For a real matrix $T$ and real
$\lambda$ we have
\begin{equation}\label{eq:triple}
 V_M=\lambda I+\mathcal H(T),\qquad
 \alpha_a D_a=-\im\sqrt2 F_aT,\qquad
 \beta_b E_b=-\im\sqrt2 T F_b^{\mathsf t}.
\end{equation}
Here the eigenbases of the currents themselves are used as axes,
choosing orientations by signs. Hermiticity gives reality of $T$,
and a maximal ratio in \eqref{eq:break} gives $T\ne0$.
The cross inner products vanish. Since
\[
 \Tr((F_aT)^{\mathsf t}T F_b^{\mathsf t})=-2\cof_{ab} T
\]
by contraction of alternating symbols, $T$ has rank one.
Rotate its two factors to $z,z$. The span of the scaled derivative
lists contains $z^\perp\otimes z$ and $z\otimes z^\perp$, on which
$\mathcal H(T)$ is zero. This forces $\lambda=0$. The kernel of a
nonzero multiple of $Q_z\otimes Q_z$ has dimension five. It cannot
contain all six unscaled orthogonal derivatives.

\subsection{Only the two neutral currents}
Use $J,B,D,E$ without axis indices. Besides $N=J_{-1}B$ the
marginal space contains at most two real planes, corresponding to the
conjugate pairs of charges $(1,1)$ and $(1,-1)$. The derivatives
are orthogonal to $N$. Indeed $N_i=P_{M_i}Y_i(J_i,1)B_i$ tends to
$N$. The entry against $D_i$ vanishes already at finite $i$
because the top coefficient of $J_i,J_i,B_i$ vanishes. Exchanging
the identical primaries contributes the odd phase
$(-1)^{S_{B_i}-2S_{J_i}}$. All its descendant coefficients vanish
by Ward identities. Exchanging the two copies of $B_i$ gives the
other orthogonality.

Also $\ip{D}{J_0 E}=\ip{D}{B_0 E}=0$. For the first, move the
translation on $E_i$ off the ket, using $L_1D_i=0$. The result is
\[
 \ip{D_i}{Y_i(J_i,1)E_i}=
           \sqrt{\eta_i/2}\,\ip{D_i}{Y_i(J_i,1)B_i}\longrightarrow0 .
\]
For the second interchange rays and take adjoints. The two zero
modes induce alternating forms on the planes with opposite relative
signs. Thus the projections of $\im D,\im E$ are collinear in each
plane. Both planes are required for two independent vectors. The
two charges generate the even subgroup
$\{(p,r):p+r\in2\Z\}$ and any further coset would give both axes.

In Cartesian coordinates $M=\C N\oplus X$ with
$N=z\otimes z$ and $X=z^\perp\otimes z^\perp$. A divergent
alternative in \eqref{eq:shift} would be diagonal in the joint
charge basis and vanish on $X$. Indeed each conjugate pair supports
a nonzero real projection of at least one derivative and thus has
both complex coordinates tested. To control the remaining line use
the exact identity
\[
 (K_i-\eps_i-\eta_i)N_i=
 P_{M_i} L_{-1}Y_i(J_i,1)B_i
     -\sqrt{2\eta_i}\,P_{M_i}Y_i(J_i,1)E_i .
\]
In the first term only the single $B_i$ line near $(0,1)$ can
contribute before translation. Its translation has norm
$\sqrt{2\eta_i}$. Both relevant coefficients are bounded by
Proposition~\ref{prop:sector}. Division by $\|K_i\|$ therefore
kills $N$ too, contradicting norm one.

Take $K_i/s_i\to V_M$. The $X,X$ block commutes with both charges
since insertions from $X$ exchange the two summands. It kills the
derivatives and is zero by the same charge argument. Reality of
$K_i$ gives a real symmetric limit. The off-diagonal column is
$\mathcal H(T)N=-2(F_z\otimes F_z)T$ for a unique real $T\in X$.
The additional diagonal $\lambda P_N$ commutes with both charges.
The last two identities of \eqref{eq:triple} therefore apply on
the $z$ axes, by injectivity on $X$. They give $\det T=0$ on the
two-dimensional factors and $T\ne0$. The two ratios have the same
size, hence both equal one. After rotations around $z$ we obtain
\begin{equation}\label{eq:even}
 V_M=\lambda P_N+t\, Q_x\otimes Q_x|_M,\qquad
 T=t\,x\otimes x,\qquad t=1/\sqrt2 .
\end{equation}
This has rank exactly two by its $zz,yy$ block.
The same derivative tensors act on every even restriction of a
primary multiplet by the commutators
\begin{equation}\label{eq:otherH}
 A(D)=[H_0,Q_z^{(L)}],\quad A(E)=[H_0,Q_z^{(R)}],
 \qquad H_0=t\,Q_x^{(L)} Q_x^{(R)} .
\end{equation}
This follows by inserting the two current products in the auxiliary
system before restricting to even parity. The individual zero modes
preserve Virasoro primaries. No shift bound on the new multiplet
is implied here.

\section{Seven lines and a fourth singular value}\label{sec:seven}

\begin{theorem}[Fixed-gap obstruction]\label{thm:fixed}
Under the four-point hypotheses of \S\ref{sub:conventions}, no
sequence with $c_i>1$ tending to one, a common positive gap and
uniform counts through each fixed energy can have limiting current
labels on both rays. In particular, with finite traces and the full
modular partition function, the first positive dimension must tend
to zero along any sequence approaching one from above.
\end{theorem}

\begin{proof}
Only the even case \eqref{eq:even} remains. At primary weight
$(4,0)$ its magnetic labels satisfy $|p|\le2,r=0,p+r$ even,
giving three lines. At $(4,1)$ we have $|r|\le1$ instead, giving
seven lines.

\head{Two injection tests.}
In the auxiliary system a chiral weight-four primary acts on the
triplet by a traceless symmetric matrix $S$ up to a common nonzero
scalar. Indeed zero-mode covariance gives an intertwiner, the
spin-two representation occurs once in the matrix space as the
traceless symmetric part, and the extreme charge-two top takes
the charge $-1$ top nontrivially to $+1$ by \eqref{eq:fock}.
Thus insertion on $M$ is injective on the seven. Three directions
are $S\otimes Q_z$ with $S$ block diagonal for $z^\perp,z$.
Their $X,X$ blocks recover the symmetric two-by-two part and
hence the last entry by trace. The other four are the two symmetric
off-diagonal $xz,yz$ matrices tensored with $Q_x,Q_y$. Their
images of $N$ are independent in $X$.

On the three, insertion is $S\otimes I$ with $S$ block diagonal.
Commutation with \eqref{eq:even} implies $Sy=S_{zz}y$ by acting
on $N$. Tracelessness and symmetry leave only the line
$\diag(-2,1,1)$. The unknown $\lambda$ has dropped out.

\head{Small shifts.}
A physical top $W_i$ of weight $(4+\xi_i,\xi_i)$ on the way to
the three has $\xi_i\ge0$. If $\xi_i>0$ its opposite translation
divided by $\sqrt{2\xi_i}$ tends on a subsequence to a unit primary
on the seven, by positive lowerings. By the first injection test
its insertion norm on $M_i$ stays bounded below. Applying the
analogue of \eqref{eq:shift} on $M_i$ gives
$\sqrt{\xi_i}\le C(s_i+\xi_i)$ and hence $\xi_i=O(s_i^2)$.
If $\xi_i=0$ the insertion commutes with $K_i$ on $M_i$ and
therefore in the limit with \eqref{eq:even}. The second test
bounds the number $e$ of such exact lines by one. Pass to a
subsequence with all flags fixed.

There are two broken current modules and three further physical
tops tending to $(1,1)$, by \eqref{eq:telescope} and $\dim M=5$.
At $(4,0)$ one line comes from the left current, leaving two
physical tops. Applying \eqref{eq:telescope} separately to both rays
now gives this accounting for the seven.
\[
\begin{array}{lcc}
\text{limiting ancestor}&\text{lines}&\text{physical shift}\\ \hline
 (1,0),(0,1)&2&\eps_i,\eta_i\\
 (1,1)&3&\text{other shifts on }M_i\\
 (4,0),\ \xi_i>0&2-e&O(s_i^2)\\
 (4,0),\ \xi_i=0&0&\text{none}\\
 (4,1)&e&\text{unrestricted}
\end{array}
\]
The last count is by subtraction. The vacuum gives none. Nonsquare
integer ancestors may supply states, but cannot supply primaries
there. Lift each of the seven primary lines by a unit vector in
its own incoming module grade using Proposition~\ref{prop:sector}.
They are orthonormal, have the indicated exact shifts, and their
span reduces $K_i$. They need not be original primaries. For
$V_i=K_i/s_i$ on this moving span, \eqref{eq:even} and the table
give, with decreasing singular values,
\begin{equation}\label{eq:sv}
 \sigma_4(V_i)\longrightarrow0,\qquad \sigma_2(V_i)=O(1).
\end{equation}
In fact at most two of the five marginal shifts divided by $s_i$
have nonzero limits and at most one further line is uncontrolled.

\head{Moving frame.}
On that span take $C_i$ to be the Hermitian part of
$A_i(J_i)+4 A_i(B_i)$. Equations \eqref{eq:shift} and
\eqref{eq:otherH} give
\[
 C_i\to C=Q_z^{(L)}+4Q_z^{(R)},\qquad
 [V_i,C_i]\longrightarrow[H_0,C] .
\]
Taking the Hermitian part on the insertion side takes the
skew-Hermitian part on the commutator side, leaving this limit
unchanged. The eigenvalues of $C$ in units of $\sqrt2$ are
$0,\pm2,\pm3,\pm5$, all distinct. Diagonalize $C_i$ first, choosing
converging phases and the ladder convention of
\secref{sec:currents}. Division by the nonzero limiting differences
shows that every off-diagonal entry of $V_i$ in these bases converges
to the corresponding entry of $H_0$. Replacing $C_i$ by $C$ in
the commutator before this division would have no justification.

Since the off-diagonal part is bounded, \eqref{eq:sv} implies by
the singular-value triangle inequality that all but possibly one
diagonal entry stay bounded on a subsequence. No real structure
on the chosen lifts is needed. Number the labels starting at zero,
\[
 (-2,0),\ (2,0),\ (-1,-1),\ (1,-1),\ (-1,1),\ (1,1),\ (0,0).
\]
For each index to avoid, the following strings list ordered rows
and columns of a four-by-four submatrix, each digit a single index.
\[
\begin{array}{c|ccccccc}
 \text{avoid}&0&1&2&3&4&5&6\\ \hline
 \text{rows}&6132&6023&1340&0251&1320&0231&0123\\
 \text{columns}&4516&5406&5164&4065&5162&4063&4501
\end{array}
\]
Indeed the only nonzero off-diagonal entries of $H_0$ join
simultaneously adjacent labels on the two rays. Their values are
$1$ from $|p|=2$ to $|p|=1$ and $\sqrt{3/2}$ from $p=0$ to
$|p|=1$. In each displayed minor the four pivot positions use
such edges, the strictly lower positions use distinct labels
with no such edge. After extraction the remaining diagonal
variables encountered above the pivots are finite. For instance
when avoiding 6 the limit has rows
$(1,0,a,0),(0,1,0,b),(0,0,1,0),(0,0,0,1)$.
Thus one compression has least singular value bounded away from
zero. Its four input columns already give such a lower bound before
output compression, contrary to \eqref{eq:sv}. The final assertion
follows by \secref{sec:thermal} on any subsequence with gap bounded
below.
\end{proof}

\section{The fourth level and a full spin-one identity}\label{sec:four}

We turn to a possible closing gap. Write $g=2\eps$ for the lowest
positive total dimension. In this part $c>1$ tends to one and
$\eps\downarrow0$. We use
\[
 x=(1-c)/6,\qquad q_i=-x/\eps=(c-1)/(3g).
\]
No relationship between the two small variables is imposed initially.
When a weight is $a=\eps A$ the letter $A$ will denote a rescaled
number, or the operation of applying that multiplier to the input.
Later the same letter will act by differentiation of a smoothing
kernel. All identities involving these operations will be finite.

\subsection{Two words and their point forms}
Use tuples as in \secref{sec:currents}. Put
\begin{align}
 Z_3&=(1,1,1)-4(2,1)+2(3),\nonumber\\
 V(a)&=Z_3 L_{-1}+a\big(-4(4)+\tfrac{16}3(2,2)\big),\qquad
 w=\frac{L_{-1}}{\sqrt{2\eps}},\quad v=\frac{V(a)}{\sqrt{384}\,\eps}.
 \label{eq:V}
\end{align}
The last two symbols denote operations on the scalar of left weight
$a$. On that highest state the positive actions are
\begin{align}
 L_1 V&=8a(1,1,1)+16a(2,1),\nonumber\\
 L_2 V&=(20a+12x)(1,1)+(128a^2/3-32ax)(2),\nonumber\\
 L_3 V&=(80a-24x)(1),\qquad L_4 V=96a^2+24ax .
 \label{eq:VL}
\end{align}
Larger modes vanish. In particular $Z_3 w$ equals
$\sqrt{192\eps}\,v$ plus fixed level-four words on the
$A$-weighted scalar with coefficients $O(\sqrt\eps)$.

Write $B_{a,t,b}$ for the top-normalized primary point form
on left exteriors of weights $a,b$ with test weight $t$, and
$D=(a+b-t)/2$. For $u=|a|+|b|+|t|$ we have
\begin{align}
 B_{a,t,b}((1),(1)) &=2b+(a-b-1+t)(b-a+t),\nonumber\\
 \frac1{384} B_{a,t,b}(V(a),V(b))
    &=\tfrac32D^2-\tfrac12 ab-\tfrac34 xD
          +O(u^3+|x|u^2+x^2u^2).\label{eq:Vpoly}
\end{align}
Here and below a point form in a primary test is a universal
multiplier on the original top functional. To check the arithmetic,
for each word $n\beta$ on the bra the recursion is the entry with
$\beta,L_n\gamma$ plus
$(a+|\beta|-b-|\gamma|+nt)$ times the entry with $\beta,\gamma$,
where $|\cdot|$ is level. With empty bra and ket $n\gamma$ multiply
the remaining entry by $b+|\gamma|-a+nt$. The positive mode on
$p\gamma$ gives $L_{-p} L_n\gamma+(n+p)L_{n-p}\gamma$ plus
the matching central term. These three rules yield
\eqref{eq:VL} and, before division in the second line of
\eqref{eq:Vpoly}, the quadratic
\[
 144(a^2+b^2+t^2)+96ab-288t(a+b)-144x(a+b-t).
\]
The degree in $x$ is at most two. Two central contractions require
the two double-stress corrections and hence the factor $ab$.
This proves the remainder even for $|x|\gg u$.

\subsection{Retaining the full column}\label{sub:fullone}
Insert a scalar of weight $a=\eps A$ on a scalar ket of weight
$b=\eps I$. Use outputs with right weight $\eps T$, $0\le T\le R$
for fixed $R$. Let $C_1,S_0$ be the unmarked coefficients at 1
on the spin-one and scalar output spaces respectively, with a common
pair multiplier. Use identical right filters on both. The left
weight of the former is $y=1+\eps T$. With a negative word $\beta$
on the ket, the spin-one output is
\[
 P_\beta(y) C_1+L_{-1}D_\beta(y) S_0 .
\]
The empty values are $1,0$. Commuting through the scalar gives
\begin{align}
 R_n&=b+|\beta|-y+na,\nonumber\\
 P_{n\beta}(y)&=R_n P_\beta(y),&
 D_{n\beta}(y)&=R_n D_\beta(y)+\ind_{n=1}P_\beta(y-1).
 \label{eq:oneRec}
\end{align}
Indeed a mode reaching the output directly can come only from
the scalar by one translation. A lower output would have negative
left weight. Extend the rules linearly in the word. Thus for $V(b)$,
\begin{align*}
 P_V(y)&=-4\eps(A+I/3)+O_R(\eps^2),\\
 D_V(y)&=2\eps(3A+I-T)+O_R(\eps^2).
\end{align*}
Denote the same spin-one output by $W$ for $w$ on the ket with
unmarked insertion, and by $Y_1$ for $w$ on the insertion and $v$
on the ket. Translation gives
\begin{align*}
 \sqrt{2\eps}\, W&=(a+b-y)C_1+L_{-1}S_0,\\
 \sqrt{24}\,Y_1&=\frac{y-a-b-4}{4\eps\sqrt{2\eps}}
             \big(P_V(y)C_1+L_{-1}D_V(y)S_0\big).
\end{align*}
Adding the first contribution with the indicated weights cancels the
leading coefficient of the \emph{entire} $C_1$,
\begin{equation}\label{eq:oneelim}
 \sqrt{24}\,Y_1+(3A+I)W
 =\frac{L_{-1}}{\sqrt{2\eps}}
       \big(I-\tfrac32(A+I-T)\big)S_0+O_R(\sqrt\eps).
\end{equation}
Multipliers on an input always act before taking the product. Here
the error is in Hilbert norm provided that all required unmarked
columns on the cut, with the finitely many input powers, have bounded
norm. Indeed the remaining multiplier on $C_1/\sqrt{2\eps}$
is $O_R(\eps)$ and the normalized translation on the scalar
output has norm at most $\sqrt R$. This uses no bound on
$C_1/\sqrt{2\eps}$, no projection onto a particular spin-one module,
and no inverse power of $T$. The argument works on superpositions
by applying the finite polynomial on the separate input and output
slots. For nonprimary base marks we will verify that all extra
positive-mode terms are negligible in this same norm.

\section{A current test with two absent residues}\label{sec:bpz}

Here we separate a passage to chiral comparisons from an elementary
differential equation of Belavin--Polyakov--Zamolodchikov
type \cite{BPZ}. It will be used in three settings, with
different proofs of the required bounds. A limiting comparison is
only an equality of specified matrix elements. In particular we
will not assume that a limiting current acts on every vector.

\subsection{Passage to the chiral coefficients}\label{sub:passage}

Consider inputs of fixed limiting left grades $d\in\Z_{\ge0}$ and
limiting right grade zero on the real axis. They may be local lists
shrinking to the indicated centers. The following are the conditions
used each time.
\begin{enumerate}
\item On strict cuts through two separated inputs in the disc, the
pair columns, with the common multiplier, are bounded in norm.
Their squared norms weighted by the output $k$ are $O(\eps)$.
The comparison also holds on any slightly larger input radius
still strictly inside the cut. We use the analogous estimates on
reflected discs and crossed diagonal columns.
\item Fixed left descendants have bounded columns. On the base
labels the two zeros equal the limiting grades up to $O(\eps)$
in columns, with powers interpreted by the corresponding bounded
input operations. A fixed positive dilation acts up to $o(1)$
by its limiting grade power, and a half turn by the spin sign.
These statements allow any fixed number of grading derivatives.
The positive lowerings on labels called limiting primaries vanish
in columns. The fixed changes of charts used in the comparison
act by their finite limiting jets, with vanishing errors there.
\item Four-point equality and local Ward identities hold before
the limit, including stress contours around any one input.
\end{enumerate}
All estimates concern the indicated finite lists, including changes
of the inputs used in a calculation. Real labels have definite
half-turn parity, and we extend to their complex span. A fixed
disc smaller than a chart collision suffices for all such statements.
The use of one multiplier on a column, hence its square on the
comparison, is essential.

Here are details of the passage. In each pair first project to
spin $j$ and $0\le k\le R\eps$. For fixed $j$ this is an ordinary
finite band and the right tail of the squared norm is at most $C/R$.
Negative spins cost $O(\eps)$ in squared norm. We take the physical
limit for fixed $R$, then exhaust the cutoff. One may do this by
Hilbert ultraproducts of the indicated bands, completing the nested
union. Namely, take bounded sequences modulo sequences of norm
tending to zero along a fixed free ultrafilter, with the limiting
inner product. A compatible family of bounded projections then
defines a vector by the squared difference identity for nested
projections. We use this convention also for nonseparable spaces.
Fixed-grade left modes pass by the band norm bounds and commute
with the right cutoffs. A continuous cutoff in $k/\eps$ can equally
be used for exhaustion.

Use the term \emph{coefficient at 1} for the vector of a given
grade in this procedure, with the radial power undone first on the
bounded band. In fact in the ordering $0,z,1,\infty$, $0<z<1$,
split by a circle of radius $\rho$ with $z<\rho<1$. In the interior
channel a pair at $z/\rho$ and at zero has output dilation
$(z/\rho)^H$ and the inverse input dilations. At fixed grade this
leaves the power $(z/\rho)^{j-d_1-d_2}$. The outer channel gives
the matching factor by adjunction. For example with a limiting
Hermitian primary $J$ of weight one and limiting primary $u$ of
weight $d$, the comparison is
\begin{equation}\label{eq:laurent}
 F(z)=\lim \lambda^2\langle u,J(1)J(z)u\rangle
   =\sum_{j\ge0}\|[J,u]_j\|^2 z^{j-d-1}.
\end{equation}
The brackets denote the pair coefficients with $\lambda$ included.
For lists, the matrix element means the insertion of all their
points and contours. Equivalently use the two reflected pairs at
$\sqrt z$ with their compensating grade powers. To bound large
grades, insert a slightly larger input radius on each side. Output
damping gives $C e^{-\delta H}$ on the discarded tail for some
$\delta>0$, with any fixed polynomial paid for by reducing $\delta$.
An input dilation here changes the list as stipulated in condition~2.
These bounds give convergent Laurent series also in a channel near
1, using a disc around 1 and the relative coordinate $z-1$. Half
turns give exactly the signs of the integral powers. No holomorphic
continuation around a multivalued limit is needed.

On each cut the Ward grading identities give derivatives by
multiplying by output weights and subtracting the input weights
with the ordinary falling factors. On a finite total band the
right derivative disappears by the right moment and condition~2.
Remove the total band using the margin. Thus real position derivatives
in the limit are the surviving left derivatives. Fixed derivatives
at stationary positions can also be taken by the corresponding
local contours and the global Ward identities. These steps justify
the differential equations below for each real ordering. In
particular they use no pointwise convergence theorem for fields
at a collision.

We will use the passage also with an undifferentiated scalar in
one slot. A useful distinction is between two limits. Fixed-grade
coefficients, with the position power removed, live in the
completion of that grade. A four-point series is obtained by
pairing those vectors \emph{with} their position powers, then
summing over grades with the radial margin. There is no assertion
that evaluation at 1 gives a bounded operator on the uncut
Hilbert space.

\head{The scalar insertion test.}
Here is the grade calculation we will use repeatedly. At a fixed
grade $j$, denote the filtered coefficient of a scalar insertion
$a$ on an input $b$ of limiting grade $d$ by $\cC_j(a,b)$. Its
normalization includes the pair multiplier. For the moment retain
the physical indices and $k\le R\eps$. The grading commutator gives
\[
 \cC_j(L_{-1}a,b)=(j-d)\cC_j(a,b)+k \cC_j(a,b)
                     -\cC_j(ha,b)-\cC_j(a,(h-d)b).
\]
The last three terms cost $O_R(\eps)$ in norm when the indicated
rescaled zero modes give bounded columns. On the inserted label
$h$ denotes the left zero mode. For an arc base the equality holds
by the same contour operation on the entire group. The position
power is undone on the retained output band, so no estimate at
an undamped point is used. If $\cC_j(L_{-1}a/\sqrt{2\eps},b)$
is bounded then $\cC_j(a,b)\to0$ for $j\ne d$. In the opposite
case $j=d$, the same identity makes the normalized derivative tend
to zero whenever the undifferentiated columns with the indicated
weights are bounded. In both applications take the right tail
on the column whose vanishing is being asserted. In particular
the second argument never divides a tail estimate for the
undifferentiated insertion by $\sqrt{\eps}$.

\subsection{The two residues}
Use $J=\im w$ built from a real scalar by \eqref{eq:V}, and take a
primary $u$ of positive integer grade $d$. We will verify that
$Z_3 w$ vanishes in the comparisons. The two missing residues
have a separate explanation. Inserting $w$ on a state with the
same input and output spin gives the multiplier
\[
 (k_{\rm out}-k_{\rm in}-\eps A)/\sqrt{2\eps}
\]
on the unmarked scalar insertion, by the left grading identity.
It costs $O_R(\sqrt\eps)$ on a bounded right band, provided the
unmarked column and its rescaled input weights are bounded.
The tail is removed on the \emph{differentiated} column using
condition~1. This kills the residue of \eqref{eq:laurent} at
zero. Applied with the other current as input it kills the spin-one
term of the current collision at 1. In the affine chart based at
1 the scalar term contributes exactly $B/(1-z)^2$, with $B$
the pairing of the current-current scalar coefficient with the
exterior scalar functional. In particular its first derivative
descendant produces no residue. Translation on scalar outputs has
norm $O_R(\sqrt\eps)$ on the retained band and is bounded at a
fixed ordinary grade with a margin on the rest. The right
tail then suffices. Input powers at the collision use fixed $z$
before taking $z\to1$ in the limiting series. Concretely the
center of this pair is the stationary insertion at 1. In its
fixed affine chart the output of grade $j$ has power
$(z-1)^{j-2}$ and is paired against a functional independent
of $z$. The scalar coefficient therefore cannot feed the
$(z-1)^{-1}$ term through a position-dependent chart.

For the sign, the current-current scalar coefficient on real
$w$ with the two factors $\im$ is the scalar testing functional
$C(w,w)$, with the low test chart removed. Indeed on a finite
scalar band move the first $w$ by adjunction, then use skew symmetry
with the test. Its half-turn signs on the two spin-one positions
cancel. The minus sign of $\cR w$ cancels $\im^2$, and the positive
lowerings in both steps vanish. Equivalently rotate the two labels
into the crossed cut and test by the scalar. This equality is in
band norm since it is a change of the two input charts on a bounded
pair, with the scalar power tending uniformly to one. The remaining
tail on $C$ can be taken in the damped crossed column, whose positive
test modes kill low scalar primaries.

\begin{lemma}[Current coefficient]\label{lem:BPZ}
With the preceding conditions, including the two absent residues
and decoupling of $Z_3 w$, if $d$ is not a square then $F=B=0$.
If $d=m^2$ with $m\ge1$, there are no outputs below grade
$(m-1)^2$ and
\begin{equation}\label{eq:leading}
 \|[w,u]_{(m-1)^2}\|^2=\frac m{2m-1} B .
\end{equation}
\end{lemma}
\begin{proof}
In the frame $0,z,1,\infty$ write $F_0,F_1$ for derivatives with
respect to the two finite stationary positions. Translation and
dilation give $F_0=2F+(z-1)F'$ and $F_1=-2F-zF'$. Moving the
negative modes in $Z_3$ gives the null equation
\begin{align*}
 \mathcal E_d F={}&F'''-4\left[\left(\frac d{z^2}+
          \frac1{(1-z)^2}\right)F'+\frac{F_0'}z-\frac{F_1'}{1-z}\right]\\
   &+2\left[\left(-\frac{2d}{z^3}+\frac2{(1-z)^3}\right)F
             -\frac{F_0}{z^2}-\frac{F_1}{(1-z)^2}\right]=0 .
\end{align*}
The translation in $L_{-2}L_{-1}$ differentiates the entries, not
the kernel of the $L_{-2}$ contour. Direct differentiation yields
\begin{align*}
 \mathcal E_d\frac{z^\alpha}{(1-z)^2}
 &=\frac{z^{\alpha-3}(\alpha^2-4d)(\alpha z-\alpha-z-1)}{(z-1)^3},\\
 \mathcal E_d(1/z)&=-\frac{2(z+1)}{z^3(z-1)^3}.
\end{align*}
Put $p=2\sqrt d$. The three independent solutions, distinguished
by their leading powers at zero, give
\[
 F(z)=\frac{a z^{-p}+b z^p+2c_0/p^2}{(1-z)^2}+\frac{c_0}{z}.
\]
The leading differential coefficient is one on the open interval,
so this includes the resonant cases. At 1 absence of a residue
forces $a=b$. If $p$ is nonintegral the leading noninteger power
forces $a=b=0$ and then $c_0=0$. Otherwise $p=2m$ and at zero
$c_0=-p a$. Hence $a=pB/(2(p-1))$. Comparing first powers in
\eqref{eq:laurent} proves the lemma.
\end{proof}
The solution $B/(1-z)^2+2d B/z$ illustrates why a charged
exterior would defeat a conclusion based only on the equation and
the expansion at 1.

\section{One scalar rules out an unbounded ratio}\label{sec:fast}

\begin{proposition}\label{prop:quick}
Along a sequence with $c_i\to1$ from above and $g_i\to0$ under
the sphere assumptions, $(c_i-1)/g_i$ is bounded.
\end{proposition}
\begin{proof}
Otherwise pass to $q_i\to+\infty$. Take a real scalar unit vector
$a$ at $(\eps,\eps)$. It exists by integral spin, nonnegativity and
the real structure, and is primary since both weights are below one.
Fix a small crossed parameter $z_0$ and use multiplier
$\lambda=1/M$, $M=\|B_{z_0}^{\rm raw}(a)\|\ge1$, the latter
inequality by the vacuum entry. At its direct radius $r$ both
diagonal norms equal one. By \eqref{eq:twoT},
\begin{equation}\label{eq:strictmoment}
 r\|\sqrt k B_{z_0}(a)\|^2+(1-r^2)\|\sqrt k F_r(a,a)\|^2=2\eps
\end{equation}
and similarly for $h$. For physical scalar labels $u$ at $(t,t)$,
$t\le\sqrt\eps$, put $T=t/\eps$, $S_u=\lambda\ip{u}{Y(a,1)a}$.
The measures $\sum |S_u|^2\delta_T$ have, on a subsequence,
a weak probability limit $\nu$. Indeed total output energy
$>2\sqrt\eps$ costs vanishing mass, the chart factors on the
retained scalars are $(2\sqrt{z_0})^{2t}$ and
$(1-r^2)^{2\eps}r^{2t-4\eps}$, and the rescaled first moment is
bounded. The scalar top tensors are symmetric by adjunction and
exchange. Use bounded increasing cutoffs of $T$ in both terms of
\eqref{eq:strictmoment}. This gives
\begin{equation}\label{eq:less2}
 \int T\,\dd\nu\le\frac{2}{r+1-r^2}<2 .
\end{equation}
No convergence of the full first moments is required.

Use $w$ from \eqref{eq:V} on $a$ and replace $v$ there by
$v^\circ=v/\sqrt{1+q_i}$. In scalar test convention their
diagonal coefficients relative to $S_u$ tend, on each $T\le R$,
to
\begin{equation}\label{eq:fastcoeff}
 y=1-T/2,\qquad 3y/4 ,
\end{equation}
respectively. For $w$ the exact multiplier is $y+\eps T^2/2$.
For $v^\circ$ divide \eqref{eq:Vpoly} by $\eps^2(1+q_i)$,
using $x=-\eps q_i\to0$. This division is the reason for keeping
the $x^2u^2$ remainder in that formula. By \eqref{eq:VL}, positive
lowerings of $v^\circ$ cost $O(\sqrt{\eps+c-1})$ on fixed
descendants of $a,w$. All three labels are right primary.

We verify the cut bounds of \S\ref{sub:passage}. First $a$ has
bounded crossed norm at every smaller fixed parameter. Its
descendants are bounded there after a possible further decrease,
by the proof of Lemma~\ref{lem:edge}. Proceed to $w$, then
$v^\circ$. If a diagonal norm diverges at a sufficiently small
fixed reference, divide all current pairs by this extra factor.
All positive lowerings on the new exterior have bounded earlier
columns before this division. The mixed estimates
\eqref{eq:columnCS} give condition 2 of Lemma~\ref{lem:edge}.
The zero modes are exact. By \eqref{eq:twoT} we get bounded total
and $O(\eps)$ right first moments in divided units, since right
lowerings vanish. This gives a weak probability limit supported at
$(j,0)$, $j\in\Z_{\ge0}$. The scalar projection through $T\le R$
tends to zero by \eqref{eq:fastcoeff} and the extra division.
The remaining squared scalar tail is $O(1/R)$ by the right
moment. Thus the bottom is a positive integer, impossible by
\eqref{eq:schur} and Lemma~\ref{lem:edge}. In transferring the
vanishing use a continuous function of spin supported in
$(-1,1)$ with value one at zero.

Without the extra division the estimates now follow again from
\eqref{eq:twoT}. For mixed direct pairs the crossed $k$ term is
$O(\eps)$ by the two diagonal $k$ estimates and Cauchy--Schwarz.
The same argument applies to fixed left descendants, since they
commute with the right modes. Undoing the finite triangular jets,
using smaller crossed parameters for larger direct radii, and
common output damping for smaller radii gives the bounds on all
fixed strict configurations. Input grade powers have the asserted
errors because the shift is exactly $\eps$ on each side. Finally
$Z_3 w$ has vanishing columns by \eqref{eq:V}, since
$\sqrt{\eps(1+q_i)}\to0$.

Apply Lemma~\ref{lem:BPZ} to $\im w,v^\circ$. The two absent
residues follow from the equal-spin derivative test just given.
Pair the coefficients in \eqref{eq:fastcoeff}, removing $R$
by their actual squared tails. In particular $y\in L^2(\nu)$.
For the spin-one output $Y_1^\circ$ we obtain
\[
 \|Y_1^\circ\|^2=\tfrac12\int y^2\,\dd\nu
    \ge\tfrac12\left(1-\frac1{r+1-r^2}\right)^2>0 .
\]
On the other hand at each fixed right cutoff \eqref{eq:oneelim}
with $A=I=1$ gives in physical columns
\[
 \sqrt{24(1+q_i)}\,Y_1^\circ
   =-4W+\frac{L_{-1}}{\sqrt{2\eps}}(-2+3T/2)S_0+O_R(\sqrt\eps).
\]
The right side is bounded. Thus $Y_1^\circ$ vanishes on every
fixed cutoff, and its squared tail is $O(1/R)$. This contradiction
excludes the unbounded ratio using only a single scalar and its
four-point data with Ward operations.
\end{proof}

\section{Small weights at every fixed square level}\label{sec:jets}

From now on extract $q_i\to q<\infty$. We first establish the
algebra needed for uniform column estimates. The role of arbitrarily
high squares is to get a smooth algebra closed under multiplication.
We need neither a bound uniform in the square index nor an infinite
series of modes acting on a field.

\begin{lemma}[Square-level polynomials]\label{lem:squares}
Use $c=1-6x$, chiral highest weight $a$, and
\[
 a_l=(l^2-1)x/4,\qquad d_m(a)=\prod_{l=1}^m(a-a_l).
\]
At level $m^2$ there are real analytic word choices $U_m(a,x)$
near $(0,0)$, starting with $U_0=1$, with the following properties.
\begin{enumerate}
\item Their squared norms have leading homogeneous term $d_m(a)$.
At any fixed level $n$ one can use an analytic basis of fixed
negative words on the $U_j$, $j^2\le n$, invertible at the
origin. In this basis the index-$j$ coefficients of any
$L_l U_m$, $l>0$, vanish to order at least
$\lceil(m+1-j)/2\rceil$.
\item The Ward form $B_{a,t,b}(U_m(a,x),U_m(b,x))$ has no terms
of total degree below $m$ in $(a,b,t,x)$. Its term $P_m(a,b,t,x)$
of degree $m$ has nonzero coefficient of $t^m$.
\item At $x=0$, for signed real $r,s$,
\begin{equation}\label{eq:signs}
 P_m(r^2,s^2,(r-s)^2,0)=(rs)^m .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\head{A pole bound.}
Let $K_n$ be the Verma Gram in ordered negative words, $e_n$ the
coordinate of the all-ones word, and $p(n)$ the partition number,
zero for $n<0$. We use the Kac determinant and existence of the
corresponding singular words \cite{Wass,Yan}. In conventions
$x=b_0+b_0^{-1}-2$ the roots are
\[
 h_{r,s}=\big((r\sqrt{b_0}-s/\sqrt{b_0})^2-x\big)/4,\qquad
 \text{multiplicity }p(n-rs),\quad r,s\ge1 .
\]
Only $r=s=l$ meet the origin and give exactly $a_l$. At a
generic nearby nonzero $x$, the corresponding radical at level
$n$ contains $p(n-l^2)$ independent words on the singular vector.
Multiplication in the negative enveloping algebra by a nonzero
element is injective by its polynomial associated graded.
Hence every cofactor is divisible by
$(a-a_l)^{p(n-l^2)-1}$, by taking constant bases adapted to
the kernel at that root. This divisibility holds identically by
monic division in $a$. The distinct factors cancel simultaneously.
It follows that $d_{\lfloor\sqrt n\rfloor}K_n^{-1}$ is analytic
at the two-variable origin.

\head{A nonzero coefficient.}
For $n=m^2$ let $W_m=d_m K_n^{-1}e_n$ and
$\omega_m=e_n^{\mathsf t}W_m$, including $W_0=\omega_0=1$.
For $m>0$,
\[
 L_l W_m=0\ (l\ge2),\qquad L_1 W_m=d_m K_{n-1}^{-1}e_{n-1}.
\]
Indeed the coefficient of the all-ones monomial in a prefixed
negative word vanishes unless the prefix and every subsequent
index are one. Use adjunction first generically and then analyticity.
On rays $a=\epsilon I,\ x=-\epsilon Q$ with $I,Q>0$ fixed,
$\epsilon\downarrow0$, the Gram matrices are positive. This also
follows by continuity from the charged free oscillator at $c=1$
and small positive $a$, since for $b_0$ on the unit circle near 1
with $x<0$ unequal-index roots are nonreal and equal-index roots
nonpositive. On such a ray,
\begin{equation}\label{eq:jetnorm}
 \|W_m\|^2=d_m\omega_m=O(\epsilon^m),\qquad
 \|L_1 W_m\|^2=d_m^2(K_{n-1}^{-1})_{**}=O(\epsilon^{m+1}).
\end{equation}

Assume inductively $\omega_{m-1}(0,0)>0$. Apply the fixed word
$N_{m-1}$ of \eqref{eq:bsa} to $W_{m-1}$. The squared norm is
$O(\epsilon^m)$. In fact in normal ordering $N_{m-1}^*N_{m-1}$
the pure zero-mode polynomial vanishes at the limiting highest
weight $(m-1)^2$ and charge one. Its contribution is
$O(\epsilon)\|W_{m-1}\|^2$. Every other term has a positive
lowering on each copy, costing $O(\epsilon^{m/2})$ on each by
\eqref{eq:jetnorm}. Further fixed modes on fixed levels are bounded.
The all-ones coefficient of this vector is $\omega_{m-1}$.
Cauchy--Schwarz in the Gram metric gives
\[
 |\omega_{m-1}|^2\le(\omega_m/d_m)\|N_{m-1} W_{m-1}\|^2 .
\]
Since $d_m/\epsilon^m$ is fixed and positive, $\omega_m(0,0)>0$.
Put $U_m=W_m/\sqrt{\omega_m(0,0)}$.

\head{The filtration.}
At level $n$ take words giving bases of the irreducibles at $c=1$
of weights $j^2$ on the relative levels $n-j^2$. Apply them to
$\epsilon^{-j/2}U_j$ on each of the above rays. Within a block
the Gram tends to the irreducible Gram times the positive limiting
top norm squared, by \eqref{eq:jetnorm} and normal ordering.
Between different blocks there is at least one surviving positive
mode on a normalized top, by unequal relative levels. These entries
tend to zero. Counts telescope by \eqref{eq:telescope}. The limiting
Gram of this rescaled list is positive definite. Removing the
normalizations gives determinant order
\[
 \sum_j j\big(p(n-j^2)-p(n-(j+1)^2)\big)=\sum_{j\ge1} p(n-j^2),
\]
exactly the Kac order. Thus the unscaled change of basis is
invertible at the origin. In this analytic basis a coefficient on
an index-$j$ word of $L_l U_m$ is
$O(\epsilon^{(m+1-j)/2})$ by \eqref{eq:jetnorm} and the bounded
inverse of the rescaled Gram. Vary $I,Q$ in open intervals. Every
homogeneous Taylor term of lower order vanishes identically.
This proves the first assertion, including on degenerate rays.

\head{Interpolation.}
Put $\lambda_l=(l^2-1)/4$. If $H_k$ is any homogeneous Taylor
term of the Ward form in the lemma, then for $l\le m$, $r>m$,
\[
 H_k(\lambda_l,\lambda_r,\lambda_u,1)=0,\qquad
 u=r-l+1,r-l+3,\ldots,r+l-1 ,
\]
and likewise with the first two slots exchanged. To verify this,
take $x=1/(M(M+1))$ for integers $M$ arbitrarily large at fixed
labels. These are the diagonal minimal-model weights multiplied
by the common scale, namely $h_{l,l}=\lambda_l x$ and similarly
for $r,u$. The chiral fusion coefficient is one by the Virasoro
minimal fusion rule of Wang \cite{Wang}, in the sufficient
direction stated in \cite[Theorem 2.1]{HuangVOA}. Indeed the three
indices satisfy both strict triangle and odd-sum conditions and the
upper truncations are inactive. The highest coefficient is
nonzero since the Ward recursions determine all entries from it.
Normalize it to one. But $K_{m^2} U_m=0$ at $a=a_l$, so the
word vanishes in the irreducible. Analyticity on the indicated
line and accumulation at zero give the assertion term by term.
Only this existing chiral rule has been used on the other side of
one. The physical sequence has not been continued.

There is a check avoiding even the rational fusion rule. At generic
small $x\ne0$, $U_m(a_l,x)$ lies among descendants of the level
$l^2$ singular vector, by the radical count above. Genericity matters here. For example
at $x=1/12$, the diagonal label $l=2$ of weight $1/16$ already
has a lower null at level two. No such special point is used. For the
projection of that singular vector against a highest ket use the
Feigin--Fuchs product in \cite[eqs.~(25)--(28)]{Kent}. In that
notation the auxiliary representation parameters are
$\lambda=-t$, $\mu=a_l-b+t$, because the factor at relative
level $i$ for prefix $n$ is
$\mu+i+\lambda(1-n)=a_l-b+i+nt$. The squared projection has,
for each diagonal pair of indices $(j,j)$,
$j=-(l-1)/2,\ldots,(l-1)/2$ in unit steps, the factor
\[
 (t-b+xj^2)^2-x^2j^2-4txj^2 .
\]
Indeed $(\theta+\theta^{-1})^2=-x$ in the cited formula with its
Virasoro parameter $b_0$. At $b=\lambda_r x,t=\lambda_u x$
the factor is
$x^2((u-2j)^2-r^2)((u+2j)^2-r^2)/16$ and vanishes for
$u=r+2j$. The singular vector is itself highest, so reduction of
both exterior words forces the same zero on all its descendants.
This gives the identical interpolation conditions. The two
arguments are alternatives.

For $k<m$, or $k=m$ with zero $t^m$ coefficient, take $l=m$.
A polynomial in $t$ of degree below $m$ now has $m$ distinct
roots for each of infinitely many choices of $\lambda_r$.
Homogeneity gives vanishing on $a=a_m$ and on $b=a_m$.
Factor off both linear factors. At $l=m-1$ neither removed factor
vanishes for the tests with $r>m$, and the remaining degree is
below $m-1$. Continue downwards. This proves $H_k=0$ in those
cases. At $a=b,t=0$ the Ward form is the ordinary Gram, so
$H_m\ne0$ and its $t^m$ coefficient is nonzero.

\head{Determining the normalization and signs.}
The interpolation also gives a direct formula for $P_m$. This
matters for the two possible frequency signs. Put $K=x/4$,
$\alpha_j=(j^2-1)K$, $D=(a+b-t)/2$. Define $R_0=1,R_1=D$ and
\begin{equation}\label{eq:polyrec}
 (j+1)R_{j+1}=(2j+1)\big(D-j(j+1)K\big)R_j
                  -j(a-\alpha_j)(b-\alpha_j)R_{j-1}.
\end{equation}
We verify that $R_m$ has the same interpolation zeros. Use $K>0$
and the auxiliary differential expressions on $0<\theta<\pi$
\[
 \partial=\sqrt K\,\frac{\dd}{\dd\theta},\qquad
 y=\sqrt K\cot\theta,\qquad \mathcal L=-\partial^2-2y\partial .
\]
For $\mathcal L f=af$ put $F_0=f$, $F_{j+1}=(\partial-jy)F_j$
and similarly $G_j$ starting with $h$ of eigenvalue $b$. Since
$\partial y=-y^2-K$, the two products
\begin{align*}
 (-\partial-(j+2)y)(\partial-jy)
     &=\mathcal L-jK+j(j+1)y^2,\\
 (\partial-(j-1)y)(-\partial-(j+1)y)
     &=\mathcal L+(j+1)K+j(j+1)y^2
\end{align*}
give by induction
$(-\partial-(j+1)y)F_j=(a-\alpha_j)F_{j-1}$ for $j\ge1$
and $\mathcal L F_j=(a-j(j+1)(y^2+K))F_j$.
In $(j+1)F_{j+1}G_{j+1}+j(a-\alpha_j)(b-\alpha_j)F_{j-1}G_{j-1}$
the mixed terms cancel, giving
$(2j+1)((\partial F_j)(\partial G_j)+j(j+1)y^2F_jG_j)$.
The product rule gives exactly \eqref{eq:polyrec} with
$t=\mathcal L$, so $F_j G_j=R_j(a,b,\mathcal L,x)(fh)$,
including $j=1$ by the same product rule.

Take $f=u_l=\sin(l\theta)/\sin\theta$ and $h=u_r$, $r>m$.
These have eigenvalues $\alpha_l,\alpha_r$ and are polynomials
of degrees $l-1,r-1$ in $z=\cos\theta$. At $j=m$ and $l\le m$
the expression $F_j=(-\sqrt K\sin\theta)^j
(\dd/\dd z)^j u_l$ vanishes. But
$u_l u_r=\sum_{v=r-l+1,r-l+3,\ldots,r+l-1}u_v$
by the sine addition formula. Independence gives the required
zeros at $t=\alpha_v$. This auxiliary calculation has made
no assumption about a geometric limit of fields.

Both $P_m$ and $R_m$ are homogeneous of degree $m$. Cancel their
$t^m$ terms by a scalar multiple and apply the zero argument
above. The multiple is one, since at $b=a,t=0$ the recurrence
gives $R_m=d_m(a)$ by induction. In particular
\[
 [t^m]P_m=(-1)^m\binom{2m}{m}/4^m .
\]
For $x=0$, $a=r^2$, $b=s^2$ and $t=(r-s)^2$ the recurrence has
$D=rs$, $ab=(rs)^2$ and gives \eqref{eq:signs} directly.

\head{Independent check in the oscillator space.}
At $c=1$ realize the words in the free oscillator Fock spaces,
identifying levels by the oscillator basis. For real top charge
$P$ the column of $U_m(P^2/2,0)$ is analytic in $P$ by the
quadratic stress formula. Its squared norm is
$(P^2/2)^m(1+O(P^2))$. Positivity in this fixed basis implies a
column $(P/\sqrt2)^m u_*+O(P^{m+1})$ for a fixed unit vector $u_*$.
The primary of charge $P-R$ from ket charge $R$ to bra charge $P$
has weight $(P-R)^2/2$ and top entry one. The creation and
annihilation exponentials in \secref{sec:currents} give that
three-point functional also for real charges, by the oscillator
commutators with the quadratic stress. On equal finite oscillator
levels its matrix tends to the identity as $P-R\to0$.
Set $P=\sqrt{2\epsilon}\,r$, $R=\sqrt{2\epsilon}\,s$ and divide
by $\epsilon^m$ to prove \eqref{eq:signs}.
\end{proof}

\section{A probability space in a single theory}\label{sec:measure}

The low fields can have large coefficients and some can concentrate
on small sets. We construct bounded observations before taking any
limit. We use the all-order sphere and point hypotheses of the
sphere statement from here on. For simplicity keep only dimensions
$\Delta<d_0=1/8$. No estimate at the endpoint of spatial
integrability is needed.

\subsection{Equal-time moments}
Take all the real scalar primaries below $d_0$, with an orthonormal
basis excluding the vacuum. In this section constants can depend
on the theory and this finite list. Use the cylinder fields
$|z|^\Delta Y(a,z)$, with two-point function
$|z-w|^{-2\Delta}$ on the unit circle. For $0<s\le1$ the individual
point bound gives
\[
 \|e^{-sH}Y(a,1)e^{-sH}\|\le C s^{-\Delta}.
\]
Indeed group the two spectra in strips of width $1/s$. The cost
of the $(i,j)$ block is bounded by
$Cs^{-\Delta}(1+i+j)^\Delta e^{-i-j}$. No density of states is
required.

For $n\ge2$ distinct insertions in $1/2\le|z|\le2$ let $\delta_i$
be the nearest other chordal distance on the round sphere. We
claim a bound on the cylinder correlation $W_n$,
\begin{equation}\label{eq:angles}
 |W_n|\le C^n n^{3d_0 n}\prod_i\delta_i^{-d_0},\qquad
 \int |W_n|\prod_i\frac{\dd\theta_i}{2\pi}
             \le C_1^n(n!)^{4d_0}.
\end{equation}
For sphere points $v_i$, choose a unit polar axis $l$ such that
$|l\cdot(v_i-v_j)|\ge c_0 n^{-2}|v_i-v_j|$ for all pairs and
each polar sine is at least $c_0/n$. A uniform random axis works
with positive probability by the strip and cap areas and a union
bound for small absolute $c_0$. Log radii in this frame are
$\pm\operatorname{arctanh}(l\cdot v_i)$ with common sign. Allocate
heat $c_1 n^{-2}\delta_i$ on both sides of each insertion. The
vacuum allows free end margins, and the remaining heat contracts.
Strict factorization gives this ordered product by inserting the
energy resolutions on the intervening cuts. The heat bounds make
the product continuous after splitting these margins. The frame
change costs at most $(C n)^{d_0 n}$ since round length is polar
sine times cylinder length. This proves the first bound.

In the original annulus chordal distances dominate a constant
times angular distances, also for radii depending on the angles.
For independent uniform angles the cyclic spacings from a designated
first point, divided by $2\pi$, are uniform on the simplex.
Expand the upper bound for each inverse nearest spacing by the sum
of the two inverse adjacent powers. In each term the exponents
$p_i$ are at most $2d_0$ and sum to $nd_0$. The simplex mean is
$\Gamma(n)\prod_i\Gamma(1-p_i)/\Gamma(n-nd_0)$, bounded by
$C^n(n!)^{d_0}$ by Stirling's estimate. This proves the second
bound and supplies a common integrable majorant at each fixed order.

Let $A_a(f)$ denote a real smooth spatial smearing with normalized
angular measure. A polynomial monomial has as its state the limit
of the corresponding integrated products on the vacuum at distinct
radii tending to one from within. All mixed inner products use
the reflected exterior cylinder fields. Dominated convergence by
\eqref{eq:angles}, permutation symmetry and real analyticity off
diagonals prove Cauchy convergence and the moment rule
$\ip{P}{Q}=\E(\bar P Q)$ for the equal-radius functional. This
gives positivity. For every finite list there is a unique joint
law with these moments. Indeed the series of $e^{\im t\cdot A}$
converges on polynomial vectors in norm, together with all fixed
derivatives, by $4d_0<1$ and \eqref{eq:angles}. The binomial
identity in the absolutely convergent double series gives the
positive-definite vacuum characteristic function. Bochner's theorem
gives the law. For detail, finite differences of order $2j$ at
zero applied to the characteristic function give the even moments
in each direction, first by Fatou on
$|2\sin(tX/2)/t|^{2j}$ and then by domination. Polarization and
differentiation recover all moments. The same bound gives all
exponential moments of absolute values. Fourier uniqueness then
gives consistency, uniqueness and density of polynomials in each
finite $L^p$, $1\le p<\infty$, by testing against the dual and
expanding characters. Thus these $L^2$ spaces embed isometrically
as closed subspaces of the physical Hilbert space. It suffices to
use the completion over finite lists of tests. Möbius changes to
other observation circles act on the scalar tests with the
corresponding Jacobians. Equal-time moments, hence the laws,
transform covariantly, including reflection.

\subsection{An exact energy on spatial averages}
Let $A_j=A_{a_j}(1)$ be the full averages and $\mu$ their joint
probability law. Every function of them has spin zero. On the
physical Hilbert space use the skew generator
\[
 X=\tfrac12(L_1-L_{-1}+\bar L_1-\bar L_{-1}).
\]
This is the disc Möbius motion of boundary velocity
$v(\theta)=\sin\theta$. For a smearing of dimension $\Delta$,
\begin{equation}\label{eq:Xsmear}
 X A_a(f)=A_a\big((\Delta-1)v' f-v f'\big).
\end{equation}
Here $X$ acts on the vacuum vectors and by the product rule on
their polynomials. To justify the implementation, the fixed
global generators have analytic finite-energy vectors, since
each step raises the maximal energy by at most one and costs
$C(1+H)$ on its band. They generate the unitary disc motions
by exponentiation, using the universal cover if needed. One
can also integrate each real flow separately. On strict interior
lists differentiate the transformed states by the global Ward
identity. They are smooth vectors by an outer margin. Differentiating
after the inverse unitary therefore gives zero. Near the boundary
the induced angular changes have Jacobians bounded above and below
on a compact flow segment. Apply \eqref{eq:angles} in the changed
angular variables, including variable radii, and take the boundary
limit. The scalar Jacobian and the change of integration variable
give the test transformation in \eqref{eq:Xsmear}. Smooth test
dependence is smooth in Hilbert norm by the same moment bounds.

Consequently $X A_j=(\Delta_j-1)A_{a_j}(\cos\theta)$. The spin-zero
part of $X^2 A_j$ is $-\kappa_j A_j$ with
$\kappa_j=\Delta_j(1-\Delta_j)/2$, by averaging the second
transformed test. Define on smooth compact tests of the averages
\[
 \cE_0(f,f)=\|X f(A)\|^2,\qquad
 X f(A)=\sum_j (\partial_j f)(A) X A_j .
\]
The rule extends from polynomials by the absolutely convergent
exponentials and Fourier synthesis. Indeed the derivative of
$e^{\im t\cdot A}$ in the common law is
$\im e^{\im t\cdot A}\sum_j t_j X A_j$, of $L^2$ norm at most
$C|t|$. Thus the Fourier integral of a compact smooth test
converges also in the closed generator graph. The form is closable by
closedness of $X$. Its closure is a Dirichlet form, since smooth
contractions fixing zero decrease the energy by the chain rule,
and clipping follows by approximation and lower semicontinuity.
The polynomial tests including constants are in the closure by
smooth spatial cutoffs in the variables $A$, using the moments.
In particular the semigroup is conservative and the $A_j$ are
eigenvectors of the nonnegative generator with eigenvalues
$\kappa_j$, by skew adjunction against spin-zero vectors.
For a smooth Lipschitz function the chain rule on the form domain
also follows by form approximation, passing to an almost everywhere
convergent subsequence of the inputs and using dominated convergence
on the limiting derivative. For piecewise linear clips the same
rule holds off the corner values, sufficient for almost every
moving threshold below.

\subsection{No other spectrum in the window}
We give the argument, since a variational upper bound would not
identify this probability space with the low physical spectrum.

\begin{lemma}\label{lem:boost}
On the spin-zero space, for $0<d\le1/2$,
\[
 f\perp\{S=0,\ H<d\}\quad\Longrightarrow\quad
            \|X f\|^2\ge\tfrac12 d(1-d)\|f\|^2
\]
in the generator domain.
\end{lemma}
\begin{proof}
Use global lowest modules on the two rays, obtained by orthogonal
complements of the translation ranges. A trivial ray contributes
to spin zero only with a second trivial ray. In a nontrivial pair
interchange sides to put the lowest weights in order $h\ge k>0$.
On spin zero write $f_n$ for the orthonormal coordinates at
$(y,y)$ with $y=h+n$, $n\ge0$. Set
\[
 a_n^2=(n+1)(n+2h),\quad b_n^2=y(y+1)+k(1-k),\quad
 D=b_n^2-a_n^2=(h-k)(h+k-1)\ge0 .
\]
The last sign uses integral spin. The two spin components of $2Xf$
have, up to signs, coefficients $a_n f_n-b_n f_{n+1}$ and
$b_n f_n-a_n f_{n+1}$, with one extra bottom term of squared
norm $D|f_0|^2$ in the first from lowering the right ray.
These follow by testing against finite vectors, so separate
generator domains are unnecessary. The squared norms are equal
by telescoping and $f_n\to0$. Thus
\[
 2\|X f\|^2=D|f_0|^2+\sum_{n\ge0}|a_n f_n-b_n f_{n+1}|^2
             \ge\sum_{n\ge0} a_n^2|f_n-f_{n+1}|^2 .
\]
Indeed subtract $a_n b_n|f_n-f_{n+1}|^2$ in each summand.
The remainder is $D(b_n|f_{n+1}|^2-a_n|f_n|^2)/(a_n+b_n)$.
Its partial sums with the bottom term are nonnegative.

Put $u=\min(2h,1/2)$, $c_n=(n+1)(n+u)$,
$v_0=1$, $v_{n+1}/v_n=(n+u)/(n+1)$. From $c_n|f_n-f_{n+1}|^2$
subtract $c_nv_nv_{n+1}|f_n/v_n-f_{n+1}/v_{n+1}|^2$.
The difference is
$(1-u)((n+u)|f_n|^2-(n+1)|f_{n+1}|^2)$.
Summing along a subsequence with $(n+1)|f_{n+1}|^2\to0$ gives
the lower bound $u(1-u)\sum |f_n|^2$. This suffices when $2h\ge d$.
Otherwise $h=k$ and $f_0=0$. Telescoping
$\sum_{n\ge1}n(|f_n|^2-|f_{n+1}|^2)$ along the same subsequence
and using Cauchy--Schwarz gives
$\sum_{n\ge1}n(n+1)|f_n-f_{n+1}|^2\ge\frac14\sum_{n\ge1}|f_n|^2$.
Add over the modules.
\end{proof}

In $L^2(\mu)$ the constant and the orthogonal $A_j$ therefore
exhaust the spectrum below $d_0(1-d_0)/2$. Indeed any vector in
their orthogonal complement with smaller Rayleigh quotient would
enlarge the low test space past the rank of the physical projection
$S=0$, $H<d_0$, contradicting Lemma~\ref{lem:boost}. A compressed
form need not in general have this property.

Rescale the generator by $2/g$ and denote it by $L_g$, with
form $\cE_g$. Its gap is $1-g$ for small $g$. On every fixed
bounded spectral band, as $g\to0$ the full list is exactly the
corresponding normalized average coordinates and the vacuum,
with eigenvalue
\begin{equation}\label{eq:lowid}
 I(1-gI),\qquad \Delta=g I .
\end{equation}
The correspondence includes multiplicity, allowing an arbitrarily
small enlargement of a cutoff. Indeed $\Delta<d_0$ gives
$I\le L_g/(1-d_0)$ on such eigenlabels, and the remaining
threshold tends to infinity.

We will also need the normalization of the coordinates. Put
$D_{ij}=|e^{\im\theta_i}-e^{\im\theta_j}|$ and
$\widehat A_j=A_j/\sqrt{\E A_j^2}$. The two-point normalization is
$\E A_j^2=\int|1-e^{\im\theta}|^{-2\Delta_j}\dd\theta/(2\pi)$.
The third moment of $A_1,A_2,A_3$ for any three labels is their
scalar three-point coefficient times
\begin{equation}\label{eq:tripleangle}
 \int \prod_{\rm cyclic} D_{12}^{-\Delta_1-\Delta_2+\Delta_3}
                                      \prod_j\frac{\dd\theta_j}{2\pi}.
\end{equation}
Both factors tend uniformly to one on each fixed rescaled band by
domination. This is a relative formula and does not bound the
physical three-point coefficients.

\section{Bounded observations and stress contours}\label{sec:arcs}

An observation is a bounded function of finitely many smooth
smearings of the fields just constructed on a short segment of
the real line, viewed as a circle on the sphere. Transform the
tests with their scalar weights. A cut below is perpendicular to
this circle, so reflection preserves the observation circle.
Let $N\ge1$ be arbitrary. At distinct fixed centers take observations
satisfying
\begin{equation}\label{eq:rare}
 \|F_j\|_\infty\le1,\qquad \|F_j\|_{L^2(\mu_{\rm all})}\le1/N .
\end{equation}
Here $\mu_{\rm all}$ means the common joint law including the
spatial tests used. A product of at least two disjoint observations
has expectation bounded in absolute value by $N^{-2}$, by two
$L^2$ factors. A nonempty group on one side of a strict cut has
column norm at most $N^{-1}$ by reflection. In detail the squared norm
is the expectation of the product of the group and its reflected
conjugate. Reflection across a circle perpendicular to the real
axis restricts there to a real fractional linear map. The reflected
real scalars with their Jacobians have the transformed joint law
by sphere covariance. Thus the two copies supply an $L^2$ factor
each by Cauchy--Schwarz, even when their laws are correlated. The latter assertion
does not require a sharp point field to have a finite equal-time
norm.

\begin{lemma}[Uniform marked cuts]\label{lem:stress}
Suppose the arcs have radii at most $\rho$ sufficiently small for
the fixed center configuration. For at least two observations,
any fixed separated stress contours off the centers give a marked
correlation bounded by $C N^{-2}$, including any fixed words of
modes at the centers. A column on one side of a strict cut with at
least one observation and any such markings has norm at most
$C N^{-1}$. Constants are uniform for bounded charges, small enough
$\rho$ and arbitrary $N$, with the centers and contours in fixed
separated compact configurations.
\end{lemma}

\begin{proof}
A single annulus need not contain all the contours with all
observations outside it. We prove an estimate using a finite
collection of different annuli.

\head{Finite point lists.}
First use finite linear combinations of distinct-point lists on
each arc. For each annular split used below let the bound be the
product of the two unmarked column norms at the two ends. Write
$B_0$ for the maximum over this finite list of splits, each with
a nonempty proper set of arcs inside. We will show the estimate
with $B_0$ in place of $N^{-2}$. There is no assumption of a
probability bound for these point lists.

For $s$ stress insertions regard each chiral coordinate and each
conjugate right coordinate as its own variable. By the stress Ward
identities the correlation is rational in these variables, with
poles at the individual points and order at most four on same-ray
diagonals. Multiply it by
$\prod_{j<k\ {\rm same\ ray}}(z_j-z_k)^4$ and call the result $U$.
Work in a finite real-line chart with no arc at infinity. At
infinity in each slot the polynomial degree is at most $4s$, since
the stress transforms by inversion without Schwarzian. We take
$s\ge1$, as the other case is immediate. For a polynomial with
a constant term regard the corresponding empty local list as a
vacuum at its assigned center. All norm splits keep that center,
even in the term with no scalar insertion there.

In any concentric annulus as above with fixed strict radial
margins between consecutive insertions, the original expectation
costs at most $C B_0\prod_j |z_j-a|^{-2}$ in the chart centered
at $a$. Indeed between two margins the stress series
$\sum_n (z-a)^{-n-2}L_n$ converges in the damped operator norm.
Split the energies into unit strips and put fixed positive
fractions of the margins on both sides of each mode. The sum
over the initial strip and $n$ is finite since the loss is
polynomial and the sum of the two energies is at least $|n|$.
Any extra heat contracts. The right series works independently.
For the two estimates that follow the auxiliary disks can all be
chosen at separated radii.
\begin{enumerate}
\item There is a product of fixed open disks $\mathcal O$ avoiding
the centers where $|U|\le C B_0$. Separate just one center by
a fixed annulus and choose small disks in its interior.
\item For each slot $j$ and center $a_i$ there is a product
$\mathcal O_{ij}$ of fixed disks in the other variables on which
\[
 \sup_{|z_j-a_i|=8\rho}|U|\le C B_0\rho^{-2}.
\]
Take the inner cut at $2\rho$ and the outer cut at a small fixed
distance from $a_i$, enclosing no other center. Keep the other
variables in the fixed middle portion. Only slot $j$ costs the
inverse square of the small radius.
\end{enumerate}
The disks in the second step may vary with the slot and center.
In both steps the inner and outer cuts leave a nonempty group
of observations on each side. All annuli are in charts with
real centers. The stress coordinates may move off the observation
line, but the unmarked cuts giving $B_0$ stay perpendicular to it.

\head{Uniform bound away from all centers.}
Expand $U$ in each variable using
$1,z,\ldots,z^{4s}$ and $(z-a_i)^{-l}$ for $l\ge1$. Group the
poles inside each small disk by Laurent expansion about its center.
These expansions converge normally off the disks of radii $2\rho$.
For a tensor coefficient $b_\sigma$ write $m(\sigma)$ for the
largest pole index in a slot, with polynomial indices of order zero.
For $\gamma=\sqrt\rho$ the number
\[
 K=\sup_\sigma |b_\sigma|\gamma^{-(m(\sigma)-2)_+}
\]
is finite for each point expression. Indeed repeated Cauchy
estimates on the small circles, and a large fixed circle for the
polynomial parts, cost an expression-dependent constant times
$(2\rho)$ to the sum of the pole orders.

On each fixed product of disks, the tail after truncating every
order at $D\ge2$ costs at most
$K\sum_{l>D} C^{l+1}\gamma^{l-2}$. The number of indices with
maximum $l$ grows polynomially and the basis elements cost at most
exponentially. The same holds after fixing one slot at a coefficient
of order $\le D$. Conversely every coefficient of a truncated
tensor costs at most $C^{D+1}$ times its supremum there. Multiply
by $\prod_i(z-a_i)^D$ in each variable. The degrees are at most
$nD+4s$ for $n$ centers. Taylor bounds on the disks bound that
polynomial on fixed separating circles and a large outer circle
at exponential cost in $D$. Divide back there and extract the
coefficients by Cauchy integration.

For $m\le2$ use $\mathcal O$ and $D=6$. The resulting coefficient
bound is $C B_0+o(1)K$. For $m\ge3$ take a slot attaining $m$
at $a_i$. Its coefficient as a function of the other variables
on $\mathcal O_{ij}$ costs $C^{m+1}B_0\rho^{m-2}$ by integration
on the $8\rho$ circle. Truncate those other variables at $D=2m+4$
and apply the two bounds. With a possible enlargement of $C$,
\[
 |b_\sigma|\gamma^{-(m-2)}
   \le C^{m+1}\big(B_0\gamma^{m-2}+K\gamma^{m+5}\big).
\]
The supremum of the coefficients multiplying $K$ tends to zero.
Absorb it. Normal summation on fixed compact contours, followed
by division off same-ray diagonals, proves the $C B_0$ bound.

\head{Passing to bounded functions.}
For polynomials in the smearings, first discard neighborhoods of
scalar coincidences and approximate the integrals by finite sums.
On each required unmarked cut this converges in norm as the
discarded neighborhoods shrink. For example, the squared norm
of a point list is its reflected correlation. The square root
of the spacing bound \eqref{eq:angles} on that doubled list is
integrable in the original points, since the two copies are
separated and reflection has bounded nonzero Jacobian on each
fixed arc. This argument is in a fixed theory with fixed arcs.
For bounded functions approximate by polynomials in any sufficiently
large finite $L^p$. Unmarked columns converge by the reflected
moment identity and Hölder. One may treat real and imaginary
parts separately.

Apply the finite-list estimate also to differences, telescoping
one arc at a time. On every split the column containing the
difference tends to zero, the other stays bounded. Thus the
marked integrals converge uniformly on the contours. Only now
bound the limiting unmarked products by $N^{-2}$ using
\eqref{eq:rare}. For marked column norms reflect the entire
group and its nested contours across the cut, choosing them
strictly separated from the reflected group. The same argument
on the doubled list gives the required squared bound and convergence
in norm, also for differences. This construction respects the
original Ward identities and strict cuts by passage from the
finite lists. In particular we have avoided differentiating a
possibly singular equal-time multiple integral term by term.
\end{proof}

\section{Uniformity at a freely chosen smoothing scale}\label{sec:scale}

A singular Gram vector applied to a bounded observation can cost a
large inverse power of the smoothing scale. To exclude such growth
one must control the differentiated inputs on the very sequence
chosen for a contradiction. We do this by changing scale within
the same theory.

\subsection{The marks}
Fix $Q<\infty$. Temporarily take a free small parameter $s>0$,
$\sigma=s/2$, with $|x|\le Q\sigma$. Consider a real observation
satisfying \eqref{eq:rare} on a short centered interval inside the
unit disc. Require invariance under the half turn, obtainable by
averaging the two placements. Let $a_{u,s}$ be this entire mark
shrunk by $\exp(-u/s)$ in its local chart, including the scalar
changes of variables. Its state on the centered unit cut is
$e^{-uH/s}a$ where $\|a\|\le1/N$. For a real compactly supported
smooth kernel $\phi$ on $(0,\infty)$ put
\[
 a_{s,\phi}=\int\phi(u)a_{u,s}\,\dd u,\qquad
 I a_{s,\phi}=a_{s,\phi'},\qquad
 v_m(s,\phi)=\sigma^{-m/2}U_m(\sigma I,x)a_{s,\phi}.
\]
Use the Taylor polynomial of $U_m$ through a fixed degree
$K\ge 2m+2$. The parameter $I$ differentiates the kernel on the
base, before applying the word. Take real smooth compact kernels throughout. Use the kernel class
\[
 \cK=\{\phi:\ \supp\phi\subset[1,\infty),\
                   \|\phi^{(l)}\|_1\le(l!)^2\text{ for all }l\ge0\}.
\]
It contains nonzero compact bumps. For example a translate and
sufficient dilation of a normalized bump proportional on $(0,1)$
to $e^{-1/u-1/(1-u)}$ works. Cauchy estimates on circles of radius
a small multiple of the distance to the nearer endpoint, followed
by maximization of the inverse powers times the remaining exponential,
give bounds $C^{l+1}(l!)^2$ before dilation.

Here every unscaled column on a strict cut with at least one mark
and any fixed local stresses costs $C/N$ by Lemma~\ref{lem:stress}.
This holds for kernel integrals with the product of their $L^1$
bounds. On a shrunk base mark every positive mode and the spin
are negligible to all orders in $s$, also after fixed further
modes. The input part they see has $H\ge1$, so on a centered
inner cut its norm is at most $C e^{-1/(2s)}/N$, by the mode
bound and the damping, for $u\ge1$. In a pair norm isolate this
one mark in the reflected four-mark configuration. The complementary
column of three marks with its stresses costs $C/N$. Thus even
after multiplying the squared norm by $N^2$ the error is smaller
than any power of $s$. The same argument works in fixed
configurations with a weaker exponential if necessary. By integration
by parts $H=sI$ on the base, hence $h=k=\sigma I$ up to these
errors. This is a positive derivative on the kernel.

One can see explicitly where both small norm factors enter.
If the two-mark column has an error confined to the first mark,
isolate that copy on a fixed small concentric cut in the reflected
norm square. On one side the error is
$O(s^{-a}e^{-c_0/s}/N)$ for some $a$ and $c_0>0$.
On the other side the reflected error may be estimated crudely,
together with all remaining marks, by $O(s^{-b}/N)$ for fixed $b$.
The squared norm after pair normalization is at most
$C s^{-a-b}e^{-c_0/s}$, uniformly even if $N$ grows faster than
every exponential in $1/s$. A bound on one side alone would not
have this property.

The identities of \secref{sec:cuts} and \secref{sec:edge} apply
to the marked columns. Indeed on separated finite point lists the
two chart computations are identical with all the germs carried
on the lists. A Ward contour about a local group acts on that
group. Its deformation onto a test at 1 has a finite principal
part on each test band. The derivatives in \eqref{eq:twoT} are
taken on the physical two-parameter slice of the finite lists
before passing to the limit. At the real configuration every term
is a fixed mode on a group or on a strict cut. The preceding
approximation proves convergence for all such terms, using a
margin for a cut mode. The test comparison passes by
\eqref{eq:Ccost}. Thus no differentiability of a bounded measurable
function under an off-circle deformation is assumed.

\begin{proposition}[Uniform pair bounds]\label{prop:scale}
Include the single multiplier $N$ in each pair. For fixed $m$,
at some fixed small reference $z_m>0$, and eventually at every
smaller fixed $z>0$, uniformly for $\phi\in\cK$,
\begin{align}
 \|B_z(v_m)\|+\|F_r(v_m,v_m)\|&\le C,\nonumber\\
 \|\sqrt k\,B_z(v_m)\|^2+\|\sqrt k\,F_r(v_m,v_m)\|^2
                     &\le C s .\label{eq:markbounds}
\end{align}
The conclusion includes each fixed number of kernel derivatives.
We also have the direct pair bounds for mixed indices, the
corresponding bounds for any fixed further left words at a
sufficiently small reference, and the strict chart bounds detailed
below. One may exchange the two rays.
\end{proposition}

\begin{proof}
\head{Scale change.}
For $l\ge0$, let $b=4^l$ and
$\psi(t)=\phi^{(l)}(t/b)/(b(l!)^2)$. Then $\psi\in\cK$ since
\[
 \|\psi^{(j)}\|_1\le b^{-j}\binom{l+j}{l}^{\!2}(j!)^2\le(j!)^2 ,
\]
using $\binom{l+j}{l}\le(j+1)^l\le2^{lj}$. The exact substitution
$t=bu$ gives
\begin{equation}\label{eq:freescale}
 v_m(s,\phi^{(l)})=(l!)^2 b^{m/2} v_m(bs,\psi).
\end{equation}
Every $\sigma I$ transforms to $b\sigma I$, while $x$ and the
underlying observation are unchanged. The enlarged scale still
satisfies $|x|\le Qb\sigma$. A factor $2$ more in $b$ accommodates
translations of the old support by at most $1/2$.

\head{Induction and positive modes.}
At $m=0$ the first bound follows from the unscaled estimate above.
Equation \eqref{eq:twoT} gives the second and its left analogue.
Suppose the statement holds below $m$. A positive left mode on
$v_m$ is $O(\sqrt s)$ on a finite sum of lower normalized words
with differentiated kernels, up to smaller errors. Indeed an
index-$j$ coefficient starts at order
$\lceil(m+1-j)/2\rceil$ by Lemma~\ref{lem:squares} and the
normalizations contribute $\sigma^{(j-m)/2}$. Further positive
modes commute through the lower words with at most bounded costs.
Right positives are negligible and the zero modes give the
grade plus $\sigma I$ on the kernel. To apply these analytic
identities to a mark, commute first through the finite words to
the base. Terminal positive modes are negligible by the preceding
inner-cut estimate. Work modulo terms of degree $K+1$ in the
polynomial computation. These terms cost $O(s^{K+1})$ on a
fixed number of unnormalized words with fixed kernel derivatives.
The crude estimate of Lemma~\ref{lem:stress} pays for them even
after both normalizations. Earlier Taylor orders may be increased
without altering a bound. A change starting at degree $K_j+1$
on an earlier mark costs $O(s^{K_j+1-j/2})$ before pairing,
and its diagonal cost is the square of this power. Use mixed
Cauchy--Schwarz when paired with the new label.

Choose $z_m$ below the references needed for the earlier words.
At a bounded earlier index the corresponding zero and positive
words are already bounded by these reductions and
\eqref{eq:freescale}. Then the descendant estimate in
Lemma~\ref{lem:edge} bounds the fixed negative descendants at a
smaller reference. This choice needs no estimate on the new
label at a larger parameter.

\head{The maximum.}
If the first bound fails along $s_i\to0$, in each offending theory
keep the observation, $N$ and $x$ fixed and take the supremum $M_i$
of the diagonal crossed norm over $\phi\in\cK$ and scales in
$[s_i,s_*]$ for a fixed sufficiently small $s_*$. It is finite by
the crude $C s^{-m}$ bound, and diverges on the chosen sequence.
Take inputs within a factor $1-o(1)$ of the supremum. Their scales
$s$ tend to zero. For every fixed $l$ we eventually have
$4^l s\le s_*$. By \eqref{eq:freescale} the corresponding
differentiated diagonal norm is at most $(l!)^4 4^{lm}M_i$.
We have not chosen a sequence of simultaneous maximizers.

Now divide also by $M_i$ on pairs. The mixed bounds
\eqref{eq:columnCS} apply to each real word, of definite parity.
By the reduction just proved, the positive words disappear and
the zeros may be replaced in these columns by $m^2,0$, the
errors from the zeros costing $O(s)$ on differentiated marks.
This proves the second hypothesis of Lemma~\ref{lem:edge}.
On identical inputs \eqref{eq:twoT} gives bounded total first
moment and $O(s)$ right first moment. Both left sides of the two
energy identities are nonnegative. In divided units the crossed
norm tends to one, so there is a weak probability limit supported
on $(j,0)$ for nonnegative integers $j$.

\head{The entire bottom band.}
Test against spin zero with $k\le\sigma R$ before division by $M_i$.
All these scalar states are primary for small $s$ at fixed $R$.
The test chart is $(2\sqrt{z_m})^H$. Reduce the exterior words
by \eqref{eq:bra}--\eqref{eq:ket}. Base zeros act by $\sigma I$
and $\sigma J$ on the two kernels. Terminal positives are negligible
in norm, also after the inverse powers, by the inner-cut bound and
\eqref{eq:Ccost}. With $T=k/\sigma$ on the output the resulting
multiplier on the unmarked functional is
\begin{equation}\label{eq:jetoutput}
 P_m(I,J,T,x/\sigma)+O_R(s).
\end{equation}
Indeed all lower degrees vanish by Lemma~\ref{lem:squares}.
The error is a finite sum of higher powers with fixed kernel
derivatives. Each unmarked column with such derivatives is bounded
in the $N$ units. Apply powers of $T$ only after projection, with
operator norms at most powers of $R$. Thus the whole scalar band
costs $C_R/M_i$ in divided norm, independently of rank. The squared
tail above it is $O(1/R)$ by the right first moment. The limiting
measure has no scalar mass, by the continuous spin test of
\secref{sec:fast}. A positive integer bottom now contradicts
Lemma~\ref{lem:edge} and \eqref{eq:schur}.

This gives the undivided bounds, including changed kernels by
\eqref{eq:freescale}. Apply \eqref{eq:twoT} again to get
\eqref{eq:markbounds}. The mixed direct right moment follows from
Cauchy--Schwarz on the crossed term. The same reasoning applies
to fixed additional left descendants after reducing the reference
as above, since the right generators commute with the left ones.
Smaller crossed parameters decrease both the norm and the weighted
norm by spectral damping. For the specific $w,v$ of
\eqref{eq:V} the argument applies directly, with $s=2\sigma$ and
$\eps$ replaced by $\sigma$. Use the lowerings \eqref{eq:VL} and
the respective scalar forms \eqref{eq:Vpoly} at the two steps.
Thus no identification of different representatives by Hilbert
norm alone is necessary.
\end{proof}

\subsection{Removing the coordinate jets}\label{sub:unjet}

At fixed $r$ above the reference direct radius, undo $D_r$ by the
dilation $X^{-H}$ followed by $\exp(r\LL_1)$. A dilation
$\alpha^H$ on a level-$p$ word contributes $\alpha^p$ and
translates the base time by $-s\log\alpha$. By
\eqref{eq:freescale} such fixed changes have bounded columns and
depart from the grade power by $O(s)$, by integrating one translated
kernel derivative. For the positive exponential keep terms through
$p$. These are controlled by the previous positive-mode estimates.
A higher power kills the part of the base in $0\le H<1$ because
the total lowering is at least $p+1$. On $n\le H<n+1$, $n\ge1$,
the fixed words cost a polynomial in $1+n$, and the full positive
exponential and dilations cost $A^{1+n}$ by the global mode
bounds. The base damping is at least $e^{-n/s}$. Summing gives
a remainder $O(e^{-1/(2s)}/N)$ on each fixed centered inner cut,
including the algebraic normalizations for small enough $s$.

For this use of a full exponential on a list, choose a source disc
mapped strictly inside the target by the real Möbius germ.
The transport is a contraction in the corresponding radial norms,
by unitary disc motions before and after a concentric contraction.
On finite bands the jet is the global Ward exponential. Approximating
on the source disc proves the assertion for the group of marks
with its contours. To estimate a remainder in a pair norm, keep
the other occurrence in the reflected product as the actual changed
germ minus the finite retained terms. Its column with the other two
marks costs at most $C s^{-b}/N$ for a fixed $b$ by
Lemma~\ref{lem:stress}. Isolate the small remainder on the inner
cut. This gives a negligible squared error even after multiplying
by $N^2$. An output energy can be placed on a separated contour
with the other marks, giving the weighted estimate. Telescope
successive changes one at a time.

\head{An infinite Ward tail.}
There is a related issue when a stress contour is moved onto a
shrinking group. The regular vector field
at that group can have infinitely many Taylor coefficients. On a
fixed smaller disc they are bounded by $A^{j+1}$ for the mode
$L_j$, $j\ge-1$, by Cauchy's estimate. In a fixed number of such
contours choose nested, separated circles. On a base strip
$n\le H<n+1$, the sum of positive indices that can act is at
most $n+p'$ with $p'$ the total possible increase from the fixed
words and translations. For a fixed number of slots the count
and mode costs are polynomial in $1+n$. All coefficients together
cost at most $C^{1+n}$. The terms of total lowering greater than
$p'$ kill the bottom strip. The same damped sum therefore proves
the exponentially small tail after that truncation. Equality to
the actual operation follows first on a smaller inner disc by
the mode expansion between strict cuts. On the reflected complement
keep the difference of the actual contours and the finite sum,
as for the exponential. This proves smallness in the pair norms too.
The retained commutations leave just finite modes, including the
ordinary commutators on fixed descendants. In particular the
negative-mode move in \eqref{eq:oneRec} and the stress moves in
the null equation are justified for these groups. Smallness of
each fixed positive mode separately would not suffice.

Smaller direct radii follow by common output damping and compensating
input dilations. To treat arbitrary real positions inside a
perpendicular cut, a real disc motion puts one at zero. The
same jet calculation applies. Output unitary motions preserve
the right energy bound up to a fixed factor, since conjugation
of $k$ gives a combination of the three right global modes and
$|\langle\bar L_1\rangle|\le\langle k\rangle$. The latter inequality
follows by positivity of the conjugated $k$ under boosts of
arbitrary phase and passage to the limiting slope, first on finite
bands and then in the energy form. Estimates with derivatives
use a strict margin. This verifies the chart and derivative conditions
of \S\ref{sub:passage} at fixed radii. All smallness assertions
here have been made after the configuration was fixed.

\subsection{Dependence on the time width}\label{sub:timewidth}
Now put $s=g$ and denote by $\cK_D$, $D\ge1$, the kernels supported
in $[1/D,\infty)$ with
$\|\phi^{(l)}\|_1\le D^l(l!)^2$. The kernel
$D^{-1}\phi(t/D)$ belongs to $\cK$ and the substitution in
\eqref{eq:freescale} uses scale $gD$. It costs $D^{m/2}$ per
index-$m$ label. The diagonal estimate thus costs $C_{m,Q}D^m$
in norm. In all limiting statements $D$ is fixed before $g\to0$.
This bound is uniform in $D$ after that limit. The kernel derivatives
belong to $C_l D^l\cK_{4^lD}$ by the same binomial estimate.

\section{Recovering the scalar heat evolution}\label{sec:heatspace}

Return to a sequence $g\to0$, $q_i\to q<\infty$.
We will have to see rare bounded functions on their own scale.
Take either $N=1$ throughout or any sequence $N\to\infty$. Work
in the real Hilbert ultraproduct of the $L^2$ spaces of the
averages with measures $N^2\mu_g$, where $\mu_g$ is the probability
law in \secref{sec:measure}. A scalar unit label corresponds to
$\widehat A_j/N$ and the vacuum to $1/N$. Enlarge the ambient
ultraproduct when needed by adjoining spatial tests.

\subsection{Two possible losses of norm}
Let $\cH$ be the completion of the nested union of ultraproducts
with bounded spectral cutoff for $L_g$. By \eqref{eq:lowid} this
identifies precisely with the scalar Hilbert completion for
$\Delta/g$ bounded before completion. The induced heat maps
$P_t$ for $t>0$ have range in $\cH$, because the part above
cutoff $R$ costs $e^{-tR}$. On $\cH$ they are strongly continuous
at zero by density. Write $P_t=e^{-tL}$. The operator $L$ is also
obtained by closing the compatible bounded generators on the
nested subspaces. A vector with limiting spectral support in
$[0,R]$ has representatives in the band through $R+\delta$ for
each $\delta>0$, since the orthogonal complement has spectral
floor at least $R+\delta$. On $\cH$ the kernel is the vacuum
line and $L\ge1$ on its complement.

The space $\cH$ is stable under scalar Lipschitz operations fixing
zero. On bounded spectral representatives use the single-theory
contraction property to bound the energy of the result. Its squared
tail is $O(1/R)$. Pass by norm approximation to general inputs.
In particular it is a closed vector lattice, with all constant-height
truncations understood on representatives. It helps to separate
two effects.
\begin{itemize}
\item Let $\cB$ be the closure of vectors with uniformly bounded
representatives. Projection onto $\cB$ is the limit of clipping at
heights tending to infinity. Indeed for a fixed input the squared
differences are bounded by differences of squared norms. The removed
part pairs to zero in the limit with bounded representatives by
the $L^1$ tail bound $\|f\|_2^2/K$ above height $K$.
\item Let $\mathcal Z$ consist of vectors unchanged by clipping
to $[-\delta,\delta]$ for every $\delta>0$. Projection onto this
space is the limit of clipping as $\delta\downarrow0$. The same
squared difference argument gives a limit with the stated property.
For each fixed $\delta$ the removed part has bounded $L^1$ norm,
so pairs to zero with vectors admitting arbitrarily small supremum
bounds.
\end{itemize}
Both are closed ideals, as also follows by domination in the
lattice, and both reduce the heat by the original supremum contraction
and symmetry. Put
\[
 \cA=\cB\ominus\mathcal Z .
\]
For $N=1$ we have $\mathcal Z=0$, and $\cA$ contains the probability
unit. For $N\to\infty$ the vacuum belongs to $\mathcal Z$, so
$L\ge1$ on $\cA$. This latter space could be zero. Products of
bounded representatives in $\cH$ belong to $\cA$. For membership
in $\cH$ use a Lipschitz extension of the square and polarization.
For orthogonality to $\mathcal Z$ use the $L^1$ bound on the
product. An invisible bounded factor gives the zero product, by
clipping it arbitrarily low.

\subsection{An ordinary measure space}
It suffices to consider any countable list of required vectors at a
time. Enlarge recursively under rational linear operations, positive
parts, rational truncation levels, rational spectral projections and
the preceding ideal projections. Take the closed span. This is a
separable reducing sublattice with the same truncations. Bounded
products belong to it by Lipschitz approximation by piecewise linear
functions fixing zero and clipping approximating sequences at a
common bound. In the approximation one may bound the error by a
small constant times the absolute input on bounded ranges, for
example by approximating the derivative of a square. Include the
vacuum throughout. Use the same notation within such a system.

For $N=1$ take the joint limiting law of a dense sequence of bounded
representatives, including the unit. For clarity we give the
version that also works with unbounded total measure. If $\cA\ne0$,
choose dense bounded $v_j\in\cA$ with bounded representatives
$v_{j,i}$. Choose $t_j>0$ so
$a_i=\sum_j t_j |v_{j,i}|$ converges uniformly in both the
$L^2$ and supremum bounds, and normalize $\|[a_i]\|_2=1$.
Here $[\,\cdot\,]$ denotes the Hilbert class. Under the measures
$a_i^2N^2\mu_g$ take the joint limiting law $\nu$ of $a_i$ and
$r_{j,i}=v_{j,i}/a_i$, zero at zero. This is a probability on
a compact countable product, by limits on continuous tests,
since $|r_{j,i}|\le1/t_j$. There is no mass at $a=0$, where
$a$ denotes the first coordinate. Indeed the small-amplitude
clippings of $[a_i]\in\cA$ have vanishing norm.

The map $v_j\mapsto r_j$ extends linearly and isometrically into
$L^2(\nu)$ and takes $[a_i]$ to 1. For any vector, divisions of
its representatives by $a_i$ are approximated in the tilted norm
by the same finite linear combinations of the ratios. Any mass of
that vector on $a_i=0$ is negligible by the same approximation.
Hence the map preserves the lattice and sends clippings of $[a_i]$
at $K$ to $\min(1,K/a)$. The latter formula follows by restricting
first to $a$ bounded away from zero. These clippings and the
$r_j$ generate the coordinate sigma algebra. A closed sublattice
containing 1 and generating the sigma algebra is all of $L^2(\nu)$,
by bounded ramps for threshold sets, finite lattice operations
and monotone limits. Multiply back by $a$ to realize $\cA$ as
$L^2(\mu)$ with $\dd\mu=\dd\nu/a^2$, a sigma-finite space.
Clipping now has its original meaning. In particular each bounded
function has representatives with its supremum bound. Products
of bounded representatives are pointwise products here. For
the dense list their ratios in the tilted law are $a_i r_{j,i}
r_{l,i}$, and clipped approximation gives the general case.
For the probability realization the same argument without the tilt
uses the unit and the original laws. The induced heat is sub-Markov
on either representation by clipping representatives to $[0,1]$.
We do not assume conservation on an infinite measure space.

\subsection{Localizing a function and multiplying marks}\label{sub:prepare}
This step relates the heat space to actual separated insertions.
There are three distinct assertions, concerning observation in the
joint law, convergence of a radial state, and convergence of a
pair. All limiting equalities for a chosen system are along its
ultrafilter. We keep the single-theory Hilbert normalization
separate from the measure $N^2\mu_g$.

\begin{proposition}\label{prop:prep}
Let $f,h\in\cA$ be real and bounded. They can be localized on
short arcs by observations with their respective supremum bounds.
For each fixed positive time $u$, shrinking the corresponding arc
by $e^{-u/g}$ gives a radial vector which, after multiplication
by $N$, represents $P_u f$ in norm. For two such localized and
shrunk marks at distinct fixed centers on one side of a strict
perpendicular cut, their pair with just one factor $N$ represents
$(P_u f)(P_v h)$ in norm, with $v$ the second time.
The assertions extend to integration against smooth compact
kernels in positive time.
\end{proposition}
\begin{proof}
Fix real $f\in\cA\cap L^\infty$.
There are bounded, half-turn invariant observations $F_i$ on a fixed
short centered segment with
\begin{equation}\label{eq:preparation}
 [F_i]=f,\qquad \|F_i\|_\infty\le\|f\|_\infty,\qquad
                   N\|F_i\|_2\longrightarrow\|f\|_2 ,
\end{equation}
where the norms of $F_i$ are taken in the original probability
law, those of $f$ in the limiting measure, and the class uses the
enlarged space.
Indeed approximate $f$ in the scaled norm by a finite-band vector.
Its representatives are linear combinations of the normalized
coordinates and the constant, all divided by $N$. Replace the
full averages by a fixed smooth unit-integral test on the segment
in a real chart. By the two-point formula the change in the
scaled norm tends to zero uniformly on the unit ball of each
fixed band. On every such label the kernel
$|z-z'|^{-2\Delta}$ tends to one in the indicated integrals,
and different labels are orthogonal including within degeneracies.
Averaging over the two placements has the same property.
Clip to the desired bound, which cannot increase the distance from
a bounded representative. Diagonal selection proves
\eqref{eq:preparation}. More explicitly, for the first $j$
approximations impose all their finitely many norm tolerances on
a set in the ultrafilter, nest these sets and intersect with
$\{i\ge j\}$. Choose the last available approximation there.
In particular no factor $N$ multiplies an unscaled localization
error.

Write $v_i$ for the radial state of this unshrunk mark. Its norm
is at most $\|F_i\|_2$ by reflection. The projection of $Nv_i$
to the scalar band $\Delta\le Rg$ agrees in norm up to $o(1)$
with the corresponding coordinate projection of $F_i$. To see
this uniformly test by a physical unit scalar in that band at
infinity. Move the test to a fixed small arc about infinity in
the reciprocal chart and smear with a unit-integral test.
For a primary of dimension $\Delta$ the squared norm of the
nonconstant part of its translated vacuum creation vector at
$z$ is $(1-|z|^2)^{-2\Delta}-1=O_R(g)$ on a compact interior
disc. The primary chart factors differ from one by $O_R(g)$.
Distinct primary modules are orthogonal, so the bound holds for
the entire unit ball. The smeared pairing is the joint-law
pairing against $N F_i$, and the test can again be replaced by
the full normalized average by the two-point estimate. Taking
the supremum proves the projection assertion, also including the
vacuum.

Shrink the mark by $\exp(-u/g)$, $u>0$. Its normalized radial
state $N e^{-uH/g}v_i$ now represents $P_u f$ in full norm.
Indeed the tail beyond $Rg$ costs $O(e^{-uR})$ and on a fixed
band use \eqref{eq:lowid}. This holds in any fixed strict local
disc containing the center. Fixed dilations are asymptotically
trivial on low scalar components, and translations at a fixed
interior distance cost $O_R(\sqrt g)$ there. For the tail first
choose an intermediate source disc mapping strictly inside the
target, then use contraction of the disc inclusion as in
\S\ref{sub:unjet}.

For two or more such marks at separated centers on the observation
circle the joint-law limit is
\begin{equation}\label{eq:allmarks}
 \lim_i N^2 \E_i\prod_j F_{j,i}^{\,u_j}
                  =\int\prod_j P_{u_j} f_j\,\dd\mu .
\end{equation}
The superscript denotes the shrinking and actual chart placement.
For two marks use a separating perpendicular cut and the preceding
state result. Also the projection of a single moved observation
in the enlarged equatorial Hilbert space onto $\cH$ is $P_u f$.
Indeed test against a finite-band unit vector localized by a
fixed disjoint smear as above. Its radial state on that side is
the unit low test up to $o(1)$ by the creation estimate. Undoing
localization in the enlarged law costs $o(1)$ too.

For several marks, moving any one center within a small neighborhood
disjoint from all the others does not change the limit. Separate
both possible placements from the rest by one perpendicular cut.
Their normalized radial states differ by $o(1)$ while the other
normalized column is bounded by reflection. Now average each
observation over $l$ distinct fixed centers in its neighborhood.
For each fixed $l$ the limiting pairing is unchanged. The average
differs from $P_u f$ in the enlarged scaled norm by
$O(l^{-1/2})$ in the limit. In its squared norm all off-diagonal
terms have the two-mark limit and the diagonal terms are bounded,
and the projection onto $\cH$ is known. More explicitly if $A_l$
is this average, $b=P_u f$, and the individual scaled norms are at
most $C$ in the limit, then
\[
 \|A_l-b\|_2^2=\|A_l\|_2^2-\|b\|_2^2
 \le l^{-1} C^2+(1-l^{-1})\|b\|_2^2-\|b\|_2^2 .
\]
Here all norms are in the enlarged scaled space. In particular
the estimate has no factor growing with $N$. Replace the averages one
at a time with bounded representatives of the heat vectors.
Cauchy--Schwarz using one more $L^2$ factor, and supremum bounds
for the others, costs $O(l^{-1/2})$. Send $l$ to infinity.
This proves \eqref{eq:allmarks}. A single moved observation need
not converge strongly in the enlarged equatorial norm.

Define the heat core by linear combinations of
\[
 f_\phi=\int\phi(u)P_u f\,\dd u,\qquad
 L^j f_\phi=f_{\phi^{(j)}} ,
\]
for bounded $L^2$ inputs and kernels in finite multiples of some
$\cK_D$. This is a core in every fixed $L^2$ graph norm, by
smoothing bounded approximations at positive time and then taking
an approximate identity. Formula \eqref{eq:allmarks} holds also
after these time integrations. On compact positive time intervals
the single-cut derivative is uniformly bounded by the damped
spectral multiplier $(H/g)e^{-uH/g}$. The opposite column remains
bounded. Hence Riemann approximation is uniform and uses no
interchange of integration with an arbitrary ultralimit.

In particular a two-mark column with the \emph{single} multiplier
$N$ represents $f_\phi h_\psi$ in full scalar norm. Its pairings
against normalized single marks on the opposite side
representing the dense heat core are the integrals of the three factors,
by the three-mark comparison. Its entire squared norm is the
integral of their product square by the four reflected marks.
Equality of these norms rules out any further component, including
escape to high energies. For times without convolution take the third mark from this
same core and take the squared norm without time integration.
The assertion holds on each fixed strict perpendicular pair chart, also with differentiated kernels. It applies
to the scalar test projection of $C$ by using $B_z$ and undoing
the factor $(2\sqrt z)^H$ on each bounded rescaled scalar band.
\end{proof}

\section{Products and the limiting differential calculus}\label{sec:algebra}

The argument in this section applies to both choices of $N$.
The bounds on normalized descendants were proved before introducing
the limiting heat evolution. All claims about multiplication of undifferentiated
marks use the strong statement of Proposition~\ref{prop:prep}.

\subsection{All fixed graph orders}

For bounded inputs in $L^2$ put
$J(f)=(\|f\|_\infty\|f\|_2)^{1/2}$. For $\phi,\psi\in\cK_D$
we claim
\begin{equation}\label{eq:graph}
 \|L^m(f_\phi h_\psi)\|_2\le C_{m,Q}D^m J(f)J(h),
 \qquad m=0,1,\ldots .
\end{equation}
For the diagonal crossed column at index $m$ prepared from $f\ne0$,
apply Proposition~\ref{prop:scale} to $F_i/\|f\|_\infty$ in
\eqref{eq:preparation} with its own normalization
$N_f=\|f\|_\infty/\|F_i\|_2\ge1$. Undo this by
$N\|f\|_\infty^2/N_f$. The norm cost in the limit is at most
$C D^m J(f)^2$ by \S\ref{sub:timewidth}. Use zero representatives
for zero. By \eqref{eq:columnCS} the mixed column costs
$C D^m J(f)J(h)$ in the common $N$ units.

Apply a continuous output filter bounded by one and compactly
supported in $0\le T\le R$, for $T=k/\eps$ on spin zero.
By \eqref{eq:jetoutput} with $\sigma=\eps$ the limiting column
there is given by $P_m(I,J',T,-q)$ on the unmarked product,
where $I,J'$ denote separate kernel derivatives. Precisely, a
monomial $I^a(J')^b T^j$ gives the filtered
$L^j((L^a f_\phi)(L^b h_\psi))$ by \S\ref{sub:prepare}.
This is a bounded spectral operation on the output at this
stage, with agreement of spectral multipliers by
\eqref{eq:lowid}. In particular it does not assume graph regularity
of the product. The coefficient of $T^m$ is nonzero. Every other
term has $j<m$ and $a+b+j\le m$. At $m=0$ use contraction and
Hölder. Inductively the derivative-kernel bound of
\S\ref{sub:timewidth} and \eqref{eq:graph} at order $j$ give
$C D^m J(f)J(h)$ on every lower term, independently of the filter.
Isolate the highest term and exhaust the spectrum by filters.
The spectral theorem gives membership in the claimed domain and
\eqref{eq:graph}.

\subsection{A smooth algebra}
Let
\[
 \cT=\{f\in\bigcap_{j\ge0}\Dom L^j:
            L^j f\in L^p\text{ for every } j\ge0,\ 2\le p<\infty\}.
\]
Use the real space unless otherwise stated. It is Fréchet for
the integer seminorms by closedness in $L^2$ and identification
of limits on finite-measure sets. The heat core is contained in
$\cT$ by kernel differentiation. In fact the seminorms
$\|L^j f\|_2,\|f\|_p$ suffice. To prove this take $2<p<r<\infty$
and $1/p=\theta/2+(1-\theta)/r$. For $n>k$ choose
$A_t=t^{-k}\sum_{j=1}^n c_j P_{jt}$ by matching the first $n$
Taylor coefficients of $x^k$ in $\sum c_j e^{-jx}$.
Then
\[
 \|(A_t-L^k)u\|_2\le C t^{n-k}\|L^n u\|_2,\qquad
 \|A_t u\|_r\le C t^{-k}\|u\|_r .
\]
The semigroup contracts on $L^r$ by positivity, symmetry and
interpolation. Interpolating consecutive dyadic differences gives
the summable power $t^{n\theta-k}$ for sufficiently large $n$,
with limit $L^k u$ by the $L^2$ estimate.

For any positive integer $J$ choose a signed compact kernel
$\eta$ supported in $(1,\infty)$ of integral one, with moments
of orders $1,\ldots,J-1$ zero, by a Vandermonde combination of
$J$ distinct dilations of a nonnegative bump in $\cK$.
For $f\in\cT$ clip at height $\delta^{-1}$ and smooth by
$\delta^{-1}\eta(t/\delta)$, obtaining $f_\delta$. For each fixed $k$
\[
 \|L^k(f_\delta-f)\|_2=O(\delta^J),\qquad
 \|f_\delta\|_r\le C_J\|f\|_r,\qquad
 \|f_\delta\|_\infty\le C_J/\delta .
\]
Taylor's bound applies to the unclipped input, and clipping
has error smaller than any prescribed power in $L^2$ by higher
moments, against a smoothing cost $O_k(\delta^{-k})$.
Thus the core is dense, also in the full topology by interpolation.
For two inputs the product error in $L^2$ is $O(\delta^{J/3})$
by interpolation between $L^2$ and $L^8$ to give $L^4$. On the
other hand \eqref{eq:graph} gives
$\|L^{2k}(f_\delta h_\delta)\|_2=O(\delta^{-2k-1})$ since the
kernel belongs to $C_J\cK_{C_J/\delta}$. Interpolate on consecutive
dyadic differences by the spectral theorem. Choose $J>6k+3$ to
get a summable bound in the $k$th graph norm. Hence $fh\in\cT$.
The product is continuous by the same estimates on bounded
sets with uniform dyadic tails, or by separate closed graphs and
uniform boundedness for Fréchet spaces.

\subsection{First derivatives and scalar coefficients}
For the nonnegative generator convention use
\begin{align}
 \Gamma(f,h)&=(f Lh+h Lf-L(fh))/2,\nonumber\\
 \Gamma_2(f,h)&=(\Gamma(f,Lh)+\Gamma(h,Lf)-L\Gamma(f,h))/2,
                    \label{eq:gamma}\\
 Q_q(h)&=\tfrac32\Gamma_2(h)+\tfrac34 q\Gamma(h)-\tfrac12(Lh)^2 .
                    \label{eq:Q}
\end{align}
\begin{proposition}[Diffusion identities]\label{prop:diffusion}
On the real algebra $\cT$ the bilinear operation $\Gamma$ is a
positive pointwise Gram form and a derivation in each slot.
Its integral is the energy form. The inequality $Q_q(h)\ge0$
holds almost everywhere for $h\in\cT$. Smooth compositions
as specified in \S\ref{sub:local} obey the first- and second-order
chain rules.
\end{proposition}
The rest of this section proves these assertions.
Write $\Gamma(f)=\Gamma(f,f)$ and likewise at second order.
For a real core function $f$, write $a_f$ for its prepared scalar
mark, $w_f,v_f$ for \eqref{eq:V} on that mark with $a=\eps I$
in the word. The symbols on the physical side include linear
combinations if required. In single-state norms we use $N$ times
each mark, in pair norms just $N$ times the pair.

The single derivative $w_f$ has limiting squared norm
$\ip{f}{Lf}$ by the commutator $[L_1,L_{-1}]=2h$, the negligible
positive modes and \eqref{eq:lowid}. Its state is the normalized
physical translation of the scalar vector in the limit, on every
bounded rescaled band. Its right tail vanishes by the damped
spectral expansion of the single mark. In the crossed pairing,
the full low scalar coefficient of $w_f,w_h$ is $\Gamma(f,h)$.
Indeed apply the first line of \eqref{eq:Vpoly} divided by
$2\eps$ and \S\ref{sub:prepare}. For $v_h,v_h$ the second line
gives $Q_q(h)$, since on kernel slots $I,J'$ and output $T$ the
multipliers of $\Gamma,\Gamma_2$ are $(I+J'-T)/2$ and its square.
These statements hold first on fixed rescaled bands. The
bounded right first moment in \eqref{eq:markbounds} removes
the cutoff on the actual diagonal crossed columns, and
\eqref{eq:graph} supplies the domains on the scalar side.
Mixed scalar testing entries follow by polarization, since a
real primary scalar test is self-adjoint. All identities here
are for the scalar projection. Other spins of a marked pair need
not disappear.

\subsection{Identifying the gradient}
With $W(f,h)$ the limiting spin-one coefficient of the pair
$a_f,w_h$ in that order, we have
\begin{align}
 \ip{W(f,h)}{W(l,b)}&=\int f l\,\Gamma(h,b)\,\dd\mu,\nonumber\\
 \ip{W(f,h)}{w_b}&=\int f\,\Gamma(h,b)\,\dd\mu .\label{eq:W}
\end{align}
Here and in these real comparisons a single state on the limiting
side denotes its normalized state limit in the grade completion.

For detail, an insertion of $a_f$ preserves the grade in the limit
between the indicated inputs. The derivative of that insertion
is $\sqrt{2\eps}\,w_f$, with bounded mixed columns by
Proposition~\ref{prop:scale}. On each bounded right cutoff a
different output grade has nonzero limiting derivative multiplier
by the grading identity, with the input errors $O(\eps)$ on
changed kernels. The right tail and a margin for total energy
prove the norm assertion. In the direct cut of
\eqref{eq:reflection} the scalar jet becomes the identity and
the input and output grade powers cancel. Apply
\eqref{eq:mixed} with the scalar marks in the first and third
slots and the derivatives in the second and fourth. On real
inputs the result contracts $B_z(w_h,w_b)$ with $B_z(a_f,a_l)$.
Using the actual mixed identity avoids inferring an unsymmetrized
entry from a real diagonal test. By \S\ref{sub:prepare} the latter
column converges in full norm to $fl$, and the former has the
stated scalar projection. This proves the first equality even
for four distinct functions. For the second, put the prepared
scalar between the two derivative exteriors and cut around the
scalar alone. Its normalized state tends to $f$, while the
opposite scalar projection gives $\Gamma(h,b)$. All coordinate
changes are those of \S\ref{sub:unjet}. This proves the equality
with the same single factor $N^2$ on the three-mark test.

For two identical scalars, translation of the pair gives in
grade one
\begin{equation}\label{eq:squarederiv}
 2W(f,f)=\lim\frac{L_{-1}}{\sqrt{2\eps}}\,[a_f,a_f]_{\rm scalar}.
\end{equation}
The right side means translate the physical scalar column first
on a fixed right cutoff. Indeed the Leibniz rule for moving both
centers gives the sum of the derivatives on the two inputs.
By skew symmetry their grade-one outputs agree. The half-turn
sign is $(-1)^{1-1-0}=1$. The only lower output translated into
this band is scalar, and its unnormalized translation costs
$O_R(\sqrt\eps)$ on the bounded mixed column. Right translations
cannot enter a band $k\le R\eps<1$. This proves the equality
there. The normalized translation has squared norm multiplier
$T=k/\eps$ on scalars. Use \S\ref{sub:prepare} on bounded
continuous filters, then remove them by the mixed tail and the
form norm of $f^2$ from \eqref{eq:graph}. Consequently
\begin{equation}\label{eq:Leibtest}
 \int f^2\Gamma(f)\,\dd\mu=\tfrac14\cE(f^2,f^2),\qquad
 \cE(f,h)=\ip{f}{Lh}.
\end{equation}
Likewise the direct squared norm for $a_f,v_h$ has limit
$\int f^2 Q_q(h)\,\dd\mu$ by the diagonal reflected comparison.
It is nonnegative. The heat core approximates each bounded
$L^2$ function in $L^4$ by a positive time approximate identity
and interpolation. Thus $Q_q(h)\ge0$ almost everywhere for core
inputs. By the continuity proved above both this sign and
\eqref{eq:Leibtest} hold on $\cT$.

\subsection{Locality, including without a unit}\label{sub:local}
For real functions in $\cT$, \eqref{eq:Leibtest} says
$3\cE(f^2,f^2)=4\int f^3 Lf$. Polarization gives
\[
 \cE(fh,uv)+\cE(fu,hv)+\cE(fv,hu)
  =\int\big((Lf)huv+f(Lh)uv+fh(Lu)v+fhu(Lv)\big).
\]
Pairing with $v$ and using symmetry proves
$\Gamma(f,hu)=h\Gamma(f,u)+u\Gamma(f,h)$. Positivity of
$\Gamma(f)$ follows by taking $t\downarrow0$ in
\[
 0\le\frac{P_t(f^2)-2fP_t f+f^2}{2t}.
\]
The numerator is nonnegative by sub-Markovianity. The quotient
converges to $\Gamma(f)$ in $L^2$, using strong continuity in
finite $L^p$ on the algebra (by interpolation) and integrating
$P_s Lf$. The integral of the quotient is at most
$\ip{f}{(1-P_t)f}/t$, hence $\int\Gamma(f)\le\cE(f,f)$.

In fact
\begin{equation}\label{eq:intgamma}
 \int\Gamma(f,h)\,\dd\mu=\cE(f,h).
\end{equation}
First take bounded core $f$. For $i,j\ge1$, $i+j\ge3$,
expand $L(f^k)$ by the product rule and use symmetry with
the split $1,i+j-1$ to get
\[
 \int f^{i+j-1}Lf=(i+j-1)\int f^{i+j-2}\Gamma(f),\qquad
 \cE(f^i,f^j)=ij\int f^{i+j-2}\Gamma(f).
\]
Approximate the identity on the range of $f$ by the integrals
from zero of $1-(1-x^2/B^2)^n$ with $B>\|f\|_\infty$.
The polynomials have no constant or linear term. Their values
converge in $L^2$ and are Cauchy in form norm by the preceding
identity. Closedness gives $\cE(f,f)=\int_{f\ne0}\Gamma(f)$.
Together with the upper bound this proves equality. Extend by
polarization and form approximation using the upper bound on
differences and pointwise Cauchy--Schwarz for the positive Gram.

One may thus complete the symbols $a\,df$ with pointwise inner
products $ab\,\Gamma(f,h)$ against $b\,dh$, using the integral
as Hilbert inner product and quotienting by zero norm. Here
$a,b$ may be bounded measurable multipliers. Equivalently use
the pointwise Gram spaces of a countable generating list and
their $L^2$ sections. The differential $d$ extends as a closed
map on $\Dom L^{1/2}$ by \eqref{eq:intgamma}. The Leibniz rule
holds by testing against all differentials. Scalar smooth
compositions obey
\begin{equation}\label{eq:chain}
 dF(f)=F'(f)df,\qquad L F(f)=F'(f)Lf-F''(f)\Gamma(f).
\end{equation}
More precisely $\cT$ is stable under smooth functions of finitely
many entries having derivatives of polynomial growth, with value
zero at the common origin unless the unit is in the algebra. For bounded
core inputs approximate on a box with all needed derivatives
by polynomials, subtracting the constant at zero. This follows,
for example, by smooth compact extension, Gaussian convolution
and truncating its entire series. For each positive generator
order the polynomial rules yield a finite sum of coefficient
derivatives times products containing at least one algebra
factor formed with $L$ and $\Gamma$. The zeroth order error is
bounded by the derivative error times the sum of absolute input
values. Closedness and Hölder give convergence in every required
norm. For general inputs use approximation in $\cT$ by bounded
core elements and the mean-value bound with polynomial growth,
separating constant coefficient terms. This proves the multivariate
rules too.

For smooth bounded-derivative compositions fixing zero the first
rule extends by form approximation. Approximating the identity
by smooth functions with bounded derivatives vanishing near zero
and converging to one off zero in derivative gives
$df=0$ on $\{f=0\}$ by closedness. Apply this to differences for
locality on measurable equality sets. At a nonzero level $c$ apply this zero-set rule to a smooth
function of $f$ equal to $f-c$ near $c$ and vanishing near zero.
It follows that the derivative vanishes on the corner levels
of a threshold clip, so its rule follows by smoothing. Constants may be adjoined when the probability unit is
present. None of these arguments used conservation at infinite
volume. \qed

\section{Preventing loss of the probability sector}\label{sec:prob}

We first need one nonconstant function in a probability model.
A gap eigenvector could itself have little bounded part. Later,
at $q=0$, we will need uniform integrability for all low vectors.

\begin{proposition}\label{prop:retention}
For every finite $q\ge0$, the ordinary probability sector at
$N=1$ contains a nonconstant bounded vector. In particular a
separable reducing system containing such a vector may be used
to test identities in $\cT$.
\end{proposition}

\subsection{A logarithmic heat estimate}
The comparison uses the semigroup method of curvature-dimension
calculus \cite{BE,LY,BBG}. We give the version needed here to
handle a sub-Markov evolution without an assumed metric.
On any of the measure spaces of \secref{sec:heatspace},
\eqref{eq:Q} gives
\[
 \Gamma_2(f)\ge (Lf)^2/3-q\Gamma(f)/2 .
\]
For nonnegative $f\in\cT$ we claim the following form of a
Li--Yau estimate,
\begin{equation}\label{eq:LY}
 \frac{\Gamma(P_t f)}{P_t f}+2 LP_t f
                    \le (5q+12/t)P_t f,\qquad t>0 .
\end{equation}
At zero the numerator vanishes.

\head{A boundary test.}
The interior differential inequality by itself cannot imply
\eqref{eq:LY}. On $(0,\pi)$ take the positive Dirichlet Laplacian
with absorbing endpoints. The interior expression for $\Gamma_2$
is $(f'')^2$. Yet $f=\sin\theta$ has $LP_t f=P_t f>0$, so
\eqref{eq:LY} at $q=0$ would fail for $t>6$. Here $f$ is in
every generator domain but $f^2$ is outside $\Dom L^2$.
Indeed $- (f^2)''$ has boundary values $-2$. Our proof uses
the full product result of \secref{sec:algebra} before applying
the logarithmic comparison.

\head{Proof of the estimate.}
Fix $t>0$,
$0\le s\le t$ and $\delta>0$. Set
\[
 u=P_{t-s}f,\quad v=u+\delta,\quad
 \ell=\log(1+u/\delta),\quad \Psi(s)=P_s(v\Gamma(\ell)).
\]
The $\delta$ in products is just a scalar multiplier. By
\eqref{eq:chain}, $\partial_s\ell=L\ell-\Gamma(\ell)$. In
differentiating $\Psi$, the cross term in $L(v\Gamma(\ell))$
cancels the derivative of the last gradient term. Hence
\[
 \Psi'=2P_s(v\Gamma_2(\ell))
 \ge -q\Psi+\frac23\frac{(\Psi+LP_t f)^2}{P_t f+\delta}.
\]
Here $vL\ell=Lu+v\Gamma(\ell)$. Use Cauchy--Schwarz under the
positive map with $P_s v\le P_t f+\delta$, or apply it to
$v(L\ell-b)^2$ for every rational $b$ with constants interpreted
in the $L^\infty$ extension. More explicitly subtract the
constant $\delta b^2$ before using $L^2$ linearity, and restore
it as $\delta b^2 P_s1$. Positivity on this sum follows by
truncation on an exhaustion of finite measure and weak testing
against nonnegative $L^1\cap L^2$ vectors. We have not differentiated $P_s1$.
All differentiated integrands belong to $\cT$ by the smooth
calculus, extending the logarithm smoothly on the negative side.
Strong differentiation follows in each seminorm by the semigroup
identity, interpolation from $L^2$ and contraction at larger finite
exponents. These identities can be read on absolutely continuous
versions for almost every spatial point by integrating the $L^2$
derivatives and using Fubini on finite-measure sets.

Put $A=\Psi/(P_t f+\delta)$, $\beta=LP_t f/(P_t f+\delta)$,
$B=A+2\beta$. When $B\ge0$,
\[
 B'\ge-q A+(A+B)^2/6\ge B^2/6-3q^2/2 .
\]
For $B\ge5q$ this is at least $B^2/12$. If $B(0)>5q+12/t$,
integration of the reciprocal forces blow-up before $t$, impossible.
Letting $\delta\downarrow0$ proves \eqref{eq:LY}. All inequalities
are in the almost everywhere sense.

\subsection{Selecting a scale in each original theory}
Fix $R_0>\max(128,2(5q+14))$. In the original probability law
define
\[
 J_g(u)=\int (u-\E_g u)^4,\qquad
 m_g=\sup\{J_g(u):0\le u\le1,\quad \cE_g(u,u)\le R_0 J_g(u)\}.
\]
The test functions are in the form domain. We have $0<m_g\le1$.
Indeed choose a signed real gap eigenfunction $f$ with
$0<\mu_g(f>0)\le1/2$ and put $u_a=\min((f/a-1)_+,1)$.
For an independent copy $u_a'$,
$16J_g(u_a)\ge \E|u_a-u_a'|^4\ge\E u_a^4$ by the probability
of being zero. Thus
\[
 \int_0^\infty a J_g(u_a)\,\dd a\ge\frac{\|f_+\|_2^2}{128},\qquad
 \int_0^\infty a\cE_g(u_a,u_a)\,\dd a
        \le(\log 2)(1-g)\|f_+\|_2^2 .
\]
Use $a\le f/2$ in the first integral. In the second use the chain
rule on $a<f<2a$, integrate $\dd a/a$, and pair the eigenvalue
equation with $f_+$. For the latter test approximate the positive
part by smooth contractions with derivative converging to
$\ind_{(0,\infty)}$. Closedness gives that derivative on the
input, including a possible atom at zero. This proves strict slack
at some threshold.

Choose near maximizers $u_g$ with $J_g(u_g)/m_g\to1$.
If $m_g\to0$ on a subsequence, take $N=m_g^{-1/2}$. Then
$v_g=u_g-\E_g u_g$ has supremum at most one and
\[
 N^2\int v_g^4\to1,\qquad N^2\|v_g\|_2^2\le R_0/(1-g),\qquad
 N^2\cE_g(v_g,v_g)\le R_0 .
\]
It represents a bounded element of $\cH$ by its energy tail.
Its square belongs to $\cA$ with norm one. Choose a separable
system containing it. This nonzero measure space has $L\ge1$,
and the following upper bound for every form test there,
\begin{equation}\label{eq:ceiling}
 0\le h\le1,\quad \cE(h,h)<R_0\int h^4
                     \quad\Longrightarrow\quad \int h^4\le1 .
\end{equation}
To check the direction of transfer, take clipped representatives
and first apply the original heat for a fixed positive time $t$.
Their scaled energies converge to $\cE(P_t h,P_t h)$ by the
bounded multiplier $x e^{-2tx}$ and spectral tail control.
The fourth moments in scaled measure converge to $\int(P_t h)^4$
by bounded multiplication. Subtracting the original mean changes
the scaled $L^4$ norm by $O(N^{-1/2})$, since the original mean
is $O(1/N)$. At sufficiently small fixed $t$ the strict inequality
persists by form continuity and boundedness. It then holds in the
original optimization on the ultrafilter, so the scaled centered
fourth moment is at most one. Let $t\downarrow0$.

\subsection{No such ceiling}
Take a bounded, integrable nonnegative nonzero $f\in\cT$, for
example the square of a nonzero core element. Put
\[
 v=\int_1^\infty e^{1-t}P_t f\,\dd t,\qquad Lv=P_1 f-v .
\]
This is nonzero by the spectral theorem and belongs to $\cT$,
$L^1$ and $L^\infty$ by contraction. Cauchy--Schwarz in the
pointwise gradient spaces and \eqref{eq:LY} give
\begin{equation}\label{eq:logv}
 \Gamma(v)\le v\int_1^\infty e^{1-t}
              \frac{\Gamma(P_t f)}{P_t f}\,\dd t
       \le (5q+14)v^2 ,
\end{equation}
using $-2Lv\le2v$. For the integral of differentials use form
continuity on finite time intervals and then the exponential
weight. The bound in \eqref{eq:LY} is locally integrable in
space with this weight by $L^2$ contraction on $f,Lf$.
The support $\{v>0\}$ has infinite measure. Otherwise the clips
$h_a=\min(v/a,1)$ converge in $L^2$ to its nonzero indicator
and have energy at most $(5q+14)a^{-2}\int_{0<v<a}v^2\to0$ by
dominated convergence, contradicting $L\ge1$.

Set $A(a)=\mu(v\ge a)$. Then $A(a)\to\infty$ and
$a A(a)\to0$ at zero by integrability. Choose $a\downarrow0$
with $bA(b)\le aA(a)$ for $0<b\le a$, by maximizing this
upper semicontinuous function on shrinking closed intervals
starting at zero. The layer integral gives
\[
 \int h_a^4\ge A(a),\qquad
 a^{-2}\int_{0<v<a}v^2\le2a^{-2}\int_0^a bA(b)\,\dd b\le2A(a).
\]
Together with \eqref{eq:logv} these contradict \eqref{eq:ceiling}.
Thus $\liminf m_g>0$. At $N=1$ the near maximizers give a
nonconstant element of the bounded probability sector by their
energy bound and centered fourth moments. We have not inferred
that a particular primary survives there. This proves
Proposition~\ref{prop:retention}. \qed

\section{A one-dimensional differential identity}\label{sec:drift}
From now until the end of this section work in a nonconstant
separable probability sector obtained in \secref{sec:prob}.

\begin{proposition}\label{prop:flat}
In such a system $q=0$, the gradient Gram has rank one almost
everywhere, and $\Gamma_2(h)=(Lh)^2$ for every $h\in\cT$.
\end{proposition}
The first step is a vector identity with no missing orthogonal
component. The second turns it into a local second-order
calculus. The third controls the changes of orientation needed
to integrate a local differential equation.

\subsection{An equality of forms}
Take the two core inputs $w_f,v_h$ in Lemma~\ref{lem:BPZ},
multiplying $w_f$ by $\im$ for the Hermitian comparison.
The hypotheses on cuts and charts are provided by
Proposition~\ref{prop:scale}, including the vanishing lowerings
from \eqref{eq:VL}, the small word $Z_3 w_f$, and the unmarked
columns needed for the residues. By \eqref{eq:Vpoly} and
\S\ref{sub:prepare}, both scalar testing functionals are in
the measured space and equal $\Gamma(f)$ and $Q_q(h)$.
In particular no product of two weak limits is being taken.
Formula \eqref{eq:leading} at $m=2$ gives
\begin{equation}\label{eq:Ynorm}
 \|Y_1(f,h)\|^2=\tfrac23\int\Gamma(f)Q_q(h)\,\dd\mu .
\end{equation}

By \eqref{eq:W} there is an isometry $\mathsf W$ from the
one-form space taking $f\,dh$ to $W(f,h)$ on core entries.
To see density, approximate a differential by the form core,
then a bounded multiplier by bounded heat averages converging
almost everywhere on a subsequence. Use $\int\Gamma(h)<\infty$.
The unit belongs to the core, and $\mathsf W(db)=w_b$ for core
$b$ by the single-state pairing and norm. More precisely,
on each bounded rescaled scalar band, physical translation
$L_{-1}/\sqrt{2\eps}$ equals an isometry times the multiplier
$\sqrt T$, killing the vacuum. On the nested completion this
defines a closed operator on the scalar form domain. It agrees
with $\mathsf W d$ on the core by the single-state calculation,
hence on the entire measured form domain by approximation.
Continuous spectral filters can be used here, since on scalar
bands their arguments $T$ and the eigenvalues in \eqref{eq:lowid}
differ uniformly by $o(1)$ on fixed cutoffs.

In \eqref{eq:oneelim} the scalar expression inside the translation
converges, on those filters, to $f Lh-3\Gamma(f,h)$. This uses
\S\ref{sub:prepare} with the differentiated kernels before
taking any limit. The argument is in the form domain by the
product calculus. Remove the filters on both sides, using the right
moment on the spin-one columns, to obtain
\begin{align}
 \sqrt{24}\,Y_1(f,h)&=\mathsf W\big(\mathcal V(f,h)\big),\nonumber\\
 \mathcal V(f,h)&=(Lh)\,df-3\,d\Gamma(f,h)-3(Lf)\,dh .
 \label{eq:vectorV}
\end{align}
Indeed $d(fLh)$ also produces $f\,dLh$, canceled by the term
from $I W$. The operation $3A W$ gives $3(Lf)\,dh$. Equation
\eqref{eq:vectorV} would not follow from computing the projection
of a spin-one vector onto derivatives alone.

Taking norms gives
\begin{equation}\label{eq:Vnorm}
 \int|\mathcal V(f,h)|^2\,\dd\mu
          =16\int\Gamma(f)Q_q(h)\,\dd\mu .
\end{equation}
It holds on $\cT$ by continuity, since inner products of all
terms use only algebra operations, $L$, and integration. For
a replacement $f\mapsto\psi(f)$ the vector becomes
\[
 \psi'(f)\mathcal V(f,h)+
       3\psi''(f)\big(\Gamma(f)\,dh-\Gamma(f,h)\,df\big).
\]
Use sine and cosine, add, and subtract \eqref{eq:Vnorm}.
The bracket has zero squared norm. Pointwise its square is
$\Gamma(f)(\Gamma(f)\Gamma(h)-\Gamma(f,h)^2)$.
Thus the gradient Gram matrix has rank at most one almost
everywhere. One can take a countable list dense in $\cT$ and
its rational span, since the graph topology embeds in a
countable product of separable $L^p$ spaces. Identities on
countable families are always used on common full-measure sets.

\subsection{Calculus on measurable subsets}
Let $U$ be the union of $\{\Gamma(a)>\delta\}$ over the list and
positive rational $\delta$. On such a set put
\[
 \partial h=\frac{\Gamma(a,h)}{\sqrt{\Gamma(a)}},\qquad
 b=\frac{La+\partial^2 a}{\partial a},\qquad s=\partial b .
\]
Reciprocals and square roots are smoothly extended away from
the set, using a margin in $\delta$. Thus the local functions are
represented by elements of $\cT$. First-order locality gives
consistency for iterated first derivatives in one patch. We first
derive the generator formula there, keeping $b,s$ local.

Rank gives $\Gamma(f,h)=\partial f\,\partial h$ there.
For $H$ multiplied by a smooth cutoff supported within the
set, \eqref{eq:intgamma} applied to $a,H/\partial a$ gives
\begin{equation}\label{eq:patch}
 \int\partial H\,\dd\mu=\int bH\,\dd\mu .
\end{equation}
Use this on $(\partial h)H$ and apply \eqref{eq:intgamma}
to $h,H$. Arbitrary algebra tests times cutoffs exhausting the
set give the following first equality almost everywhere, by
$L^2$ density. Apply it to $\Gamma(h)$ as well and differentiate
to get the second,
\begin{equation}\label{eq:localL}
 Lh=-\partial^2h+b\partial h,\qquad
 \Gamma_2(h)=(\partial^2h)^2+s(\partial h)^2 .
\end{equation}
To compare two patches with generators $a,\tilde a$, their
derivatives satisfy
\[
 \tilde\partial=\sigma\partial,\qquad
 \sigma=\frac{\Gamma(a,\tilde a)}
                {\sqrt{\Gamma(a)\Gamma(\tilde a)}}\in\{-1,1\}
\]
on the overlap by rank one. The derivative of $\sigma$ vanishes
on each of those two levels, so $\tilde\partial^2 h=\partial^2 h$
there by first-order locality. Use the first identity in
\eqref{eq:localL} in the two patches on $h=\tilde a$. Since
$\partial\tilde a\ne0$ there, it follows that
$\tilde b=\sigma b$, and differentiation gives $\tilde s=s$.
Thus $|b|$ and $s$ agree on overlaps. We may add any countable
list of patch generators to the original list and use these
comparisons on a common set of full measure.

No topology on the underlying set is used. All cutoff derivatives
vanish on their zero sets by locality. Write
\[
 H_h=\partial^2h+\tfrac12 b\partial h,\qquad
 Q_q(h)=H_h^2+\tfrac34(2s-b^2+q)\Gamma(h).
\]
Rational combinations of $a$ and $a^2$ have dense first and
second jets there, since the determinant of their two jet columns
is $2(\partial a)^3$. Nonnegativity implies $2s-b^2+q\ge0$.

We verify that $U$ has full measure. For $G=\Gamma(h)$,
\[
 \Gamma(G)\le4G(\Gamma_2(h)+qG/2)
\]
on $U$ by \eqref{eq:localL}, and off $U$ by density and
first-order locality. The bracket is everywhere nonnegative by
\eqref{eq:Q}. Test $LG$ against $v\chi(G/\delta)$, for a bounded
core $v$ and a smooth cutoff equal to one at zero and vanishing
from one. By \eqref{eq:intgamma} the differentiated cutoff costs
at most
$C\|v\|_\infty\int_{0<G<\delta}(\Gamma_2(h)+qG/2)\to0$.
The other term tends to zero by $\Gamma(G)=0$ on $G=0$ and
Cauchy--Schwarz. Thus $LG=0$ on $G=0$. The term $\Gamma(h,Lh)$
vanishes there too, so $\Gamma_2(h)=0$ and $Lh=0$ there.
The complement indicator is therefore orthogonal to $L$ of
the core and is constant by the gap. Some gradient has nonzero
energy, proving the assertion.

On each patch the scalar component of $\mathcal V(f,h)$ is now
\[
 (Lh)\partial f-3\partial(\partial f\,\partial h)-3(Lf)\partial h
                         =-4H_h\partial f .
\]
Using \eqref{eq:Vnorm} for $f=h$ in the covering list forces
\begin{equation}\label{eq:riccati}
                  2\partial b=b^2-q
\end{equation}
almost everywhere, since the defect times $\Gamma(h)^2$
is nonnegative. This is still a local identity. It would be
unsafe to integrate it in a chosen orientation without controlling
the boundaries of the patches.

\subsection{A signed test with finite support in the drift variable}
Choose a nonconstant, real, bounded, mean-zero core function $u$.
Put $v=\int u^2>0$. Solve $Lf=u$, $Lh=u^2-v$ on the mean-zero
subspace. Both solutions belong to $\cT$. Integrate the heat
on the inputs, using exponential $L^2$ decay and interpolation
against higher finite exponents for the order zero estimates.
Higher generator powers follow from the equations.

For $0<\alpha<R/2$, put
\[
 G_*=\sum_{j=f,h}\big(\Gamma(j)+\Gamma(Lj)+
                                      \Gamma(\Gamma_2(j))\big).
\]
We claim that $G_*\ge\delta_{\alpha,R}>0$ wherever
$\alpha\le |b|\le2R$, up to null sets. On a patch let
$y=\partial j,\ z=\partial^2j$. Then
$\partial z=bz+sy-\partial(Lj)$ and $\partial s=bs$.
It follows that
\[
 \partial\Gamma_2(j)=2bz^2-2z\partial(Lj)+4syz+bsy^2 .
\]
There $|b|,|s|$ are bounded. Hence
$2\alpha z^2\le\sqrt{G_*}+C\sqrt{G_*}|z|+C G_*$.
Absorbing one quadratic term shows that both $Lj=-z+by$
would be small for small $G_*$. But $u^2+(u^2-v)^2$ has a
strictly positive minimum. This proves the claim.

Choose $\chi$ on $[0,\infty)$ vanishing through $\alpha$,
increasing to one by $2\alpha$, one through $R$, decreasing
to zero by $2R$, with fixed smooth scaled transitions. Apply
\eqref{eq:patch} to the odd test $F(b)=b\chi(|b|)$ with a
finite partition. Explicitly write $\delta=\delta_{\alpha,R}$.
For each of the six summands take a smooth cutoff $\theta_j$
zero through $\delta/12$ and one from $\delta/6$. Put
$\lambda_j=\theta_j A(\sum_k\theta_k)$ with $A(t)=1/t$
for $t\ge1$, smoothly truncated below. On the relevant range
$\sum\lambda_j=1$. Each $\lambda_j F(b_j)$ uses just one
extended patch formula, oriented by the corresponding gradient.
When derivatives hit the partition, both the derivative and
$F$ change sign on changing orientation. These terms sum to
zero by locality applied to $\sum\lambda_j$. All other terms
are invariant. Thus for $w=|b|$ we get
\begin{equation}\label{eq:signed}
 0=\int\left\{\tfrac12(w^2+q)\chi(w)
            -\tfrac12 w(w^2-q)\chi'(w)\right\}\dd\mu .
\end{equation}
If $q>0$ choose $2\alpha<\sqrt q<R$. Both terms are
nonnegative. If $q=0$ only the lower transition can have the
wrong sign and its absolute integral is $O(\alpha^2)$ by finite
mass. Send $\alpha$ to zero and $R$ to infinity. In either case
$b=0$ almost everywhere, so its local derivative vanishes by
locality. Equation \eqref{eq:riccati} forces $q=0$. We have proved
\begin{equation}\label{eq:flat}
 q=0,\qquad Lh=-\partial^2 h,\qquad \Gamma_2(h)=(Lh)^2,\qquad
 Y_1(f,h)=-\sqrt{2/3}\,\mathsf W((\partial^2 h)\,df)
\end{equation}
on the probability model, with the last identity on core inputs.
This proves Proposition~\ref{prop:flat}. \qed

\section{Recovering every scalar state}\label{sec:scalars}

\begin{proposition}\label{prop:circle}
The whole scalar completion has the probability algebra and
nonnegative Laplacian of a uniform circle of length $2\pi$ or a
uniform Neumann interval of length $\pi$. The number of physical
scalar labels with dimension at most $Rg$ stays bounded for each
fixed $R$. Physical three-point coefficients on these bands pass
to the product coefficients in the chosen limiting eigenbasis.
\end{proposition}
The last assertion will require a separate estimate, even after
all scalar norms have been recovered.

\subsection{No loss at unbounded amplitudes}\label{sub:escape}
The sequence now has $q_i\to0$. Use \eqref{eq:LY} at $q=0$
on \emph{any} of the surviving spaces, including with $N\to\infty$.
Dropping the nonnegative term gives $\partial_t(t^6 P_t f)\ge0$.
Integrate over a compact positive time interval in $L^2$ and
approximate nonnegative $L^2$ inputs by truncation and nonnegative
heat smoothing. Then
\begin{equation}\label{eq:heatorder}
      P_t f\ge(s/t)^6 P_s f\quad (0<s\le t,\ f\ge0).
\end{equation}
For $N\to\infty$ the space $\cA$ must be zero. Otherwise the
polynomial lower bound for the norm on a nonzero nonnegative
input contradicts $L\ge1$ and injectivity of $P_s$.

In the original laws we deduce uniform integrability of $|f_g|^2$
whenever $f_g$ are real and
$\|f_g\|_2^2+\cE_g(f_g,f_g)\le C$.
Suppose a subsequence has tail integral at least $d>0$ above
$|f_g|\ge K_g\to\infty$. Put $u_a=\min((|f_g|/a-1)_+,1)$.
As in \secref{sec:prob},
\[
 \int_{K_g/4}^\infty a\int u_a^4\,\dd\mu_g\,\dd a\ge 3d/32,\qquad
 \int_{K_g/4}^\infty a\cE_g(u_a,u_a)\,\dd a\le C\log 2.
\]
Integrate up to $|f_g|/2$ on the tail in the first bound and
use only $a<|f_g|<2a$ for the derivative in the second. There
is a threshold with $m=\int u_a^4>0$ and energy $\le C' m$,
where $C'$ is independent of $g$. Its support has probability
at most $16C/K_g^2$. Thus the gap gives
\[
 (1-g)(1-16C/K_g^2)\|u_a\|_2^2\le C'm .
\]
Take $N=m^{-1/2}\to\infty$. The scaled energy and norm are
bounded and the supremum is at most one. Hence $u_a^2$ belongs
to $\cA$ with norm one, a contradiction. No individual amplitude
range needs to carry a fixed amount of the lost mass.

Consequently at $N=1$ every vector in $\cH$ is in $\cA$, by
clipping finite-band representatives and using closedness.
In particular every physical gap state gives a unit eigenvector
of eigenvalue one. We may apply the probability conclusions of
\secref{sec:drift} to any separable system including such a state.

\subsection{Finite multiplicities without a prelimit counting estimate}
Write $I_t=\ip{f}{P_t f}$ for $f\ge0$. By \eqref{eq:heatorder}
and the gap, with $t_0=5$,
\[
 2^{-6} I_{t_0}\le I_{2t_0}
       \le e^{-t_0}I_{t_0}+(1-e^{-t_0})\|f\|_1^2 .
\]
Since $e^{-5}<2^{-6}$, we get $I_s\le C(5/s)^6\|f\|_1^2$
for $0<s\le5$. Use $I_s=\|P_{s/2} f\|_2^2$, positivity
and duality, then $s=1/(1+R)$ and the spectral theorem, to get
\[
 \|P_{s/2}\|_{2\to\infty}\le C' s^{-3},\qquad
 \|\ind_{[0,R]}(L)\|_{2\to\infty}\le C''(1+R)^3 .
\]
For a finite real orthonormal list in the band, use a countable
dense set of unit linear combinations to bound the pointwise
sum of squares by $(C'')^2(1+R)^6$. Integration bounds its size.
The constants are independent of the separable system, so the
whole completion is separable and has discrete spectrum with
bounded eigenfunctions. Every eigenfunction is in $\cT$ and
even in the heat core by using a positive kernel with nonzero
Laplace transform on that eigenvalue.

In particular the physical counts at $\Delta\le Rg$ stay bounded
for fixed $R$. Otherwise arbitrarily large finite lists would
pass isometrically into this band by \eqref{eq:lowid}, taking
a subsequence witnessing divergence. Conversely one can choose
a complete real eigenbasis from limits of actual physical unit
labels. Take successively larger cutoffs avoiding the limiting
spectrum. The corresponding lists have bounded length and span
the ultraproduct bands. The union is dense, and no ambiguity
at a cutoff affects this argument.

\subsection{Uniform physical coefficients}\label{sub:Mbound}
The uniform integrability just proved does not by itself control
third moments. Fix small $z_0>0$ such that $r_0=(1-z_0)/(1+z_0)>
1/\sqrt2$. On the real scalar band through $Rg$, including the
vacuum, use $\lambda=1$ in \eqref{eq:columns} and put
\[
 M=\max_{\|v\|=1}\|B_{z_0}(v)\|\ge1.
\]
Lemmas~\ref{lem:pair} and \ref{lem:derivative} give on the unit ball
\begin{equation}\label{eq:M}
 \|r_0^H Y(v,1)w\|\le C_R M,\qquad
 \|\sqrt H B_{z_0}(v)\|^2\le C_R g M^2 .
\end{equation}
Indeed the jet on these primary inputs is diagonal with bounded
inverse, and both energy operations are $O_R(g)$ on the same ball.
On scalar tests the entries of $B_{z_0}(v)$ are $(2\sqrt{z_0})^\Delta$
times the real symmetric coefficients $C(v,v)$. The vacuum entry
is $\|v\|^2$.

Let $X_v$ designate the combination of the corresponding
variance-normalized averages, including 1. We claim
\begin{equation}\label{eq:fourth}
 \E_g X_v^4\le C_R M^2\qquad (\|v\|\le1).
\end{equation}
Relabel four distinct points on the circle cyclically and send
them to $0,y,1,\infty$ with $0<y\le1/2$. A change of starting
point exchanges $y,1-y$. In this chart the contraction is the
pairing of two columns $(\sqrt y)^H Y(v',1)w'$ with the two
inner inputs weighted also by $y^{-H}$. This is just dilation
of $Y(a,y)b$ and adjunction at 1. Each column is bounded by
\eqref{eq:M} times the resulting input norms. Let $\rho$ be the
least chord distance truncated at one. In the map
\[
 \frac{(z-z_1)(z_3-z_4)}{(z-z_4)(z_3-z_1)}
\]
derivatives and their inverses at the marks, in the reciprocal
chart at the pole, are bounded by $C\rho^{-4}$. Also
$y^{-1}\le4\rho^{-2}$. Thus all norm multipliers together cost
at most $C_R\rho^{-C Rg}$, including the bounded normalization
of the averages. For small $g$ this is at most $C_R\rho^{-1/2}$,
integrable by summing over pairs. This proves \eqref{eq:fourth}
for the whole band.

If $M\to\infty$ along a subsequence, the second bound of
\eqref{eq:M} puts at least half the squared maximizing norm
through $Sg$ for some fixed $S$. These are scalar outputs,
and their count is bounded. The vacuum contributes one.
Thus some positive unit eigenlabel $a$ there has
$|C(v,v)[a]|\ge c_R M$ for the maximizer. By
\eqref{eq:tripleangle},
$|\E_g X_v^2 X_a|\ge c_R M/2$ eventually. Indeed expand in
the bounded list, polarize the scalar projection to bound each
coefficient by $O_R(M)$, and use the uniform relative angle
estimate. But for any $K>0$,
\[
 \frac{|\E_g X_v^2 X_a|}{M}\le
     K/M+\sqrt{C_R}\left(\int_{|X_a|>K} |X_a|^2\,\dd\mu_g\right)^{1/2}.
\]
First send $g$ to zero, then $K$ to infinity, using
\S\ref{sub:escape}. This contradiction proves $M=O_R(1)$.
It holds for any such fixed reference $z_0$, with constants
depending on that reference.

Now third moments of the coordinates pass to the limiting law
by \eqref{eq:fourth} and truncation. By \eqref{eq:tripleangle}
the physical scalar three-point coefficients are exactly the
product coefficients in this law in the limit. Moreover on low
scalar test bands the coefficients converge in full norm on
exhaustion, by the second estimate of \eqref{eq:M} and
polarization. The statements are for original eigenlabels,
independently of the prepared marks used to derive the heat
inequalities.

\subsection{The two probability spaces}\label{sub:shape}
For a normalized real eigenfunction $Lf=r^2 f$, $r>0$,
\eqref{eq:flat} implies that $\Gamma(f)+r^2 f^2$ has derivative
zero on the covering patches. Hence by the energy identity
and the gap it is constant. Integrating and polarizing give
\begin{equation}\label{eq:osc}
 \Gamma(f)=r^2(2-f^2),\qquad
 \big(\Gamma(f_i,f_j)/r^2\big)_{ij}+(f_i f_j)_{ij}=2\,\id
\end{equation}
at a common frequency for an orthonormal list. Each matrix
on the left has rank at most one. Multiplicity is at most two.

Fix a unit real first eigenfunction $a$ and put $x=a/\sqrt2$.
Then $|x|\le1$, $\Gamma(x)=1-x^2$. Testing $Lx=x$ against
$p(x)$ gives $\int xp(x)=\int(1-x^2)p'(x)$. For $p=x^j$,
$j\ge1$, moment $j+1$ is $j/(j+1)$ times moment $j-1$.
The mean is zero, so by polynomial density $x$ has the law of
$\cos\theta$ under uniform probability on $[0,\pi]$.
In particular $a^2$ is nonconstant.

For $r>1$ and $Lf=r^2 f$ put $A=af$, $B=\Gamma(a,f)/r$.
Then
\[
 LA=(1+r^2)A-2rB,\qquad LB=(1+r^2)B-2rA
\]
by the local second derivative rules. The map $f\mapsto A+B$
lowers the frequency by one and is injective. Otherwise normalize
a nonzero vector in its kernel. Rank one and \eqref{eq:osc}
give $a^2 f^2=(2-a^2)(2-f^2)$, so $a^2+f^2=2$. Apply $L$,
using $L(f^2)=4r^2(f^2-1)$ and the analogous identity for $a$.
This would give $a^2=1$. Repeated lowering now excludes all
nonintegral frequencies by the gap. Multiplicities cannot increase.

If the first multiplicity is one, the polynomials
$T_n(x)=\cos(n\arccos x)$ are nonzero eigenfunctions of
eigenvalue $n^2$ by \eqref{eq:chain}. They exhaust the spectrum.
If it is two, take $y$ from an orthogonal unit first eigenfunction
divided by $\sqrt2$. Equation \eqref{eq:osc} and rank give
$x^2+y^2=1$. For $Z=x+\im y$ one has $LZ=Z$ and
$\Gamma(Z,Z)=-Z^2$ by bilinear extension, so $LZ^n=n^2 Z^n$.
All nonconstant Fourier coefficients of the law vanish. Thus
$Z$ is uniform on the unit circle and its real trigonometric
modes exhaust each eigenspace. In both cases the pullback is
onto $L^2$ by closed range and completeness. We have exactly
the uniform Neumann interval of length $\pi$ or the uniform circle
of length $2\pi$, as probability algebras with generator. On
spectral sums $\Gamma(f,h)=f'h'$ in these coordinates. No
topological or metric identification of the original theories
is being made. This completes the proof of
Proposition~\ref{prop:circle}. \qed

\section{Testing primaries of every fixed spin}\label{sec:packets}

It remains to relate this description to all states of small
right weight. Nothing so far identifies their multiplicities
at positive spin. Denote by $X$ the circle or interval of
\S\ref{sub:shape} with its uniform probability measure $\mu$.

\subsection{Uniformity on the entire band}
For fixed integer $j\ge0$ and $R<\infty$ put
\[
 V_{j,R}=\{S=j,\ 0\le k\le R\eps\},
\]
meaning the joint spectral subspace. We claim a bound on
$\|B_{z_0}(v)\|$ for its real unit ball, in physical normalization
$\lambda=1$. We prove this for each fixed sufficiently small
$z_0$ by induction on $j$, starting from \S\ref{sub:Mbound}.
A positive left mode takes the ball to a bounded set in a lower
band since $k$ is unchanged. A positive right mode vanishes.
Both statements hold eventually. If the maximum $M$ on the
current ball diverges, divide all pairs by $M$ and take a
maximizer $v$. By \eqref{eq:columnCS} a positive-mode replacement
on either external label costs $O(M^{-1/2})$ in these columns.
The two zero modes differ from $j,0$ by multipliers of norm
$\le R\eps$ on the same ball. Formula \eqref{eq:twoT} gives
bounded total first moment and $O_R(\eps)$ right first moment
on the maximizing column. Thus the limiting probability of
Lemma~\ref{lem:edge} is supported on $(n,0)$, $n\in\Z_{\ge0}$.

But its mass at zero vanishes. For any fixed $A$ and unit real
scalar test $a$ with $k\le A\eps$, the scalar projection evaluated
there is $O_{A,R}(M^{-1/2})$. In fact it is the divided entry
$\ip{v}{Y((2\sqrt{z_0})^H a,1)v}/M$. Use $F_{r_0}$ with this
scalar as the moving input and \eqref{eq:columnCS}. The scalar
ball at cutoff $A$ has its own uniform bound, and all inverse
input and bra powers in the direct formula are uniformly bounded
on their respective balls. The estimate holds in dual norm.
The other spin-zero outputs have total squared mass
$O_R(1/A)$ by the right first moment. First pass to the limit
on spin zero, then let $A$ tend to infinity. This contradicts
\eqref{eq:schur} on the left at the positive integral bottom.

This proves the claim. Repeat the estimates in physical
normalization. The direct mixed right moment follows from
\eqref{eq:twoT} and Cauchy--Schwarz on the crossed term, using
the diagonal right estimates. Invert the finite jets on the two
inputs as in \secref{sec:fast}. For larger direct radii take smaller
$z_0$, and use damping for smaller radii. We now have all the
conditions of \S\ref{sub:passage} at fixed spins and bounded
right ratios, with primary lowerings required to vanish only on
those labels called limiting primaries. In particular the bounds
apply to arbitrary unit superpositions, even when the dimension
of a physical band was not known to be bounded.

\subsection{A representation of the scalar algebra}
Take $\cH_j$ to be the nested completion of the $V_{j,R}$
as in \S\ref{sub:passage}, and $\cH_j=0$ for $j<0$.
The finite-band classes form a dense domain. Left modes preserve
the opposite cutoffs and are bounded between any given grades.
They satisfy the charge-one relations and adjoints, and
$\cH_0=L^2(X,\mu)$. Put
\[
 \cP(j)=\bigcap_{n>0}\ker(L_n\colon\cH_j\to\cH_{j-n}).
\]
The finite-band vectors of $\cP(j)$ are dense in it, since
truncation commutes with the left modes. Their representatives
have positive lowerings tending to zero, which suffices. It
would not suffice to keep only physical primary representatives.

\begin{proposition}\label{prop:primary}
The scalar action extends to a unital representation of $C(X)$
commuting with the left modes. The spaces $\cP(j)$ vanish at
positive nonsquares. Each $\cP(m^2)$ embeds isometrically and
equivariantly into the multiplicity-one representation on
$L^2(X,\mu)$.
\end{proposition}

Use the complex span of the scalar spectral sums. It is a
unital conjugation-stable algebra uniformly dense in $C(X)$.
Represent each such $a$ by the corresponding scalar labels in
the fixed extraction. Its insertion acts on finite-band inputs
by a grade-preserving map $\rho_a$ with values in the completion.
Indeed its left derivative is $\sqrt{2\eps}\,w_a$ with bounded
columns by the preceding bounds and the single-state norm.
All differing grades disappear by the nonzero limiting
derivative multiplier. The adjoint in pairings on this domain
is $\rho_{\bar a}$. For finite-band $u,v$ of equal grade we have
\begin{equation}\label{eq:rho}
 \ip{\rho_a u}{\rho_b v}=\ip{u}{\rho_{\bar a b}v}.
\end{equation}
For this identity place the exteriors at $0,\infty$. Cut between
the two scalars in real radial order. Only the exterior grade
survives, with power zero from the scalar insertions. In the
collision cut the scalar pair gives just the product $\bar a b$
by \S\ref{sub:Mbound} and grade preservation. This is a finite
spectral sum. Pair it first at bounded right ratio against the
exterior column and remove the cutoff by the moment estimates.
Nonprimary exterior chart changes in this argument use their
finite jets. The same proof gives ordinary multiplication on
$\cH_0$. No action on a completed output has yet been assumed.

For finite-band $u$, the functional $a\mapsto\ip{u}{\rho_a u}$
has an $L^2(\mu)$ density. Indeed its projections onto scalar
bands come from $B_{z_0}(u)$ with a scalar multiplier tending to
one at each fixed cutoff, and the bound on the entire column
is independent of that cutoff. By \eqref{eq:rho} this density is
positive on squares. Uniform density applied to square roots
shows that it is nonnegative, with integral $\|u\|^2$ by the unit.
Hence $\|\rho_a u\|\le\|a\|_\infty\|u\|$. Extend by continuity.
Equation \eqref{eq:rho}, adjunction and the unit now give a
unital star representation of $C(X)$ on each grade. The measures
of all vectors are absolutely continuous with respect to $\mu$.
Indeed the error against the continuous unit ball for an
approximating $u_n$ is bounded by
$(\|u_n\|+\|u\|)\|u_n-u\|$, giving convergence in total variation.
This rules out a summand supported on a null set. The left modes
commute with the action by the Ward commutator on finite-band
comparisons, since the scalar weight and derivative both vanish
there in the limit. Extend by boundedness. In particular the
primary subspaces reduce the representation.

\subsection{A leading coefficient as an intertwiner}
For a real spectral sum $f$ take $J=\im w_f$. On every
finite-band $u\in\cP(j)$, $j>0$, apply Lemma~\ref{lem:BPZ}.
The singular relation vanishes by \eqref{eq:V} and bounded
physical norms of $v_f$ at bounded ratio. The equal-spin
derivative estimate of that lemma works both on $u$ and on the
current itself, since the present bounds include the whole
band. The scalar current coefficient is $G=(f')^2$ by
\eqref{eq:Vpoly} and \S\ref{sub:Mbound}. The double-pole
coefficient is therefore $\ip{u}{\rho_G u}$. Take, for instance,
$f(\theta)=\cos\theta$. Its derivative is nonzero almost
everywhere. Absolute continuity implies
$\ip{u}{\rho_G u}>0$ on every nonzero vector. Consequently
$\cP(j)=0$ for nonsquare $j>0$.

For $j=m^2$, $m\ge1$, define $T_m(f)u=[w_f,u]_{(m-1)^2}$
in real conventions. Then
\begin{equation}\label{eq:Tm}
 \|T_m(f)u\|^2=\frac m{2m-1}\ip{u}{\rho_{(f')^2}u}.
\end{equation}
All lower output grades vanish in norm by the Laurent coefficients.
The positive Ward actions on this first output vanish as well.
Indeed a positive mode hitting the input kills $u$ in the limit,
and the primary commutator on the current is a multiple of the
lower output. Small lowerings of the current vanish on the same
bands. Thus $T_m(f)$ extends boundedly from $\cP(m^2)$ to
$\cP((m-1)^2)$. The formula for complex vectors follows also
from the real structure by complexification of the real norm
identity.

We claim
\begin{equation}\label{eq:intertwine}
                  T_m(f)\rho_a=\rho_a T_m(f).
\end{equation}
Test first between finite-band primaries $u,v$ in the respective
grades. Keep the current at 1 and move a scalar along the real
axis on either side of 1. With the scalar acting first, project
$\rho_a u$ to bounded right ratio. This stays primary in the
limit since the left modes commute with that projection.
Pair with the adjointed current column on $v$, bounded in the
specified grade. Removing the cutoff gives the left side in
pairings by \eqref{eq:Tm}. The other order gives the right side.
In both orders the surviving scalar power is zero. To compare
the constants, take the local cut in the coordinate centered at
1 with the scalar approaching the current. By the scalar derivative
test only grade one remains, with relative exponent zero and
half-turn factor $(-1)^{1-1-0}=1$. Thus the constants coincide.
This comparison uses just bounded pairings on strict cuts, with
the Laurent expansions of \S\ref{sub:passage}, also in the
collision chart. It does not require a bounded current operator
on arbitrary completed vectors. Density proves \eqref{eq:intertwine}.

Choose again $f=\cos\theta$. By \eqref{eq:Tm}, $|T_m(f)|$ is
injective with dense range on its source and commutes with
the representation. The map taking $|T_m(f)|u$ to $T_m(f)u$
extends to an isometric intertwiner. Iteration gives an isometric
intertwining embedding
\begin{equation}\label{eq:embed}
                  \cP(m^2)\longrightarrow L^2(X,\mu)
\end{equation}
into ordinary multiplication. This is the needed multiplicity
bound. We have nowhere divided an operator by $f'$ at its zeros. This proves
Proposition~\ref{prop:primary}. \qed

\section{The obstruction strictly above one}\label{sec:endpoint}

\subsection{Three square grades are saturated}
For a scalar spectral sum $h$, use its \emph{physical} eigenlabels
in the extraction to form, term by term,
\[
 A_1(h)=w_h,\qquad A_2(h)=v_h,\qquad
 A_3(h)=\lim \eps^{-3/2} U_3(\eps I,x)h_i ,
\]
where $h_i$ denotes the representative of a single term and
the first two expressions similarly denote limits. The constant
term gives zero, since the vacuum has no positive-norm member
of the indicated newly primary lines. More explicitly $w$ and
$V(0)$ kill the vacuum, and $K_9 U_3=0$ at $a=0$.
All three limits are in $\cP(m^2)$ for their respective $m$.
Use \eqref{eq:VL}, the commutator for $w$ and
Lemma~\ref{lem:squares}. In the last case \eqref{eq:jetnorm}
is uniform on compact sets of $I,q_i$ also at $q_i=0$ by the
analytic cancellation of the Gram poles.

For spectral sums $a,h,l$ we have
\begin{equation}\label{eq:measureA}
 \ip{A_m(h)}{\rho_a A_m(l)}
      =\int a\,\ov{h^{(m)}}\,l^{(m)}\,\dd\mu,\qquad m=1,2,3.
\end{equation}
Indeed for two real eigenfunctions of frequencies $r,s$, only
sum and difference frequencies occur in their product. At these
two test frequencies the normalized leading Ward multipliers
are $(-rs)^m$ and $(rs)^m$, respectively, by
\eqref{eq:Vpoly} or \eqref{eq:signs} with signed frequencies.
They multiply the original top entries. All other fixed entries
tend to zero since the corresponding product coefficients vanish
and the normalized polynomials are bounded on fixed rescaled
bands. These are exactly the multipliers for the product of the
two $m$th derivatives, including for rotated bases on the circle.
This proves \eqref{eq:measureA}.

In \eqref{eq:embed} the products of the images are now fixed as
$L^1$ functions by testing on the dense scalar algebra. A single
$h$ with $h^{(m)}\ne0$ almost everywhere gives a full-support
image. Its continuous multiples are dense in $L^2$, since a vector
orthogonal to them gives a finite measure annihilating all
continuous functions. The isometric image is closed and invariant,
so it is all of $L^2$. Comparing with the one full-support image
in \eqref{eq:measureA} fixes every $A_m(l)$ up to one common
measurable phase. Remove it in each of these three identifications,
so $A_m(l)$ corresponds to $l^{(m)}$.

In these conventions on the \emph{whole} primary space at four,
\begin{equation}\label{eq:T2}
                T_2(f)v=-\sqrt{2/3}\,f' v .
\end{equation}
To fix the relative phase, apply \eqref{eq:oneelim} again, now
to the physical spectral sums $f,h$. No identification of
individual prepared descendants with physical ones is needed.
The scalar output is $fh$ by \S\ref{sub:Mbound}, its normalized
translation corresponds to $(fh)'$ on spectral sums, and $W(f,h)$
corresponds to $\rho_f A_1(h)=f h'$. More precisely one first
cuts at a bounded right ratio beyond the finite scalar products.
Translation is bounded there, and the spin-one tails on the left
of \eqref{eq:oneelim} vanish on exhaustion by \secref{sec:packets}.
Thus $\sqrt{24}\,T_2(f)A_2(h)$ corresponds to
\[
 (f Lh-3f'h')'-3(Lf)h'-f(Lh)'=-4 f' h'' .
\]
Use \eqref{eq:intertwine} and the dense continuous multiples
just established. Determining only the norm of this operator
would leave a potentially nonconstant phase on the missing line.

\subsection{Lifting the first singular vector}\label{sub:lift}
Suppose a physical unit primary of spin $p=1$ or $4$ occurs
in some fixed right band along the extraction. Its left weight
is $p+k$, and put $n=2\sqrt p+1$. At $c>1$ close to one its
Verma Gram at level $n$ is positive definite. In the parametrization
of \secref{sec:jets} the roots with unequal indices are
nonreal and equal-index roots nonpositive. At $c=1$, $h=p$,
the first zero is at level $n$, since $|r-s|=2\sqrt p$ has
smallest positive index product $n$. All lower Grams stay
uniformly invertible.

Here is a direct construction, also recording how the singularity
is approached. Use the ordered partitions of $n$ in decreasing
lexicographic order, with the all-ones word last. Subtract from
this last word its orthogonal projection onto the span of all the
others. Denote the resulting vector by $D$ and write $d=\|D\|^2$.
The other words are independent at the limit since the first
singular relation is unique and monic in the last word. Hence
$d$ is analytic in $e=c-1,k$ near zero, positive in the physical
sequence, and tends to zero. The normalized vector $D/\sqrt d$
has pairing $\sqrt d$ with the all-ones word and zero with
the others. Each positive lowering, paired against any fixed
lower-level word, is therefore $O(\sqrt d)$ by adjunction and
reordering. It lies in the same module. The lower Gram bounds
give convergence to zero in norm. Thus the lift is a unit vector
in $\cP((\sqrt p+1)^2)$, with the same right cutoff. It is
orthogonal to the physical scalar modules by adjunction, including
after normalization and passage to the limit.

For a direct check write $K$ for this level Gram and $A$ for
the principal block omitting the last word. Let $u$ be the fixed
limiting singular column from \eqref{eq:bsa}. Equivalently one
may project $u$ instead of the last word. With $b$ the first
entries of $Ku$ omitting the last, we have
$d=u^{\mathsf t}Ku-b^{\mathsf t}A^{-1}b$. In particular
\[
 d=\begin{cases}
       24e+36k^2 & (p=1),\\
       2073600e+345600k^2 &(p=4)
    \end{cases}
    \quad{}+O(e^2+e|k|+|k|^3).
\]
Here are intermediate values for reproducing the calculation by
the commutators of \secref{sec:four} with test weight zero and
equal exterior weights $p+k$. The respective columns are
$(2,-4,1)$ and $(208,-156,-128,54,64,-20,1)$.
The coefficients of $k$ in $u^{\mathsf t}Ku$ vanish and the
coefficients of $k^2$ are $56,534944$. In the same order the
solutions of $A(0,0)w=\partial_k b(0,0)$ are
$(-3,2)$ and $(-532,282,224,-69,-64,10)/3$. Their pairings
with $\partial_k b(0,0)$ are $20,189344$. Since $b(0,0)=0$
the subtraction does not change the linear term in $e$.
The construction requires only positivity and convergence of
$d$ to zero. In particular it is insensitive to the relative
rates of $e$ and $k$.

\subsection{The circle}
Here the $A_1(h)$ span densely just the mean-zero functions
in the identified primary at one. A physical primary $K$ of
spin one is therefore necessary at some bounded right ratio.
In fact the orthogonal complement of scalar translations in a
physical spin-one band is precisely the kernel of $L_1$, and all
other positive modes vanish there. At a cutoff avoiding the
limiting scalar spectrum, the translations of positive scalar
labels have normalized limits given by $A_1$ divided by the
positive frequency. There are only boundedly many labels.
If all such bands contained just these translations, their union
could not give the constant in the primary at one. This argument
uses fixed bands first, so it gives a primary along the ultrafilter
at one fixed cutoff. Choose it real and of definite weights.

Its lift at four is orthogonal to all $A_2(h)$. The second
derivatives span densely the mean-zero functions on the circle,
so the lift is a nonzero constant. But a physical three-point
coefficient of $K$ with two identical real scalar primaries
vanishes by odd spin. Indeed exchange the two scalar points and
use the half-turn on the primary output. Only the top survives
in pairing with $K$. The three-point tensor then vanishes on all
descendants of the three labels, by the Ward identities at each
finite theory. This is an exact zero before dividing by any small
norm. Take any nonconstant real unit scalar eigenlabel in the
extraction with limit $f$. The pairing of $T_2(f)$ applied to
the lift with $A_1(f)$ must vanish. Formula \eqref{eq:T2} instead
gives a nonzero multiple of $\int(f')^2\,\dd\mu$. This excludes
the circle.

\subsection{The interval}
The first derivatives of the cosines span densely the sine
basis, complete in $L^2([0,\pi],\dd\theta/\pi)$. Hence no
physical primary of spin one can occur at bounded ratio along
the extraction, by orthogonality to these descendants. For spins
two and three the nonsquare result of \secref{sec:packets}
excludes physical primary lines in the same way.

At spin four the $A_2(h)$ miss the constant. To see that a
physical spin-four primary must occur, one must rule out a
second primary direction from degenerating scalar descendants.
Fix a right cutoff away from limiting scalar endpoints. For
each unit positive scalar label $a$ take the following five
level-four states,
\[
 L_{-4}a,\quad L_{-2}^2a,\quad L_{-3}w_a,\quad
                 L_{-2}L_{-1}w_a,\quad v_a .
\]
The first two limit to the independent vacuum words in Gram.
The next two limit in Gram to the corresponding words on a
weight-one primary times its positive norm squared. They are
independent there because the sole level-three relation has
nonzero all-ones coefficient. The last has limiting squared norm
$I^2>0$ by \eqref{eq:Vpoly}. The three groups are mutually
orthogonal in the limit by commuting positive modes onto the
limiting primaries. The list is therefore uniformly nondegenerate
on this finite band, and exhausts the module at that level by
the partition count. On the vacuum just the first two are
needed. Different modules are orthogonal.

The only primary direction in each positive scalar list is the
last one. Indeed the earlier groups are negative descendants
of lower grades with nondegenerate Gram, and positive lowerings
kill the last. In the physical band, the orthogonal complement
of all left descendants from lower spins is exactly the joint
kernel of positive modes, by adjunction and $k<1$. Thus if
no physical spin-four primary occurred at any fixed cutoff,
the limiting primary space there would be exhausted by the
$A_2$'s, even after closure over the cutoffs. This contradicts
the missing constant.

Lift such a spin-four primary to grade nine as in \S\ref{sub:lift}.
It is a unit primary orthogonal to every $A_3(h)$. But the third
derivatives of the cosines again span the full sine space. This
last contradiction excludes the interval.

\begin{proof}[Conclusion of the small-gap argument]
Every sequence has a subsequence on which $q_i$ tends to
infinity or to a finite nonnegative number. The first alternative
was excluded in \secref{sec:fast}. In the second alternative
\secref{sec:prob} gives a nonconstant probability sector and
\secref{sec:drift} forces $q=0$. Sections~\ref{sec:scalars}--\ref{sec:endpoint}
then exclude both possible scalar algebras. This proves
Theorem~\ref{thm:small}. Combined with Theorem~\ref{thm:fixed}
it proves Theorem~\ref{thm:main}.
\end{proof}
The physical lift is the precise reason the two flat models at
exact charge one do not furnish counterexamples. There the first
singular vector can be exactly null. The argument makes no
claim about a theory without a first positive dimension.

\appendix
\section{Checking the extra sphere inputs}\label{app:recovery}

We give a sufficient four-point criterion separately, to make the
scope of the main argument testable. Readers starting with the
analytic sphere assumptions in the introduction can omit these
appendices. We need Euclidean statements only.

\begin{proposition}\label{prop:fourinput}
Keep the algebraic, spectral and reality hypotheses of
\S\ref{sub:conventions}, the stress states, their local Ward
rules on state fields, the invariant inversion and the full
four-point axiom there. In particular include both radial orders
and the iterate on \emph{all} finite labels. Then the small-parameter
reflected comparison, the point estimate and the all-order
Euclidean sphere properties used in this paper follow.
\end{proposition}

This criterion concerns graded operator data. No inference from
a solution of scalar bootstrap equations alone is intended.
We give the proof in three steps. The first provides just the
crossed identity for sufficiently small parameter without any
multi-insertion convergence assumption. The second gives an
operator norm bound. Only after this bound do we construct
arbitrary finite lists.

\subsection{Convergence of the two-point columns from four labels}
Use the notation of \secref{sec:cuts} with $\lambda=1$.
For $a,b$ in fixed finite bands $Y(a,r)b$ has finite Hilbert
norm for $0<r<1$. Project first onto finitely many output weights,
pair against the adjoint at $1/r$, and use absolute convergence
of the ordinary product in the four-point axiom. The reflected
finite sum is the sum of the squared norms. The adjoint uses
only finitely many positive lowerings and powers on $a$.
Larger radii below one absorb polynomial costs. In particular
the point coefficients on output strips $n\le H<n+1$ at 1
have norm at most $C_{a,b}2^n$ by using radius $1/2$.
The same exponential type holds for $C(a,b)$ in its test index.
Indeed skew symmetry gives
\[
 \ip{a}{Y(u,1)b}=\ip{e^{\LL_1}a}{Y(b,-1)u},
\]
and radial adjunction at $-1$ reduces to the same strip estimate.
This is a bound in Hilbert dual norm. By the global mode bound
$G$ costs at most $A^{1+n}$ on the input band through $n+1$.
Thus $B_z(a,b)$ has a convergent norm at all sufficiently small
$z$ with one convergence threshold for all finite labels.
The multiplicative constants can depend on those labels.

Here is a direct check of the crossed change of center in
\eqref{eq:reflection}. Work first on the positive real ray.
The pair at $r,1/r$ with germs $\phi_r,\phi_r J$ has separation
$d=1/r-r$. Write $a_-,a_+$ for the labels $a,\Theta a$
with the respective jets at those two points. At $r$ the
iterated state is $Y(a_+,d)a_-$. The four-point iterate is valid
for $d<r$. Recenter it at 1. In radial state coordinates the
state is now
\begin{equation}\label{eq:recenter}
 e^{(r-1)\LL_{-1}}Y(a_+,d)a_-=G z^H \xi_a .
\end{equation}
Here $\xi_a$ is the formal coefficient list of the two insertions
at $-1,1$ in the germs $m,-m$ with labels $a,\Theta a$ and
$m(t)=(t-1)/(t+1)$. Explicitly use the jets at those two points
to obtain $b_-,b_+$, then form
$e^{-\LL_{-1}}Y(b_+,2)b_-$, entry by entry. Each entry uses
only finitely many lower bidegrees. Scaling to $-z,z$ multiplies
this by $z^H$, including the input dilations. The germ
$m^{-1}(t)-1=2t/(1-t)$ then maps the two scaled germs to
$\phi_r-1,\phi_r J-1$, which is \eqref{eq:recenter}.

We specify the analytic justification of this calculation.
On an initial energy strip through $n+1$, a product of $l$
global translations divided by $l!$ costs at most
$C^l\binom{n+1+l}{l}$ by the band norm estimate. The series
for $\xi_a$ therefore has strip coefficients bounded by
$C_a A^{n+1}$ for some absolute $A$, using the bound for
$Y(b_+,1)b_-$ and the factor $2^H$. The lowering exponential on
a strip costs another exponential in $n$. After $z^H$ all these
series converge absolutely in strip norms with any one prescribed
fixed exponential weight, for sufficiently small $z$. The same
applies to the left side with $d$ and $1-r$ small, since finite
external powers of $d^{-1}$ are harmless at fixed $d>0$.
To check the germ rule in \eqref{eq:recenter} one may interpolate
$t\mapsto t/(1-\beta t)$ from $\beta=0$ to 1, then dilate by two.
The commutator for $\LL_1$ differentiates the translated
two-point product into the derivatives of its two points and
jets. In finite projections the translated product before the
positive exponential uses only finitely many terms. After it,
the strip bounds just given allow differentiation throughout
$0\le\beta\le1$. Equivalently apply the inverse exponential
to the geometric expression along the path and differentiate
to obtain a constant. Pairing the recentered vector against
$C(b,b)$ is legitimate by its exponential strip bound. Translation
in that functional uses the Taylor expansion at 1 of each
finite matrix element $\ip{b}{Y(u,r)b}$ and the same bounds
for summation. This proves the recentering without already
assuming the point estimate.

For a test $w$ at infinity,
\[
 \ip{w}{\xi_a}=\overline{C(\cR a,\cR a)[G w]} .
\]
Indeed $-m^{-1}$ sends the germs $m,-m,J$ to
$-\id,-J,m^{-1}$. This is ordinary three-point covariance.
For completeness the three-point rule follows by the global
commutators on the insertions with finite tests. The translated
outgoing test uses only $e^{s\LL_1}$ on a finite label,
and the two permutations are skew symmetry and inversion.
Thus one can normalize any ordered three points to $0,1,\infty$
with these jets. Alternatively the intrinsic three-point tensor
in the normalized frame is
$(u,Y(v,1)w)$ with $(u,w)=\ip{\Theta u}{w}$.
The stabilizer of this ordered triple is trivial. Changing the
normalization by interchanging $0,1$ uses the half turn and
translation, and interchanging $0,\infty$ uses inversion.
They generate the permutations, proving the assertion also when
one of the labels moves to infinity.

Pairing \eqref{eq:recenter} and splitting $z^H$ equally now gives
\eqref{eq:reflection}. The same proof works on a small physical
complex neighborhood, using independent left and right global
identities on the convergent series with the conjugate variable
on the physical slice. The central pair there uses $\phi_r$ and
$\phi_r J$ with the same complex parameter in that ray, so only
on the real line is the direct comparison a norm. Taking derivatives
recovers \eqref{eq:twoT}. In what follows we only use the total
derivative on the real line.

\section{The individual point estimate}\label{app:point}

The use of a weighted stress inequality at a four-point maximum
is related to the chiral proposal in \cite[\S\S4--7]{Shaibat}.
Here we need a point-compression power for full fields, including
nonintegral dimensions, and use unequal damping in the two
columns. We prove the estimate directly and use no strong
operator locality theorem.

\subsection{A circle energy inequality}
Use $T(e^{\im n\theta})=\LL_n$, $C=2c$ in this subsection,
and normalized angular integral. For smooth real positive $f$,
on energy-smooth vectors we have
\begin{equation}\label{eq:qei}
          T(f)\ge -\frac C{24}\int\frac{f'^2}{f}.
\end{equation}
We include a finite-cutoff straightening proof to specify the
central term and the domain. This is a conformal quantum energy
inequality, cf.\ Fewster and Hollands \cite{FH}.
With $\wt T(f)=T(f)-\frac C{24}\int f$, the commutator reads
\[
 \im[\wt T(X),\wt T(g)]=\wt T(X'g-Xg')-\frac C{12}\int X'''g.
\]
The mode estimate of \secref{sec:cuts}, summed against smooth
Fourier coefficients, gives
\begin{align*}
 \|(1+H)^p\wt T(g)v\| &\le C_{p,g}\|(1+H)^{p+1}v\|,\\
 \|[(1+H)^p,\wt T(g)]v\|&\le C_{p,g}\|(1+H)^p v\|
\end{align*}
for nonnegative integral $p$. In the second line the difference
of the powers saves one energy power. Both estimates are uniform
along a fixed smooth compact path.

Put $\kappa=(\int f^{-1})^{-1}$ and choose a degree-one lift
$\rho$ with $\rho'=\kappa/f$. Set $\rho_t=(1-t)\id+t\rho$,
$X_t=\dot\rho_t\circ\rho_t^{-1}$,
$g_t=(\rho_t'f)\circ\rho_t^{-1}$, $0\le t\le1$. Then
$\dot g_t=X_t'g_t-X_t g_t'$ and $g_1=\kappa$. Starting from
a finite unit vector evolve in the band $P_J=\ind_{H\le J}$ by
$\dot v_J=\im P_J\wt T(X_t)P_J v_J$. Norm is constant. Commuting
$(1+H)^p$ through this finite evolution and differentiating the
squared norm gives a bound on every such norm independent of $J$
by Gronwall's inequality. Consequently in the derivative of
$\ip{v_J}{\wt T(g_t)v_J}$ we may omit $P_J$ with uniform $o(1)$
error, since $\|(1-P_J)\wt T(X_t)v_J\|=O(1/J)$ by the estimates
at orders one and two. The commutator leaves
$\frac C{12}\int X_t'''g_t+o(1)$. The integrated angular term is
$\int f S\rho=\frac12\int f'^2/f$, since for the Schwarzian
$S\rho=\rho'''/\rho'-\tfrac32(\rho''/\rho')^2$ one has
$\partial_t S\rho_t=(X_t'''\circ\rho_t)(\rho_t')^2$.
Use $H\ge0$ at the final endpoint and let $J\to\infty$.
The additional term $\frac C{24}(\int f-\kappa)$ in the lower
bound is nonnegative. This proves \eqref{eq:qei} by graph
approximation. Nonnegative smooth tests follow by adding a
positive constant when the displayed integral stays bounded.

\subsection{A maximum at one scale}
For $N\ge1$ let
$M_N(z)=\max_{\|u\|=1,\ H\le N}\|B_z(u)\|$, using the complex
band and a small parameter as in Appendix~\ref{app:recovery}.
There is a maximizer $v$, and $M=M_N(z)\ge1$ by the vacuum.
Put $u=\cR v$, so $v=\cR u$, and set $\psi=F_r(u,v)$, so $\|\psi\|=M$.
Each partial map of $F_r$ with the other input fixed to this
choice has norm at most $M$ on the band by \eqref{eq:reflection},
and attains it. Thus with $\ell(w)=\Re\ip{\psi}{w}/M^2$,
\[
 \ell(F_r(Au,v))=\Re\ip{u}{Au},\qquad
 \ell(F_r(u,Av))=\Re\ip{v}{Av}
\]
for any band endomorphism $A$, by the maximal singular subspace
identity. Differentiate the total radial identity for these
\emph{fixed} labels, as in Lemma~\ref{lem:derivative}. The two
crossed columns are both $B_z(v)$. With $E=\ell(H\psi)$ we get
\begin{equation}\label{eq:stat}
 \frac{\ip{B_z(v)}{H B_z(v)}}{M^2}
 =\frac2r\ip{u}{Hu}+2\Re\ip{u}{\LL_1u}-\frac Xr E .
\end{equation}

Write $\beta=\sqrt z$, $\rho=(1-\beta)/(1+\beta)$ and take
on the circle $|\zeta|=1$
\[
 Y_*(\zeta)=\frac{1-\zeta}{1-\rho\zeta},\quad
 f=\Re Y_*=\frac{(1+\rho)(1-\Re\zeta)}{|1-\rho\zeta|^2},
 \quad k_*=\frac X{|1+r\zeta|^2},\quad
 g_*=\frac{f\circ\phi_r}{k_*}.
\]
Here $r=2\rho/(1+\rho^2)$, $X=1-r^2$, $Y_*(r)=\beta$.
Both $f,g_*$ lie between zero and two, since
$g_*=(1+\rho)z(1-\Re\zeta)/|1-\rho\phi_r(\zeta)|^2$.
For the upper bound on $g_*$ note that
$|1+r\zeta|^2/|1+\rho\zeta|^2$ is increasing in $\Re\zeta$
since $r\ge\rho$, and evaluate the ratio at 1 using the identity
for $1-\rho\phi_r$ below. Also
\[
               \int f'^2/f+\int |g_*'|^2\le C_0/\beta .
\]
Indeed for $a=1-\rho$ and $|\theta|\le\pi$ the first function
is comparable to $\theta^2/(a^2+\theta^2)$ and its derivative
is bounded by $C_0 a^2|\theta|/(a^2+\theta^2)^2$.
In $g_*$ use
$1-\rho\phi_r(\zeta)=\sqrt X(1+\rho\zeta)/(1+r\zeta)$.
The ratio $|1+r\zeta|^2/|1+\rho\zeta|^2$ is $r/\rho$ plus
$\big((1-r)^2-(r/\rho)(1-\rho)^2\big)/|1+\rho\zeta|^2$.
The latter numerator is $O(a^2)$, giving the same derivative
bound near $\pi$, in addition to bounded terms. Integrate with
$a$ comparable to $\beta$.

Subtract $\beta\zeta$ from the analytic vector field
$\zeta Y_*(\zeta)$. The difference vanishes at both input centers.
Its pullbacks therefore give only nonnegative modes, and the
Ward identity reads
\[
 T(Y_*)\psi=\beta H\psi+F_r(T(Z_*)u,v)+F_r(u,T(Y_*-\beta)v),
 \quad Z_*=\frac{\phi_r}{\zeta\phi_r'}(Y_*\circ\phi_r-\beta).
\]
The apparent pole at zero cancels. This identity follows by
summing the single-mode commutators on $\psi$, which has a
strict margin, and the input series truncate. On the circle
$\Re Z_*=g_*-\beta/k_*$. Apply \eqref{eq:qei} to $f$ on
$\psi$ and use the two maximum identities on the input terms.
The real part of the expectation of an analytic symbol uses its
real part, and the half turn on $v$ replaces $f$ by $f(-\zeta)$.
Consequently
\[
 -\beta E\le
 \ip{u}{T\big(g_*+f(-\zeta)-\beta(1+1/k_*)\big)u}+C_1/\beta.
\]
In \eqref{eq:stat} the term involving $1+1/k_*$ cancels both
input terms exactly, since
$X(1+1/k_*)/r=2/r+2\Re\zeta$.
Apply \eqref{eq:qei} also to $3-f(-\zeta)$ and $3-g_*$ on $u$.
The result is a bound $C_2(1+N\sqrt z)$ on the left side of
\eqref{eq:stat}. This proof never differentiates a maximizing
vector as a function of the scale.

\subsection{Asymmetric division of the two powers}
Fix a small $z_0$ in the convergence range and use
$z=z_0/(1+N)^2$. The last estimate places at least half the
squared norm of $B_z(v)$ through some fixed energy $K$, independent
of $N$, by Markov's inequality. Set $z'=\sqrt{z_0 z}$ and take
$r',X'$ belonging to $z'$. The two half powers in the pairing
at $z'$ can instead be split at $z$ on the large band and $z_0$
on the small one. Thus
\[
        \|F_{r'}(a,b)\|^2\le M_N(z) M_K(z_0)\|a\|^2\|b\|^2
         \quad (a\in P_K,\ b\in P_N),
\]
where membership denotes membership in the range. For
$\|w\|\le1$, $w\in P_K$, the input implementing $G z^{H/2}w$
in $Y(\,\cdot\,,1)$ is
\[
 a=e^{r'\LL_1}(r'/X')^H G z^{H/2}w
  =e^{r'\LL_1}(2r'\sqrt z/X')^H e^{\sqrt z\LL_1}w .
\]
It has bounded norm since $X'=4z'/(1+z')^2$. The spectator
powers $(r')^{\pm H}$ are bounded on $P_N$ as $Nz'$ is bounded.
This gives $\|B_z(v)P_K\|\le C_3\sqrt{M_N(z)}$ in dual norm.
The lower bound proves $M_N(z)\le C_4$.

For a homogeneous label $a$ of dimension $\Delta$, test $B_z(u)$
against $z^{-H/2}G^{-1}a$. Its norm is at most $C_a(1+N)^\Delta$.
Polarizing the diagonal entry on the complex band proves
\begin{equation}\label{eq:point}
             \|P_N Y(a,1)P_N\|\le C'_a(1+N)^\Delta .
\end{equation}
All constants here can depend on the theory. No control of these
constants through a sequence has been deduced or used.

\section{Euclidean products and changes of radial order}\label{app:walls}
We finish the proof of Proposition~\ref{prop:fourinput}.
A difficulty in reconstructing the higher functions is that
separate formal limits across a cut need not be inner products
of a common sequence of Hilbert vectors. We give a local change
of center argument for Euclidean configurations. For comparison
with other reconstruction hypotheses see
\cite[Theorem 3.1]{AMT} and \cite[Appendix B]{KQR}.
The former uses local $C_1$-cofiniteness and polynomial energy
and spectral conditions for Osterwalder--Schrader axioms.
The latter explains the higher-point positivity issue. The
present application only requires strict Euclidean cuts.

\subsection{Inside each radial order}
For a fixed finite label, \eqref{eq:point} gives a finite
polynomial cost for its point form between two strips of unit
energy width, in the sum of the two strip indices. Thus
$e^{-tH}Y(a,1)e^{-tH}$ is bounded at each positive time by
summation in strip operator norms. The same holds for any
fixed polynomial factors of energy. In a radial order with
distinct positive radii in a plane chart, dilate and rotate
each field to 1. Split the intervening positive log-radius gaps
between adjacent fields, allowing free vacuum damping at either
end. This defines the vacuum product and gives a real analytic
function. Indeed the two chiral variables may be varied slightly
and independently, since the complex powers lose at most a small
exponential in total energy. Real rotations are single valued by
spin integrality. The estimates also permit the global modes to
be commuted through the list. One can insert finite strip sums
on each cut and use the strict heat margins for absolute
convergence of the sums of operator norm bounds. Thus the
infinitesimal global covariance holds within each such chamber.
In particular the value is locally independent of the center
used to order the plane points as long as the radial order
does not change.

\subsection{A local translation through a wall}
At a generic wall two distinct points have equal radius and all
other gaps are strict. Normalize that radius to one. The groups
of remaining insertions on the two sides give vectors $x,y$
with $\|e^{aH}x\|,\|e^{aH}y\|$ bounded for some $a>0$ throughout
a neighborhood, by the same strip estimates. In the following
two-field matrix element first take $x,y$ finite. Choose a small
complex shift $\xi$ so the two radii after subtracting $\xi$
are strictly ordered, say $|z_1-\xi|>|z_2-\xi|$. This is
possible since $z_1\ne z_2$. Keep that order strict on a
smaller connected neighborhood across the original wall.
Put $D=\xi L_{-1}+\bar\xi\bar L_{-1}$. The expression
\begin{equation}\label{eq:wall}
 \ip{e^{D^*}x}{Y(a_1,z_1-\xi)Y(a_2,z_2-\xi)e^{-D}y}
\end{equation}
converges there, with a bound $C_\xi\|e^{aH}x\|\|e^{aH}y\|$.
Indeed for sufficiently small $|\xi|$ both exponentials take
the $a$-weighted space boundedly into the $a/2$-weighted space.
On an initial strip of index $n$ use
$(C|\xi|)^l\binom{n+1+l}{l}$ for order $l$, including its
factorial, allow $e^{al/2}$ for output growth and sum the binomial
series against the remaining exponential in $n$. Make the two
shifted radii close enough to one to use these margins at the
ends. Their mutual gap can be arbitrarily small but fixed.
The expression is real analytic in the two points.

On the side $|z_1|>|z_2|$, interpolate the shift from zero to
$\xi$. The difference of the squared distances is affine in
the interpolation parameter and stays positive. Differentiation
gives zero by the translation commutator, with the two end
exponentials canceling the two commutator terms. Therefore
\eqref{eq:wall} is the unshifted product on this side. For the
finite exteriors it is also the reverse unshifted product on the
other side by the real analytic four-point axiom and uniqueness.
Now truncate the damped exteriors in energy and pass to the
limit. Both unshifted products converge on their strict sides
and \eqref{eq:wall} converges uniformly on a smaller neighborhood
by its weighted bound. Thus they have the same continuous
extension through the wall, also when the exteriors vary
continuously in the weighted norm. The shift is chosen from
the external heat margins and the positions alone. No
analytic radius uniform in arbitrary four-point labels is
inferred from the four-point axiom.

\subsection{Arbitrary centers and cuts}
For generic distinct plane points, centers giving strict orders
are separated by finitely many perpendicular bisectors. Any
two generic centers can be joined crossing these walls one at a
time and avoiding the points and bisector intersections. By the
previous paragraph the locally constant value has matching
values across each wall. For special configurations, including
coincident bisectors, choose two strict centers and approximate the
points by generic positions keeping both orders strict.
Continuity proves equality. Thus the radial expressions give
one real analytic function locally by choosing a strict center.
It is permutation symmetric since the field and position labels
move together. Infinitesimal covariance integrates to Möbius
covariance. More explicitly, for finite configurations in the
plane and a map keeping the images finite one can choose a path
from the identity avoiding a pole at any marked point. The
excluded conditions have real codimension two, or one may move
the pole first in the punctured sphere and then use affine maps.
The jet law integrates on these paths and is single valued by
integral spin. This also makes the definition in charts at
infinity consistent.

To cut on a round circle, map it to the unit circle. For generic
strictly ordered points on both sides one has the Hilbert
pairing by construction and radial adjunction, using the
reflected exterior states. The inner state of a finite
configuration strictly inside is Cauchy under generic approximation.
Its mixed inner products are the already constructed functions
on one copy and a reflected copy, still separated at the limit.
The same is true on the outside. Hence factorization holds
without a genericity assumption. A smaller concentric circle
still enclosing the interior list gives exponential energy decay
on the original cut. This proof constructs both sides by
norm limits. For nested cuts, pairing with a dense finite test at
the opposite center gives the same state by the one-cut formula.
If a group inside one disc is moved by a Möbius inclusion into
another, a disc automorphism acts by the unitary global action
and a concentric inclusion by radial damping. For the first
assertion one may differentiate the group on a strict cut
and apply the global Ward identity, as in \secref{sec:measure}.
The unitary action follows from the global mode bounds on finite
energy vectors, or directly from the reflected inner products
and covariance. Two disc automorphisms reduce a strict round
inclusion to a concentric one.

Finally a stress insertion is holomorphic in its own ray away
from the other points by the radial series and translation
identity. Cut near one point in an affine coordinate centered
there. The local expansion on its label $a$ has Laurent entries
$L_n a$, with finitely many pole terms. Indeed this is the
defining stress field on the state at the origin. It also follows
by taking first the creation expansion of a displaced label on
a smaller circle and moving it to zero. Pairing with the
exponentially damped exterior justifies the local series.
At infinity use inversion. Repeated stresses use the same rule,
with pair poles up to order four and no mixed-ray poles.
This gives the rational Ward operations, contours and strict
factorizations used in the text. It completes the sufficient
criterion. \qed

\Needspace{8\baselineskip}

\end{document}